\documentclass{amsart}
\pdfoutput=1

\usepackage{microtype}
\usepackage[colorlinks,citecolor=black,linkcolor=black,urlcolor=black,pdftitle={Small real projective codes}]{hyperref}
\newcommand{\arXiv}[1]{arXiv:\href{https://arxiv.org/abs/#1}{#1}}
\usepackage{doi}
\usepackage{tikz}

\usepackage{amssymb}
\usepackage{booktabs,array}
\usepackage{listings}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{calculation}[theorem]{Finite calculation}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\RP}{\mathbb {RP}}
\newcommand{\coh}{\mu}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\one}{\mathbf 1}
\newcommand{\code}[1]{\nolinkurl{#1}}
\newcommand{\filepath}[1]{%
  \begingroup
  \def\UrlBigBreaks{\do\/}%
  \mathchardef\UrlBigBreakPenalty=0\relax
  \mathchardef\UrlBreakPenalty=250\relax
  \nolinkurl{#1}%
  \endgroup}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\title{Small real projective codes}

\author[Cohn]{Henry Cohn}
\address{Department of Mathematics, Massachusetts Institute of Technology, Cambridge, MA 02139 USA}
\email{cohn@mit.edu}

\author[G\'omez-Serrano]{Javier G\'omez-Serrano}
\address{Department of Mathematics, Brown University, Providence, RI 02912, USA}
\email{javier\_gomez\_serrano@brown.edu}

\author[Kryvonos]{Liudmyla Kryvonos}
\address{Department of Mathematics \& Statistics, 
	University of North Florida, Jacksonville, FL 32224, USA}
\email{liudmyla.kryvonos@unf.edu}

\author[Liehr]{\\ Lukas Liehr}
\address{Department of Mathematics, Bar-Ilan University, Ramat-Gan 5290002, Israel}
\email{lukas.liehr@biu.ac.il}

\author[Taylor]{Mitchell A.\ Taylor}
\address{Mathematical Institute, University of Oxford, Oxford, OX2 6GG, United Kingdom}
\email{mitchtaylor@shaw.ca}

\date{}

\begin{document}

\begin{abstract}
We classify the arrangements of up to twelve lines through the origin in $\R^3$
that maximize the smallest angle between them, as well as eleven or twelve lines
in $\R^4$, and we formalize the proofs using Lean. The cases that had not previously
been classified are ten through twelve lines in $\R^3$ and eleven lines in $\R^4$.
\end{abstract}

\maketitle

\tableofcontents

\vskip -0.75cm

This document is a progress report from our joint project on Lean verification of computer-assisted proofs, with code available at \url{https://github.com/henrycohn/line-packings}. We plan to describe our methodology and what we have learned from these experiments in a future paper.

All of the proofs developed for this project were found by artificial intelligence, specifically the GPT-6 Astra, GPT-6.1 Sol, GPT-6.2 Sol, and GPT-6.2 Astra models from OpenAI. The authors provided guidance and suggestions, but we did not carry out any of the detailed work ourselves. We have verified that the Lean theorems are correctly stated, and we understand the overall proof techniques, but we rely on Lean verification for our confidence in the enumeration and analysis of contact graphs.

Section~\ref{sec:intro} was written by the authors and reflects what we believe most human readers would want to learn from this document.
Sections~\ref{sec:results} through~\ref{sec:finite} were written entirely by artificial intelligence and are the AI models' account of their work. We have not made any substantive edits to the AI-written sections and cannot ensure that they precisely correspond with the Lean proofs.

\newpage

\section{Introduction}
\label{sec:intro}

How far apart can we make $N$ lines through the origin in $\R^d$?
Specifically, how large can we make the smallest angle between two of them?
This problem is equivalent to separating $N$ points in $\RP^{d-1}$ as much
as possible under the Fubini--Study metric.

Suppose the lines are $\R x_1, \dots, \R x_N$, where $x_1,\dots,x_N$ are unit vectors in $\R^d$.
We define the \emph{coherence} of the line configuration to be
\[
\max_{i < j} |\ip{x_i}{x_j}|,
\]
or $0$ by convention if $N=1$, and our goal is to minimize the coherence. The minimal coherence is of course
$0$ for $N \le d$, attained by orthogonal lines, and so we assume $N \ge d+1$.

In this document, we determine the optimal coherence for up to $12$ lines in $\R^3$ and for $11$ or $12$ in $\R^4$, and we classify all the optimal line configurations (see below for which cases were previously known). The proofs are formalized end to end in Lean at \url{https://github.com/henrycohn/line-packings}. The optimal configurations are unique up to isometry, except in three cases: there are two optimal configurations of $9$ lines in $\R^3$, a two-parameter family for $10$ lines in $\R^3$ since one line is a rattler (i.e., it is not in contact with any other, except on the boundary of its allowed region), and two for $11$ lines in $\R^4$.

Table~\ref{table:configs} lists the coherence and the optimal line configurations, and Figures~\ref{fig:line-contacts-4-6} through~\ref{fig:line-contacts-12} (drawn by GPT-6.2 Astra) show the optimal three-dimensional configurations via a stereographic view of one hemisphere. In the figures, each dot represents one line, with arcs joining the closest pairs and continuing across the boundary with opposite points identified. The decimal expansions in Table~\ref{table:configs} are roots of the polynomials $1537x^9+677x^8-584x^7-80x^6+146x^5-78x^4-80x^3-8x^2+5x+1$ for $8$ lines in $\R^3$, $13x^3+x^2-5x-1$ for $9$ lines in $\R^3$, and $5x^6+200x^5-115x^4-40x^3+15x^2-1$ for $11$ lines in $\R^3$.

For $\R^3$, the answers were previously known for $N \le 9$: Fejes T\'oth \cite{FT65} dealt with $N \le 6$, Conway, Hardin, and Sloane \cite{CHS96} proved optimality for $N=7$ while Cohn and Woo \cite{CW12} proved uniqueness, Mixon and Parshall \cite{MP22} dealt with $N=8$, and van den Berg \cite{B26} dealt with $N=9$. For~$\R^4$, Leven{\v{s}}te{\u\i}n \cite{L82} proved optimality for $N=12$, Conway, Hardin, and Sloane \cite{CHS96} proved optimality for $N=11$, and Anstreicher \cite{A02} proved uniqueness for $N=12$. The optimal configurations for $N=8$ through $12$ in $\R^3$ were constructed by Conway, Hardin, and Sloane \cite{CHS96}, and Cohn and Woo~\cite{CW12} found the $11$-line configuration in $\R^4$ that does not consist of $24$-cell diagonals.

Our proofs take two different approaches. The three-dimensional proofs work by exhaustive enumeration of contact graphs (except for $4$ and $6$ lines, for which more direct proofs were already known, and $7$ lines, for which we give a simple proof), and the four-dimensional proofs are based on analyzing the orthoplex bound of Conway, Hardin, and Sloane \cite{CHS96}.

In three dimensions, enumeration of contact graphs was previously employed by Mixon and Parshall \cite{MP22} to solve the $8$-line problem, inspired by work of Musin and Tarasov \cite{MT12,MT14,MT15a,MT15b} on spherical codes. In our initial investigation, our AI agents used the program \texttt{surftri} developed by Sulanke~\cite{S17} to generate candidate contact maps and wrote Python code to rule out infeasible cases. For the final proof, the agents formalized the geometric reduction in Lean, implemented a direct enumeration of signed contact maps, and verified the case analysis. Our only substantial contribution to the formalization was to suggest storing adjacency data as integer bit masks, which made the enumeration practical in Lean (see Subsection~\ref{sec:checkedcensus}).

\begin{table}
\caption{The optimal line configurations. Here a diagonal always connects opposite vertices, and the configurations without explicit descriptions are defined in the text or figures.}
\label{table:configs}
\begin{tabular}{ccll}
\toprule
$N$ & $d$ & Coherence & Optimal configurations\\
\midrule
$4$ & $3$ & $1/3$ & Cube diagonals\\
$5$ & $3$ & $1/\sqrt{5}$ & Five icosahedron diagonals\\
$6$ & $3$ & $1/\sqrt{5}$ & All six icosahedron diagonals\\
$7$ & $3$ & $1/\sqrt{3}$ & Cube diagonals and facet normals\\
$8$ & $3$ & $0.647588\ldots$ & \\
$9$ & $3$ & $0.669362\ldots$ & two configurations\\
$10$ & $3$ & $6/(3+\sqrt{33})$ & two-parameter family of configurations\\
$11$ & $3$ & $0.714434\ldots$ & \\
$12$ & $3$ & $1/(7-4\sqrt{2})$ & Rhombicuboctahedron diagonals\\
$11$ & $4$ & $1/2$ & Eleven $24$-cell diagonals or Cohn--Woo configuration \cite{CW12}\\
$12$ & $4$ & $1/2$ & All twelve $24$-cell diagonals\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}
  \centering
  \begin{tikzpicture}[x=23mm,y=23mm,scale=1.1]
    \selectcolormodel{gray}
    \begin{scope}[name prefix=lc4-] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0,-0.707107);
      \coordinate (p2) at (0.612372,0.353553);
      \coordinate (p3) at (-0.612372,0.353553);
      \coordinate (p4) at (0,0);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (-0.153231,-0.795575) and (-0.323811,-0.849791) .. (-0.5,-0.866025)
        (0.5,0.866025) .. controls (0.574035,0.705324) and (0.612372,0.530489) .. (p2)
        (p1) .. controls (0.153231,-0.795575) and (0.323811,-0.849791) .. (0.5,-0.866025)
        (-0.5,0.866025) .. controls (-0.574035,0.705324) and (-0.612372,0.530489) .. (p3)
        (p1) -- (p4)
        (p2) .. controls (0.765603,0.265086) and (0.897846,0.144467) .. (1,0)
        (-1,0) .. controls (-0.897846,0.144467) and (-0.765603,0.265086) .. (p3)
        (p2) -- (p4)
        (p3) -- (p4);
      \foreach \i in {1,...,4}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
    \begin{scope}[name prefix=lc6-,shift={(2.55,0)}] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0,0);
      \coordinate (p2) at (0,0.618034);
      \coordinate (p3) at (-0.587785,0.190983);
      \coordinate (p4) at (-0.363271,-0.5);
      \coordinate (p5) at (0.363271,-0.5);
      \coordinate (p6) at (0.587785,0.190983);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) -- (p2)
        (p1) -- (p3)
        (p1) -- (p4)
        (p1) -- (p5)
        (p1) -- (p6)
        (p2) .. controls (-0.236106,0.541319) and (-0.441864,0.391826) .. (p3)
        (p2) .. controls (0.089331,0.740988) and (0.193077,0.852793) .. (0.309017,0.951057)
        (-0.309017,-0.951057) .. controls (-0.345057,-0.803412) and (-0.363271,-0.65198) .. (p4)
        (p2) .. controls (-0.089331,0.740988) and (-0.193077,0.852793) .. (-0.309017,0.951057)
        (0.309017,-0.951057) .. controls (0.345057,-0.803412) and (0.363271,-0.65198) .. (p5)
        (p2) .. controls (0.236106,0.541319) and (0.441864,0.391826) .. (p6)
        (p3) .. controls (-0.587785,-0.057273) and (-0.509193,-0.299157) .. (p4)
        (p3) .. controls (-0.677117,0.313937) and (-0.75139,0.447155) .. (-0.809017,0.587785)
        (0.809017,-0.587785) .. controls (0.657462,-0.576436) and (0.507813,-0.546964) .. (p5)
        (p3) .. controls (-0.732327,0.144019) and (-0.870718,0.0799) .. (-1,0)
        (1,0) .. controls (0.870718,0.0799) and (0.732327,0.144019) .. (p6)
        (p4) .. controls (-0.127166,-0.576715) and (0.127166,-0.576715) .. (p5)
        (p4) .. controls (-0.507813,-0.546964) and (-0.657462,-0.576436) .. (-0.809017,-0.587785)
        (0.809017,0.587785) .. controls (0.75139,0.447155) and (0.677117,0.313937) .. (p6)
        (p5) .. controls (0.509193,-0.299157) and (0.587785,-0.057273) .. (p6);
      \foreach \i in {1,...,6}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
  \end{tikzpicture}
  \caption{Optimal configurations of four lines (left) and six lines (right). The optimal configuration of five lines can be obtained by deleting any one of the six lines.}
  \label{fig:line-contacts-4-6}
\end{figure}

\begin{figure}
  \centering
  \begin{tikzpicture}[x=23mm,y=23mm,scale=1.1]
    \selectcolormodel{gray}
    \begin{scope}[name prefix=lc7-] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0,-0.707107);
      \coordinate (p2) at (0.612372,0.353553);
      \coordinate (p3) at (-0.612372,0.353553);
      \coordinate (p4) at (0,0);
      \coordinate (p5) at (-0.448288,-0.258819);
      \coordinate (p6) at (0.448288,-0.258819);
      \coordinate (p7) at (0,0.517638);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (-0.186185,-0.599613) and (-0.340794,-0.445004) .. (p5)
        (p1) .. controls (0.186185,-0.599613) and (0.340794,-0.445004) .. (p6)
        (p1) -- (0,-1)
        (0,1) -- (p7)
        (p2) -- (0.866025,0.5)
        (-0.866025,-0.5) -- (p5)
        (p2) .. controls (0.612372,0.138566) and (0.555782,-0.072634) .. (p6)
        (p2) .. controls (0.426188,0.461047) and (0.214988,0.517638) .. (p7)
        (p3) .. controls (-0.612372,0.138566) and (-0.555782,-0.072634) .. (p5)
        (p3) -- (-0.866025,0.5)
        (0.866025,-0.5) -- (p6)
        (p3) .. controls (-0.426188,0.461047) and (-0.214988,0.517638) .. (p7)
        (p4) -- (p5)
        (p4) -- (p6)
        (p4) -- (p7);
      \foreach \i in {1,...,7}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
    \begin{scope}[name prefix=lc8-,shift={(2.55,0)}] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0.465575,-0.62238);
      \coordinate (p2) at (0,0.258555);
      \coordinate (p3) at (-0.223915,-0.129277);
      \coordinate (p4) at (-0.499667,0.288483);
      \coordinate (p5) at (0.223915,-0.129277);
      \coordinate (p6) at (-0.174539,-0.649429);
      \coordinate (p7) at (0.812322,-0.031437);
      \coordinate (p8) at (0.456839,0.523012);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (0.539441,-0.659388) and (0.615244,-0.692399) .. (0.692655,-0.721269)
        (-0.692655,0.721269) .. controls (-0.643362,0.570761) and (-0.578691,0.425733) .. (p4)
        (p1) .. controls (0.396083,-0.452819) and (0.315351,-0.288085) .. (p5)
        (p1) .. controls (0.259854,-0.695949) and (0.036655,-0.705381) .. (p6)
        (p1) .. controls (0.644971,-0.470542) and (0.767274,-0.262107) .. (p7)
        (p2) .. controls (-0.082308,0.13386) and (-0.15708,0.004351) .. (p3)
        (p2) .. controls (-0.164763,0.288447) and (-0.332514,0.298495) .. (p4)
        (p2) .. controls (0.082308,0.13386) and (0.15708,0.004351) .. (p5)
        (p2) .. controls (0.142722,0.362272) and (0.295822,0.450898) .. (p8)
        (p3) .. controls (-0.332184,-0.001535) and (-0.424761,0.138718) .. (p4)
        (p3) .. controls (-0.074772,-0.138211) and (0.074772,-0.138211) .. (p5)
        (p3) .. controls (-0.226416,-0.303941) and (-0.209859,-0.478356) .. (p6)
        (p4) .. controls (-0.66659,0.268617) and (-0.8302,0.227014) .. (-0.986338,0.164734)
        (0.986338,-0.164734) .. controls (0.930906,-0.117039) and (0.872807,-0.072535) .. (p7)
        (p6) .. controls (-0.268817,-0.73496) and (-0.37106,-0.811277) .. (-0.479871,-0.877339)
        (0.479871,0.877339) .. controls (0.482733,0.75878) and (0.475025,0.640202) .. (p8)
        (p7) .. controls (0.755213,0.186221) and (0.630798,0.380272) .. (p8);
      \foreach \i in {1,...,8}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
  \end{tikzpicture}
  \caption{Optimal configurations of seven lines (left) and eight lines (right).}
  \label{fig:line-contacts-7-8}
\end{figure}

\begin{figure}
  \centering
  \begin{tikzpicture}[x=23mm,y=23mm,scale=1.1]
    \selectcolormodel{gray}
    \begin{scope}[name prefix=lc9a-] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0.543091,0.433101);
      \coordinate (p2) at (0.677224,-0.154572);
      \coordinate (p3) at (-0.543091,0.433101);
      \coordinate (p4) at (-0.677224,-0.154572);
      \coordinate (p5) at (-0.213001,0.048616);
      \coordinate (p6) at (0.213001,0.048616);
      \coordinate (p7) at (0,0.452783);
      \coordinate (p8) at (-0.301393,-0.625849);
      \coordinate (p9) at (0.301393,-0.625849);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (0.642562,0.253869) and (0.689078,0.050069) .. (p2)
        (p1) .. controls (0.662108,0.444332) and (0.781905,0.444594) .. (0.900969,0.433884)
        (-0.900969,-0.433884) .. controls (-0.835107,-0.334118) and (-0.76021,-0.24062) .. (p4)
        (p1) .. controls (0.440571,0.298678) and (0.330357,0.170302) .. (p6)
        (p1) .. controls (0.365269,0.476426) and (0.180492,0.483122) .. (p7)
        (p1) .. controls (0.580524,0.546634) and (0.607437,0.663369) .. (0.62349,0.781831)
        (-0.62349,-0.781831) .. controls (-0.51157,-0.739821) and (-0.40375,-0.687607) .. (p8)
        (p2) .. controls (0.76021,-0.24062) and (0.835107,-0.334118) .. (0.900969,-0.433884)
        (-0.900969,0.433884) .. controls (-0.781905,0.444594) and (-0.662108,0.444332) .. (p3)
        (p2) .. controls (0.789327,-0.113052) and (0.897374,-0.06131) .. (1,0)
        (-1,0) .. controls (-0.897374,-0.06131) and (-0.789327,-0.113052) .. (p4)
        (p2) .. controls (0.526533,-0.077943) and (0.371532,-0.0101) .. (p6)
        (p2) .. controls (0.599114,-0.344091) and (0.468779,-0.507525) .. (p9)
        (p3) .. controls (-0.642562,0.253869) and (-0.689078,0.050069) .. (p4)
        (p3) .. controls (-0.440571,0.298678) and (-0.330357,0.170302) .. (p5)
        (p3) .. controls (-0.365269,0.476426) and (-0.180492,0.483122) .. (p7)
        (p3) .. controls (-0.580524,0.546634) and (-0.607437,0.663369) .. (-0.62349,0.781831)
        (0.62349,-0.781831) .. controls (0.51157,-0.739821) and (0.40375,-0.687607) .. (p9)
        (p4) .. controls (-0.526533,-0.077943) and (-0.371532,-0.0101) .. (p5)
        (p4) .. controls (-0.599114,-0.344091) and (-0.468779,-0.507525) .. (p8)
        (p5) .. controls (-0.071017,0.051689) and (0.071017,0.051689) .. (p6)
        (p5) .. controls (-0.154843,0.189725) and (-0.083528,0.325044) .. (p7)
        (p6) .. controls (0.154843,0.189725) and (0.083528,0.325044) .. (p7)
        (p8) .. controls (-0.10452,-0.682943) and (0.10452,-0.682943) .. (p9);
      \foreach \i in {1,...,9}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
    \begin{scope}[name prefix=lc9b-,shift={(2.55,0)}] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0.144449,0.758737);
      \coordinate (p2) at (0.477867,0.275897);
      \coordinate (p3) at (0,-0.551793);
      \coordinate (p4) at (0,0.249342);
      \coordinate (p5) at (0.215936,-0.124671);
      \coordinate (p6) at (-0.72931,-0.254272);
      \coordinate (p7) at (-0.215936,-0.124671);
      \coordinate (p8) at (0.584861,-0.504465);
      \coordinate (p9) at (-0.477867,0.275897);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (0.293875,0.6279) and (0.408448,0.461981) .. (p2)
        (p1) .. controls (0.142395,0.836292) and (0.138481,0.913787) .. (0.132711,0.991155)
        (-0.132711,-0.991155) .. controls (-0.08157,-0.846876) and (-0.037283,-0.700258) .. (p3)
        (p1) .. controls (0.091169,0.590435) and (0.042997,0.420559) .. (p4)
        (p2) .. controls (0.318086,0.284776) and (0.157813,0.275869) .. (p4)
        (p2) .. controls (0.405666,0.133083) and (0.317816,-0.001264) .. (p5)
        (p2) .. controls (0.625083,0.317841) and (0.774201,0.352796) .. (0.924721,0.380646)
        (-0.924721,-0.380646) .. controls (-0.860603,-0.336965) and (-0.795448,-0.294829) .. (p6)
        (p3) .. controls (0.08758,-0.417858) and (0.160003,-0.274605) .. (p5)
        (p3) .. controls (-0.08758,-0.417858) and (-0.160003,-0.274605) .. (p7)
        (p3) .. controls (0.195864,-0.584717) and (0.396839,-0.568453) .. (p8)
        (p4) .. controls (0.078846,0.128764) and (0.150936,0.003901) .. (p5)
        (p4) .. controls (-0.078846,0.128764) and (-0.150936,0.003901) .. (p7)
        (p4) .. controls (-0.157813,0.275869) and (-0.318086,0.284776) .. (p9)
        (p5) .. controls (0.07209,-0.132664) and (-0.07209,-0.132664) .. (p7)
        (p5) .. controls (0.342716,-0.247516) and (0.465748,-0.374172) .. (p8)
        (p6) .. controls (-0.556916,-0.216263) and (-0.385713,-0.173043) .. (p7)
        (p6) .. controls (-0.690715,-0.059446) and (-0.604311,0.122735) .. (p9)
        (p7) .. controls (-0.317816,-0.001264) and (-0.405666,0.133083) .. (p9)
        (p8) .. controls (0.653053,-0.541463) and (0.722122,-0.576822) .. (0.79201,-0.610509)
        (-0.79201,0.610509) .. controls (-0.692631,0.494079) and (-0.5878,0.382417) .. (p9);
      \foreach \i in {1,...,9}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
  \end{tikzpicture}
  \caption{The two inequivalent optimal configurations of nine lines.}
  \label{fig:line-contacts-9a-9b}
\end{figure}

\begin{figure}
  \centering
  \begin{tikzpicture}[x=23mm,y=23mm,scale=1.1]
    \selectcolormodel{gray}
    \begin{scope}[name prefix=lc10-] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (-0.513257,0.179446);
      \coordinate (p2) at (-0.213537,-0.18023);
      \coordinate (p3) at (0.213537,-0.18023);
      \coordinate (p4) at (0.513257,0.179446);
      \coordinate (p5) at (0.321507,0.720984);
      \coordinate (p6) at (-0.321507,0.720984);
      \coordinate (p7) at (-0.70581,-0.363085);
      \coordinate (p8) at (0,-0.612801);
      \coordinate (p9) at (0.70581,-0.363085);
      \coordinate (p10) at (0,0.240079);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) .. controls (-0.428223,0.047905) and (-0.327585,-0.072865) .. (p2)
        (p1) .. controls (-0.493189,0.372611) and (-0.427463,0.558232) .. (p6)
        (p1) .. controls (-0.619556,0.016431) and (-0.685556,-0.16953) .. (p7)
        (p1) .. controls (-0.646872,0.256413) and (-0.777676,0.338158) .. (-0.905417,0.424524)
        (0.905417,-0.424524) .. controls (0.838553,-0.405126) and (0.772009,-0.384643) .. (p9)
        (p2) .. controls (-0.071395,-0.191317) and (0.071395,-0.191317) .. (p3)
        (p2) .. controls (-0.375071,-0.247856) and (-0.539299,-0.308859) .. (p7)
        (p2) .. controls (-0.159537,-0.332282) and (-0.087867,-0.477467) .. (p8)
        (p3) .. controls (0.327585,-0.072865) and (0.428223,0.047905) .. (p4)
        (p3) .. controls (0.159537,-0.332282) and (0.087867,-0.477467) .. (p8)
        (p3) .. controls (0.375071,-0.247856) and (0.539299,-0.308859) .. (p9)
        (p4) .. controls (0.493189,0.372611) and (0.427463,0.558232) .. (p5)
        (p4) .. controls (0.646872,0.256413) and (0.777676,0.338158) .. (0.905417,0.424524)
        (-0.905417,-0.424524) .. controls (-0.838553,-0.405126) and (-0.772009,-0.384643) .. (p7)
        (p4) .. controls (0.619556,0.016431) and (0.685556,-0.16953) .. (p9)
        (p5) .. controls (0.112621,0.789353) and (-0.112621,0.789353) .. (p6)
        (p5) .. controls (0.443562,0.740432) and (0.567854,0.741328) .. (0.690176,0.723641)
        (-0.690176,-0.723641) .. controls (-0.71313,-0.604883) and (-0.718398,-0.483384) .. (p7)
        (p5) .. controls (0.313246,0.801079) and (0.300298,0.88062) .. (0.28273,0.959199)
        (-0.28273,-0.959199) .. controls (-0.176204,-0.854328) and (-0.081402,-0.738179) .. (p8)
        (p6) .. controls (-0.313246,0.801079) and (-0.300298,0.88062) .. (-0.28273,0.959199)
        (0.28273,-0.959199) .. controls (0.176204,-0.854328) and (0.081402,-0.738179) .. (p8)
        (p6) .. controls (-0.443562,0.740432) and (-0.567854,0.741328) .. (-0.690176,0.723641)
        (0.690176,-0.723641) .. controls (0.71313,-0.604883) and (0.718398,-0.483384) .. (p9);
      \path[draw=black!72,fill=black!24,line width=.55pt] (-0.054451,0.270631)
        .. controls (-0.052864,0.250012) and (-0.052359,0.229325) .. (-0.052939,0.208654)
        .. controls (-0.034674,0.199895) and (-0.01699,0.189969) .. (0,0.178938)
        .. controls (0.01699,0.189969) and (0.034674,0.199895) .. (0.052939,0.208654)
        .. controls (0.052359,0.229325) and (0.052864,0.250012) .. (0.054451,0.270631)
        .. controls (0.035877,0.280679) and (0.017712,0.291466) .. (0,0.302965)
        .. controls (-0.017712,0.291466) and (-0.035877,0.280679) .. (-0.054451,0.270631)
        -- cycle;
      \foreach \i in {1,...,10}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
    \begin{scope}[name prefix=lc11-,shift={(2.55,0)}] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (0,0);
      \coordinate (p2) at (0,0.792334);
      \coordinate (p3) at (-0.465723,-0.641012);
      \coordinate (p4) at (-0.753555,0.244845);
      \coordinate (p5) at (0.465723,-0.641012);
      \coordinate (p6) at (0.753555,0.244845);
      \coordinate (p7) at (0,-0.408124);
      \coordinate (p8) at (0.388149,-0.126117);
      \coordinate (p9) at (-0.388149,-0.126117);
      \coordinate (p10) at (0.239889,0.330179);
      \coordinate (p11) at (-0.239889,0.330179);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) -- (p7)
        (p1) -- (p8)
        (p1) -- (p9)
        (p1) -- (p10)
        (p1) -- (p11)
        (p2) .. controls (0.095157,0.859299) and (0.199157,0.912718) .. (0.309017,0.951057)
        (-0.309017,-0.951057) .. controls (-0.375361,-0.855465) and (-0.4281,-0.75112) .. (p3)
        (p2) .. controls (-0.095157,0.859299) and (-0.199157,0.912718) .. (-0.309017,0.951057)
        (0.309017,-0.951057) .. controls (0.375361,-0.855465) and (0.4281,-0.75112) .. (p5)
        (p2) .. controls (0.102593,0.651127) and (0.183454,0.495346) .. (p10)
        (p2) .. controls (-0.102593,0.651127) and (-0.183454,0.495346) .. (p11)
        (p3) .. controls (-0.582067,-0.639256) and (-0.697603,-0.621343) .. (-0.809017,-0.587785)
        (0.809017,0.587785) .. controls (0.806503,0.471455) and (0.787837,0.356038) .. (p6)
        (p3) .. controls (-0.299723,-0.587075) and (-0.14274,-0.508575) .. (p7)
        (p3) .. controls (-0.465723,-0.46647) and (-0.439575,-0.292912) .. (p9)
        (p4) .. controls (-0.787837,0.356038) and (-0.806503,0.471455) .. (-0.809017,0.587785)
        (0.809017,-0.587785) .. controls (0.697603,-0.621343) and (0.582067,-0.639256) .. (p5)
        (p4) .. controls (-0.846647,0.175039) and (-0.929589,0.092636) .. (-1,0)
        (1,0) .. controls (0.929589,0.092636) and (0.846647,0.175039) .. (p6)
        (p4) .. controls (-0.650961,0.103637) and (-0.527793,-0.021405) .. (p9)
        (p4) .. controls (-0.587555,0.298781) and (-0.414412,0.327545) .. (p11)
        (p5) .. controls (0.299723,-0.587075) and (0.14274,-0.508575) .. (p7)
        (p5) .. controls (0.465723,-0.46647) and (0.439575,-0.292912) .. (p8)
        (p6) .. controls (0.650961,0.103637) and (0.527793,-0.021405) .. (p8)
        (p6) .. controls (0.587555,0.298781) and (0.414412,0.327545) .. (p10);
      \foreach \i in {1,...,11}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
  \end{tikzpicture}
  \caption{Optimal configurations of ten lines (left) and eleven lines (right).
    The shaded region shows where the ten-line rattler can move with the other nine lines fixed.}
  \label{fig:line-contacts-10-11}
\end{figure}

\begin{figure}
  \centering
  \begin{tikzpicture}[x=23mm,y=23mm,scale=1.1]
    \selectcolormodel{gray}
    \begin{scope}[name prefix=lc12-] 
      \shadedraw[inner color=white,outer color=black!6,draw=black!48,line width=.52pt] (0,0) circle[radius=1];
      \coordinate (p1) at (-0.635665,0.263301);
      \coordinate (p2) at (0.635665,-0.263301);
      \coordinate (p3) at (-0.635665,-0.263301);
      \coordinate (p4) at (0.635665,0.263301);
      \coordinate (p5) at (0.263301,-0.635665);
      \coordinate (p6) at (-0.263301,0.635665);
      \coordinate (p7) at (-0.263301,-0.635665);
      \coordinate (p8) at (0.263301,0.635665);
      \coordinate (p9) at (-0.19186,-0.19186);
      \coordinate (p10) at (-0.19186,0.19186);
      \coordinate (p11) at (0.19186,-0.19186);
      \coordinate (p12) at (0.19186,0.19186);
      \draw[draw=black!72,line width=.78pt,line cap=round]
        (p1) -- (-0.92388,0.382683)
        (0.92388,-0.382683) -- (p2)
        (p1) .. controls (-0.679016,0.090444) and (-0.679016,-0.090444) .. (p3)
        (p1) .. controls (-0.54409,0.416184) and (-0.416184,0.54409) .. (p6)
        (p1) .. controls (-0.486417,0.248515) and (-0.338208,0.224657) .. (p10)
        (p2) .. controls (0.679016,-0.090444) and (0.679016,0.090444) .. (p4)
        (p2) .. controls (0.54409,-0.416184) and (0.416184,-0.54409) .. (p5)
        (p2) .. controls (0.486417,-0.248515) and (0.338208,-0.224657) .. (p11)
        (p3) -- (-0.92388,-0.382683)
        (0.92388,0.382683) -- (p4)
        (p3) .. controls (-0.54409,-0.416184) and (-0.416184,-0.54409) .. (p7)
        (p3) .. controls (-0.486417,-0.248515) and (-0.338208,-0.224657) .. (p9)
        (p4) .. controls (0.54409,0.416184) and (0.416184,0.54409) .. (p8)
        (p4) .. controls (0.486417,0.248515) and (0.338208,0.224657) .. (p12)
        (p5) -- (0.382683,-0.92388)
        (-0.382683,0.92388) -- (p6)
        (p5) .. controls (0.090444,-0.679016) and (-0.090444,-0.679016) .. (p7)
        (p5) .. controls (0.248515,-0.486417) and (0.224657,-0.338208) .. (p11)
        (p6) .. controls (-0.090444,0.679016) and (0.090444,0.679016) .. (p8)
        (p6) .. controls (-0.248515,0.486417) and (-0.224657,0.338208) .. (p10)
        (p7) -- (-0.382683,-0.92388)
        (0.382683,0.92388) -- (p8)
        (p7) .. controls (-0.248515,-0.486417) and (-0.224657,-0.338208) .. (p9)
        (p8) .. controls (0.248515,0.486417) and (0.224657,0.338208) .. (p12)
        (p9) .. controls (-0.201263,-0.064126) and (-0.201263,0.064126) .. (p10)
        (p9) .. controls (-0.064126,-0.201263) and (0.064126,-0.201263) .. (p11)
        (p10) .. controls (-0.064126,0.201263) and (0.064126,0.201263) .. (p12)
        (p11) .. controls (0.201263,-0.064126) and (0.201263,0.064126) .. (p12);
      \foreach \i in {1,...,12}
        \fill[fill=black!92] (p\i) circle[radius=.031];
    \end{scope}
  \end{tikzpicture}
  \caption{The optimal configuration of twelve lines.}
  \label{fig:line-contacts-12}
\end{figure}

By contrast, the four-dimensional arguments and the seven-line argument in $\R^3$ can be checked by hand, and the Lean verification in these cases is just for the sake of completeness. In the remainder of this introduction, we will explain these proofs.

The orthoplex bound used in these proofs is based on an embedding of $\RP^{d-1}$ into the space of $d \times d$ symmetric matrices under the trace inner product $\ip{A}{B} = \tr(AB)$, which takes a unit vector $x_i$ spanning a line to the matrix $M_i = x_i x_i^{\mathsf{T}} - I_d/d$. Then
\[
\ip{M_i}{M_j} = \ip{x_i}{x_j}^2 - \frac{1}{d},
\]
and the matrices $M_1,\dots,M_N$ are contained in the subspace of matrices with trace zero, which has dimension
\[
D = \frac{d(d+1)}{2} - 1.
\]

Now suppose the line configuration has coherence at most $1/\sqrt{d}$, as is the case for the optimal configurations of $7$ lines in $\R^3$ and $11$ or $12$ lines in $\R^4$. We turn the lines into vertices of a graph by placing an edge between each pair with $|\ip{x_i}{x_j}| < 1/\sqrt{d}$ (i.e., for $i \ne j$, there is an edge when $\ip{M_i}{M_j}<0$ and no edge when $\ip{M_i}{M_j} = 0$). When we refer to the Gram matrix of a set of lines in this section, we will mean the Gram matrix of the corresponding matrices $M_i$ (later sections use a different convention).

\begin{lemma} \label{lemma:linearalgebra}
Let $G$ be the Gram matrix of a connected component of the graph formed by the lines, and suppose $G$ is singular. Then $\dim \ker G = 1$, the kernel is spanned by a vector with positive entries, and there exist positive weights $\alpha_i$ such that
\[
\sum_i \alpha_i x_i x_i^{\mathsf{T}} = I_d,
\]
where the sum is over $i$ for which $\R x_i$ is in the connected component. The connected component must have size at least~$d$, and if it has size $d$, then it consists of $d$ orthogonal lines.
\end{lemma}

\begin{proof}
Suppose $v \in \ker G \setminus\{0\}$, and let $w$ have entries $w_i = |v_i|$ for $i$ in the index set of $v$ (i.e., the indices of lines contained in the connected component). Then $w^{\mathsf{T}} G w \le v^{\mathsf{T}}G v = 0$, because $G$ has nonpositive entries outside the diagonal, and so $G w = 0$ since $G$ is symmetric and positive semidefinite. If $w_i=0$ for some $i$, then
\[
\sum_{j \ne i} G_{i,j} w_j = (Gw)_i = 0,
\]
and all the terms in the sum are nonpositive. Thus, $w_j=0$ whenever $w_i=0$ and $G_{i,j}<0$, and connectedness implies that $w=0$ if any entry $w_i$ vanishes. We conclude that $\ker G$ must be one-dimensional, since otherwise it would contain a nonzero vector that vanishes in some coordinate, and it is generated by a positive vector $w$.

Setting $\alpha_i = d w_i/\sum_j w_j$ turns $Gw = 0$ into
\begin{equation}
\label{eq:frameid0}
\sum_i \alpha_i x_i x_i^{\mathsf{T}} = I_d.
\end{equation}
The rank of $\sum_i \alpha_i x_i x_i^{\mathsf{T}}$ is therefore $d$, and so the connected component must have size at least $d$. If it has size~$d$, then the lines in the connected component must be orthogonal: if we let the matrix $A$ have columns $\sqrt{\alpha_i} x_i$, then $A A^{\mathsf{T}} = I_d$ by \eqref{eq:frameid0}, and therefore $A^{\mathsf{T}} A = I_d$, which implies that the columns of $A$ are orthonormal.
\end{proof}

The Gram matrix of the entire line configuration is an $N \times N$ matrix with rank at most $D$, and it has a block decomposition into blocks corresponding to the connected components. Thus, there must be at least $N-D$ connected components that have singular Gram matrices, which we will call singular connected components.

We can now prove the orthoplex bound for the special case of projective space. If the coherence were strictly less than $1/\sqrt{d}$ with $N > D+1$, then the graph would be complete, which would contradict having at least $N-D$ singular connected components. The inequality $N>D+1$ holds for $(N,d) \in \{(7,3),\,(11,4),\,(12,4)\}$ so the optimal coherence in each of these cases is $1/\sqrt{d}$, and all that remains is to classify the configurations that achieve coherence $1/\sqrt{d}$.

\subsection{Seven lines in $\R^3$}

Lemma~\ref{lemma:linearalgebra} is already enough to give a simple proof of optimality and uniqueness for the optimal configurations of seven lines in $\R^3$. There must be at least $N-D=2$ singular connected components, each containing at least three lines, and therefore there must be a singular connected component of size three. The corresponding vectors form an orthonormal basis, and all the other vectors have coordinates $\pm 1/\sqrt{3}$ with respect to this basis, because the corresponding Gram matrix entries must be $0$. The eight choices of signs yield a unique set of four lines, and the configuration is unique up to isometry.

\subsection{Twelve lines in $\R^4$}

The proof is equally simple for twelve lines in $\R^4$. There must be at least $N-D=3$ singular connected components, each of size at least four and therefore equal to four. If we choose one component to form an orthonormal basis, then all the remaining vectors must have coordinates $\pm 1/2$ with respect to this basis, and the sixteen choices of signs yield a unique set of eight lines. The resulting line configuration is the diagonals of a regular $24$-cell.

\subsection{Eleven lines in $\R^4$}

The same argument works for eleven lines in $\R^4$, provided that there is a singular connected component of size four, and it yields eleven of the twelve $24$-cell diagonals (all deletions are equivalent by symmetry). However, it is also possible that every singular connected component might have size five or greater. They cannot all have size six or greater, since there must be at least two of them and there are only eleven lines.

The remaining case of size five will give the Cohn--Woo configuration. We will number the lines so that $x_1,\dots,x_5$ correspond to a singular connected component, and we will call the other six lines \emph{external lines}. By Lemma~\ref{lemma:linearalgebra}, there are positive weights $\alpha_i$ with
\begin{equation}
\label{eq:frameid}
\sum_{i=1}^5 \alpha_i x_i x_i^{\mathsf{T}} = I_4,
\end{equation}
and so $x_1,\dots,x_5$ must span $\R^4$. They have a unique linear dependence $\sum_i c_i x_i = 0$, up to scaling, and we can ensure that $c_i \ge 0$ by replacing $x_i$ with $-x_i$ whenever $c_i<0$.

For each unit vector representative $y$ of an external line, let $s_i(y) = 2 \ip{x_i}{y} \in \{\pm 1\}$ for $1 \le i \le 5$. These signs satisfy $\sum_i c_i s_i(y) = 0$, and they completely determine $y$ because $x_1,\dots,x_5$ span $\R^4$.

First, we will show that all positive coefficients $c_i$ must be equal. The vectors $x_1,\dots,x_5$ are nonzero, and thus there are at least two nonzero coefficients $c_i$ and $c_j$ in the linear dependence. Given such an $i$ and $j$, there must be two distinct external lines $\R y$ and $\R z$ with $(s_k(y))_{k \not \in \{i,j\}}=\pm(s_k(z))_{k \not \in \{i,j\}}$, because there are six external lines and only four sign patterns up to a factor of $\pm 1$. By replacing $z$ with $-z$ if necessary, we can assume that $s_k(y) = s_k(z)$ for all $k \not \in \{i,j\}$. It then follows that $(s_i(y),s_j(y))$ and $(s_i(z),s_j(z))$ must differ, and they cannot differ in just one sign, because $\sum_\ell c_\ell s_\ell(y) = \sum_\ell c_\ell s_\ell(z) = 0$. We must therefore have $(s_i(y),s_j(y)) = -(s_i(z),s_j(z))$, which implies that $c_i s_i(y) + c_j s_j(y) = 0$. Because $c_i$ and $c_j$ are nonnegative, we conclude that $c_i=c_j$, as desired.

There must be an even number of positive coefficients, so that the signs can sum to zero, and there cannot be just two, since $x_i + x_j = 0$ would imply that $\R x_i = \R x_j$. Thus, we can relabel the lines so that the linear dependence is
\[
x_1+x_2+x_3+x_4 = 0,
\]
with $x_1,\dots,x_4$ spanning a three-dimensional space $V$. If we apply \eqref{eq:frameid} to a nonzero vector $y$ orthogonal to $V$, then we obtain $\alpha_5 x_5 \ip{x_5}{y} = y$, and thus $x_5$ must be orthogonal to $V$. Furthermore, $\alpha_1+\dots+\alpha_4=3$ follows from taking the trace on $V$.

Next we will show that $x_1,\dots,x_4$ form a regular tetrahedron. For $i \ne j$, let $m_{i,j} = (x_i+x_j)/2$ be the midpoint of the edge between $x_i$ and $x_j$. If $\{1,2,3,4\} = \{i,j,k,\ell\}$, then $m_{i,j} = -m_{k,\ell}$ since $x_1+x_2+x_3+x_4=0$. Furthermore,
\[
\ip{x_i-x_j}{m_{i,j}}=\frac{\|x_i\|^2-\|x_j\|^2}{2}=0,
\]
so $x_i$ and $x_j$ have the same projection onto the line $\R m_{i,j}$. Since their average is $m_{i,j}$, both must project to $m_{i,j}$, and similarly $x_k$ and $x_\ell$ both project to $-m_{i,j}$. In particular,
\[
\ip{x_i}{m_{i,j}} = \ip{x_j}{m_{i,j}} = \|m_{i,j}\|^2
\quad \text{and} \quad
\ip{x_k}{m_{i,j}} = \ip{x_\ell}{m_{i,j}} = -\|m_{i,j}\|^2.
\]
We can now determine $\|m_{i,j}\|$ by applying \eqref{eq:frameid} to $m_{i,j}$ and taking the inner product with $m_{i,j}$ to obtain
\begin{align*}
\|m_{i,j}\|^2 &= \alpha_1\ip{x_1}{m_{i,j}}^2+\alpha_2\ip{x_2}{m_{i,j}}^2+\alpha_3\ip{x_3}{m_{i,j}}^2+\alpha_4\ip{x_4}{m_{i,j}}^2\\
&= (\alpha_1+\alpha_2+\alpha_3+\alpha_4) \|m_{i,j}\|^4\\
&= 3 \|m_{i,j}\|^4.
\end{align*}
We cannot have $m_{i,j}=0$, since that would mean $\R x_i = \R x_j$, so $\|m_{i,j}\|^2 = 1/3$ and therefore $\ip{x_i}{x_j} = 2\|m_{i,j}\|^2 - 1 = -1/3$. The four points $x_1,\dots,x_4$ therefore form a regular tetrahedron, as desired.

Each of the six external lines is of the form $\R y$ for a unit vector $y$ with $\ip{x_i}{y} = \pm1/2$ for $1 \le i \le 5$, with the signs being $s_i(y)$ from above, and without loss of generality we can choose $y$ so that $\ip{x_5}{y} =1/2$. Because $x_1+\dots+x_4=0$, we must have $s_1(y)+\dots+s_4(y)=0$, so two of $s_1(y),\dots,s_4(y)$ are positive and two are negative. This constraint pins down the only six possible external lines: if $s_i(y) = s_j(y) = 1$ with $i<j$, then
\[
y = \frac{3}{2} m_{i,j} + \frac{1}{2} x_5,
\]
and the resulting line configuration is isometric to the Cohn--Woo configuration from Appendix~A of \cite{CW12}. It is not isometric to eleven of the $24$-cell's diagonals, because $|\langle x_1, x_2 \rangle| = 1/3$, while only $0$ and $1/2$ can occur for distinct diagonals of the $24$-cell.

This completes the proofs for $7$ lines in $\R^3$ and $11$ or $12$ in $\R^4$. The rest of this document consists of an AI-written account of the Lean proofs of the classification theorems.

\section{Results, conventions, and the organization of the proof}
\label{sec:results}

\begingroup
\Urlmuskip=0mu plus 2mu minus .5mu\relax
\tolerance=1200\relax
\setlength{\emergencystretch}{2em}

Represent \(N\) distinct lines in \(\R^d\) by unit vectors
\(X=(x_1,\ldots,x_N)\). Their \emph{coherence} is
\[
 \coh(X)=\max_{i<j}{}\abs{\ip{x_i}{x_j}}.
\]
For \(N=1\), set \(\coh(X)=0\).
For \(N\geq2\), the least unoriented angle is \(\arccos\coh(X)\).
Equivalence means an orthogonal transformation, a permutation, and
independent changes of representative signs. Equal Gram matrices give
orthogonally equivalent configurations, even when the vectors do not span
the ambient space.
Indeed, the map \(\sum_i a_i x_i\mapsto\sum_i a_i y_i\) between their
spans is well defined: the squared norm of either sum is the same
quadratic form in the coefficients. The same Gram identity shows that
this map preserves inner products. Completing orthonormal bases of the
two spans extends it to an orthogonal transformation of \(\R^d\).
For unoriented lines in odd dimension, restricting to proper rotations
does not change equivalence, since \(Q\) and \(-Q\) act identically on
lines.

\begin{theorem}\label{thm:main3}
The optimal coherences in \(\R^3\), and all their equality cases, are
listed in Table~\ref{tab:results}. Every size except nine and ten has
a unique optimum. Nine lines have exactly the two displayed classes.
The ten-line entry denotes the entire closed family specified in
Section~\ref{sec:ten}, including its boundary.
\end{theorem}

\begin{table}[ht]
\caption{Optimal line packings in three dimensions. For \(N=1\) there
is no pairwise angle to optimize; the convention only fills the table.}
\label{tab:results}
\centering
\begin{tabular}{@{}cll@{}}
\toprule
\(N\)&Optimal coherence&Equality cases\\
\midrule
1&\(0\), by convention&Any single line\\
2&\(0\)&Two perpendicular lines\\
3&\(0\)&An orthonormal basis\\
4&\(1/3\)&Four cube diagonals\\
5&\(1/\sqrt5\)&Five of the six icosahedral lines\\
6&\(1/\sqrt5\)&Six icosahedral lines\\
7&\(1/\sqrt3\)&Three axes and four cube diagonals\\
8&\(c_8=0.647588978734\ldots\)&The Gram matrix \eqref{eq:gram8}\\
9&\(c_9=0.669362319\ldots\)&The two matrices \eqref{eq:gram9a}, \eqref{eq:gram9b}\\
10&\(c_{10}=(\sqrt{33}-3)/4\)&A fixed nine-line core and one admissible line\\
11&\(c_{11}=0.714434\ldots\)&A pole and two staggered pentagons\\
12&\(c_{12}=(7+4\sqrt2)/17\)&The rhombicuboctahedral lines\\
\bottomrule
\end{tabular}
\end{table}

Fejes T\'oth solved the four- and five-line cases, obtained the six-line
case from the regular icosahedron, and credited A.~Heppes with the
seven-line conjecture~\cite[pp.~437--439]{FT65}. Conway, Hardin, and
Sloane proved optimality for seven lines~\cite{CHS96}, and Cohn and
Woo proved uniqueness~\cite{CW12}. Mixon and Parshall proved the
eight-line classification~\cite{MP22}. For nine through twelve lines,
Theorem~\ref{thm:main3} proves optimality of the configurations
reported in \cite[Table~1]{CHS96} and determines all equality cases.

Throughout the proof, \(c_N\) denotes the proposed value in
Table~\ref{tab:results}. In particular \(c_8,c_9,c_{11}\) are the unique roots in the indicated rational
intervals of the following polynomials:
\begin{align}
 P_8(c)&=1537c^9+677c^8-584c^7-80c^6+146c^5
          \notag\\[-2pt]
       &\hspace{1.5em}-78c^4-80c^3-8c^2+5c+1,\label{eq:p8}\\
 P_9(c)&=13c^3+c^2-5c-1,\label{eq:p9}\\
 P_{11}(c)&=5c^6+200c^5-115c^4-40c^3+15c^2-1.\label{eq:p11}
\end{align}
The respective intervals are
\[
 (0.647588,0.647589),\qquad
 (0.669362,0.669363),\qquad
 (0.714434,0.714435).
\]
Each decimal endpoint here is an exact rational number. Direct rational
evaluation gives a negative value at the left endpoint and a positive
value at the right endpoint. For a short monotonicity certificate, expand
\(P_N(a_N+t)\), with
\[
 a_8=16/25,\qquad a_9=33/50,\qquad a_{11}=71/100.
\]
Every nonconstant coefficient in each expansion is strictly positive.
The coefficient of \(t\) is, respectively,
\[
 \frac{35436775921093}{152587890625},\qquad
 \frac{33271}{2500},\qquad
 \frac{55698438053}{1000000000}.
\]
All coefficients are reconstructed from the displayed polynomials by
the formula \(\sum_{j\geq i}p_j\binom ji a_N^{j-i}\) for the coefficient
of \(t^i\). Thus \(P_N\) is strictly increasing on
\([a_N,\infty)\), which contains the prescribed interval.
The intermediate value theorem and strict monotonicity give existence
and uniqueness. Irreducibility is unnecessary. These exact calculations
are formalized in \filepath{LinePackings/Arithmetic/AlgebraicParameters.lean}.

\begin{theorem}\label{thm:main4}
The optimal coherence of eleven lines in \(\R^4\) is \(1/2\). Exactly
two congruence classes attain it: the twelve-line 24-cell code with
one line deleted, and the Cohn--Woo code described in
Section~\ref{sec:four}. The optimal coherence for twelve lines in \(\R^4\)
is also \(1/2\), attained only by the 24-cell up to congruence.
\end{theorem}

Cohn and Woo exhibited both eleven-line configurations and observed
that the orthoplex bound proves their optimality~\cite[Appendix~A]{CW12}.
The new assertion for eleven lines is that these two exhaust the
equality cases. For twelve lines, Anstreicher proved that the 24-cell
is the unique antipodal kissing configuration of size 24 in
\(\R^4\)~\cite{A02}. For arbitrary kissing configurations in \(\R^4\),
Musin proved that the maximum size is 24~\cite{M08}, and de Laat,
Leijenhorst, and de Muinck Keizer proved that the 24-cell is the
unique maximizer up to congruence~\cite{dLLdMK24}.

The numerical orthoplex bound by itself does not classify equality
cases. Section~\ref{sec:projectors} supplies the additional rank-one
projector argument, resolving both seven lines in \(\R^3\) and eleven
lines in \(\R^4\).

For five lines and for eight through twelve lines we use a common
selection argument.
First construct the proposed equality families and prove their uniform
local isolation. If any other competitive configuration exists, minimize
its sorted absolute inner products lexicographically outside these
families. For five lines, the strict contact stars already suffice for
a short signed-graph proof. In the larger cases we use the connected
antipodal contact core and its convex disk faces to enumerate the full
signed map. The census includes smaller cores, and the case analysis
accounts for all lines absent from the core. Every case either
contradicts the selection conditions or forces membership in a
proposed family. Since each family member attains the proposed
coherence, this proves the lower bound and exhausts the equality cases.

Sections~\ref{sec:census}--\ref{sec:intervals} give the mathematical
rules used in the finite checks. Section~\ref{sec:casecoverage} shows
how the census and certificate theorems apply to the selected packing.
Section~\ref{sec:assembly} combines that argument with the explicit
constructions to prove the classifications.

All file paths are relative to the root of the accompanying
\filepath{LinePackings/} package. The definitions of packings, coherence,
and congruence are in \filepath{LinePackings/Basic.lean}. The root module
\filepath{LinePackings.lean} imports the three- and four-dimensional
classification modules. The proofs share geometry, arithmetic, and
optimality lemmas, with the finite enumeration in
\filepath{LinePackings/Census/} and the certificate checks in
\filepath{LinePackings/Certificates/}.

\section{Matrix bounds and their equality cases}
\label{sec:matrix}

\subsection{The trace bound}

For \(d\geq1\), let \(G=(\ip{x_i}{x_j})\) and
\(A=\sum_i x_ix_i^T\). Expanding the finite sums gives
\[
 \sum_a A_{aa}=N,\qquad
 \tr(G^2)=\sum_{i,j}\ip{x_i}{x_j}^2=\sum_{a,b}A_{ab}^2.
\]
Cauchy--Schwarz applied to the diagonal entries gives
\(N^2\leq d\sum_a A_{aa}^2\leq d\sum_{a,b}A_{ab}^2\).
Bounding each off-diagonal Gram entry by the coherence therefore yields
\begin{equation}\label{eq:tracebound}
 \frac{N^2}{d}\leq\tr(G^2)
 \leq N+N(N-1)\coh(X)^2.
\end{equation}
For \(N>1\), rearranging gives the Welch bound~\cite{W74},
\(\coh(X)^2\geq (N-d)/(d(N-1))\).
Equality in the lower bound holds exactly when \(A=(N/d)I\):
the off-diagonal squares must vanish and the diagonal entries must
all agree. Equivalently, expanding squares gives
\[
 \sum_{a,b}\bigl(A_{ab}-(N/d)\delta_{ab}\bigr)^2
     =\tr(G^2)-N^2/d.
\]
Equality in the upper bound holds exactly when every off-diagonal
absolute Gram entry equals \(\coh(X)\).
Moreover \(A=(N/d)I\) implies \(G^2=(N/d)G\), directly by
matrix multiplication. These finite-sum arguments give all the
equality information needed below without invoking spectral theory.
For \(N=1,2,3\) in \(\R^3\), the first \(N\) coordinate vectors
represent distinct lines of coherence zero. Coherence is nonnegative,
so these attain the minimum. If another unit family has coherence zero,
its Gram matrix is the identity: this is immediate for a singleton,
and every off-diagonal entry vanishes for \(N=2,3\).
Equality of Gram matrices therefore makes it congruent to the coordinate
family. Conversely, orthogonal transformations, permutations, and sign
changes preserve absolute inner products and hence coherence. This proves
both directions of the classification for these three sizes.

For \(N=4\), \eqref{eq:tracebound} gives \(c\geq1/3\).
At equality every off-diagonal Gram entry has absolute value \(1/3\)
and \(G^2=(4/3)G\). Switch representative signs to obtain a Gram matrix
\(H\) with \(H_{01}=H_{02}=H_{03}=-1/3\). Sign changes preserve
the quadratic identity. Write
\(a=H_{12}\), \(b=H_{13}\), and \(c'=H_{23}\).
The \((0,1),(0,2),(0,3)\) entries of \(H^2=(4/3)H\) give
\[
 a+b=a+c'=b+c'=-2/3.
\]
Thus \(a=b=c'=-1/3\), which determines the signed Gram matrix.
The four unit vectors \((1,\pm1,\pm1)/\sqrt3\), ordered as
\((1,1,1),(1,1,-1),(1,-1,1),(1,-1,-1)\), have precisely this
Gram matrix after sign changes \((1,-1,-1,1)\). They are distinct
lines with coherence \(1/3\). Gram equivalence and invariance of
coherence prove optimality and the full four-line classification.

For \(N=6\), the bound is \(c\geq1/\sqrt5\). At equality switch
representative signs so that the resulting Gram matrix \(H\) has
\(H_{0i}=c\) for \(i\ne0\), and write \(H=I+cS\).
Then \(S\) has zero diagonal and off-diagonal entries \(\pm1\).
The \((0,i)\) equation in \(H^2=2H\) gives
\(c^2\sum_{j=1}^5 S_{ij}=0\) for \(i=1,\ldots,5\).
Thus exactly two of the other four entries in each such row are
positive, and the positive-entry graph
on the other five indices is 2-regular. It is a five-cycle, since
a simple cycle has length at least three. Indeed, following the unused
edge at each visited vertex eventually closes a cycle. No further vertex
can join that cycle, since its vertices already have degree two.
Thus every component is a cycle, and two components would require at
least six vertices. This determines \(S\) up to
switching and permutation, proving uniqueness.

The Lean proof verifies this last finite assertion directly. Encode
the ten entries \(S_{ij}\), \(1\leq i<j\leq5\), in lexicographic
order by ten bits, assigning \(+1\) to true and \(-1\) to false.
Complete the symmetric matrix with zero diagonal and \(S_{0i}=1\).
For each of the \(2^{10}\) bit strings, test the five integer row
sums \(\sum_{j=1}^5S_{ij}=0\). If they vanish, test the twelve
orders \((1,q_2,q_3,q_4,q_5)\), where \((q_2,q_3,q_4,q_5)\)
ranges over permutations of \((2,3,4,5)\) with \(q_2<q_5\).
In at least one order the positive entries are exactly the five
cycle edges. These exact finite tests are evaluated by the Lean
kernel; the full identity \(S^2=5I\) is not needed.

The six representatives
\begin{equation}\label{eq:icosahedron}
 (0,1,\pm\varphi),\quad (1,\pm\varphi,0),\quad(\varphi,0,\pm1),
 \qquad \varphi=\frac{1+\sqrt5}{2},
\end{equation}
normalized by \(\sqrt{1+\varphi^2}\), realize it. Five of these lines
give the five-line construction; its optimality and uniqueness require
the separate six-case argument of Section~\ref{sec:five}.
For the arithmetic checks below, one convenient signed ordering of
that five-line construction has Gram matrix
\begin{equation}\label{eq:gram5}
 G_5=\begin{pmatrix}
 1&c&-c&c&-c\\
 c&1&c&c&-c\\
 -c&c&1&c&c\\
 c&c&c&1&c\\
 -c&-c&c&c&1
 \end{pmatrix},\qquad c=1/\sqrt5.
\end{equation}

\subsection{A positive-kernel lemma}\label{sec:projectors}

Conway, Hardin, and Sloane obtained the projective orthoplex bound by
applying Rankin's spherical bound~\cite{R55} to centered projection
matrices~\cite[\S~5]{CHS96}. We use the Gram matrix of these projectors
to recover additional information at equality.

\begin{lemma}\label{lem:zmatrix}
Let \(M\) be symmetric positive semidefinite, with nonpositive
off-diagonal entries. If the graph joining \(i,j\) whenever \(M_{ij}<0\)
is connected, then \(\dim\ker M\leq1\). If \(M\) is singular, its kernel
has a strictly positive generator.
\end{lemma}
\begin{proof}
If \(Mv=0\), set \(w_i=\abs{v_i}\). Then
\(0\leq w^TMw\leq v^TMv=0\), so \(Mw=0\).
If \(w_i=0\), row \(i\) forces \(w_j=0\) at every neighbor, and
connectedness propagates this to every coordinate. Thus every nonzero
kernel vector has no zero coordinate. Two independent kernel vectors
would have a nonzero linear combination with a zero coordinate.
Finally \(\abs v\) is a strictly positive kernel vector.
\end{proof}

\begin{proposition}[Projector blocks]\label{prop:blocks}
Suppose \(N\) distinct lines in \(\R^d\) have coherence at most
\(1/\sqrt d\), and put \(D=d(d+1)/2-1\). Their centered projectors
\(Q_i=x_ix_i^T-I/d\) have a Gram matrix
\[
 H_{ij}=\tr(Q_iQ_j)=(\ip{x_i}{x_j})^2-\frac1d,\qquad \rank H\leq D.
\]
Split the indices into connected components of \(H_{ij}<0\).
If \(r\) blocks are singular, then
\[
 \rank H=N-r,\qquad r\geq N-D.
\]
Every singular block contains at least \(d\) lines and admits positive
weights satisfying
\begin{equation}\label{eq:tightblock}
 \sum_{i\in B}a_i x_ix_i^T=I,\qquad \sum_{i\in B}a_i=d.
\end{equation}
A singular block of size \(d\) is an orthonormal basis. Lines in different
blocks are mutually unbiased: \(\abs{\ip{x_i}{x_j}}=1/\sqrt d\).
\end{proposition}
\begin{proof}
Each \(Q_i\) is symmetric and traceless. Symmetric \(d\)-by-\(d\)
matrices have \(d(d+1)/2\) independent upper-triangular entries;
the trace equation determines one diagonal entry from the others.
Thus their traceless subspace has dimension \(D\). The map from
coefficients to \(\sum_i t_iQ_i\), followed by its adjoint, gives
the Gram matrix \(H\), so \(\rank H\leq D\).
Expanding \(\tr(Q_iQ_j)\) gives the displayed entry formula.
Entries between components vanish. Apply Lemma~\ref{lem:zmatrix}
to each block. A positive kernel vector gives
\(\sum a_iQ_i=0\), because the squared norm of this sum is its zero
Gram quadratic form. Rescale to obtain \eqref{eq:tightblock}.
Its right side has rank \(d\), so \(\abs B\geq d\).
If equality holds, put \(V=[x_i]\) and let row \(i\) of \(T\) be \(a_ix_i^T\).
Then \(VT=I\), hence \(TV=I\); its entries are \(a_i\ip{x_i}{x_j}\).
The diagonal entries give \(a_i=1\), and the other entries give orthogonality.
\end{proof}

If \(N>D+1\), coherence strictly below \(1/\sqrt d\) would make the
whole negative-entry graph connected. Its nullity would be at most
one, contradicting \(\rank H\leq D\). This proves the orthoplex bound
in precisely the range used here.

For seven lines in \(\R^3\), at least two singular blocks occur, each
of size at least three. One has size three and is an orthonormal basis.
The four remaining lines are unbiased to it, so their coordinates have
absolute value \(1/\sqrt3\). There are exactly four such unoriented
lines: all four cube diagonals. They are compatible with one another.
This proves both optimality and uniqueness for seven lines, using the
projector structure in addition to the numerical bound.

\subsection{Eleven lines in four dimensions}\label{sec:four}

For eleven lines in \(\R^4\), \(D=9\), so at least two singular
blocks occur and every singular block has size at least four.
If there is a four-line block, rotate it to the coordinate basis.
Every other line is represented by \((\pm1,\pm1,\pm1,\pm1)/2\).
There are eight such lines; any seven are equivalent by coordinate
sign changes. This is the 24-cell with one line deleted.

Otherwise a singular block has exactly five lines: two blocks of
size at least six cannot fit. Its other six lines are unbiased to it.
Let \(A\) have columns \(\sqrt{a_i}x_i\) for the five-line block.
Then \(AA^T=I\), and for a unit \(z\in\R^5\),
\begin{equation}\label{eq:fiveframe}
 A^TA=I-zz^T,\qquad a_i=1-z_i^2>0.
\end{equation}
Switch representatives to make \(z_i\geq0\).
At least three \(z_i\)'s are nonzero: one nonzero coordinate would
give \(a_i=0\); exactly two would make the corresponding lines coincide.

A unit vector unbiased to the block has
\(\ip{x_i}{v}=\sigma_i/2\), \(\sigma_i\in\{\pm1\}\).
Since \(A^T\) is an isometry onto \(z^\perp\), such a vector exists
uniquely precisely when
\begin{equation}\label{eq:balance}
 \sum_{i=1}^5 w_i\sigma_i=0,\qquad
 w_i=z_i\sqrt{1-z_i^2}.
\end{equation}
Indeed the prescribed image has squared norm \(\sum_i a_i/4=1\).
Opposite sign patterns give the same line.

\begin{lemma}[Balanced subsets]\label{lem:antichain}
For \(r\geq1\) positive weights, the subsets with half the total weight
form an antichain. If \(m_j\) of them have cardinality \(j\), then
\[
 \sum_{j=0}^r\frac{m_j}{\binom rj}\leq1.
\]
Their total number is even and is at most
\(\max_j\binom rj\).
\end{lemma}
\begin{proof}
Proper inclusion strictly increases weight. A \(j\)-set is the initial
segment of \(j!(r-j)!\) permutations, and a permutation has at most one
initial segment in an antichain. Count permutations and divide by \(r!\).
Complementation pairs the balanced subsets without fixed points.
\end{proof}

Let \(k\) be the number of zero weights in \eqref{eq:balance}.
If \(k=0\), at most ten sign patterns give at most five lines.
If \(k=2\), the three positive weights have at most two balanced subsets;
the free zero signs give at most \(2\cdot4/2=4\) lines.
Thus \(k=1\). The four positive weights have at most six balanced
subsets, and six lines require equality. The antichain inequality
then forces all six subsets to have size two. All pair sums agree,
so these four weights are equal.

Put \(u_i=z_i^2\). Equal nonzero weights give
\((u_i-u_j)(1-u_i-u_j)=0\) for the four positive coordinates.
If two differed, their sum would be one, contradicting the other
positive coordinates and \(\sum_i u_i=1\). Thus all four are equal,
and each is \(1/4\); the fifth is zero. Equation~\eqref{eq:fiveframe}
now gives four tetrahedral vectors with mutual inner product \(-1/3\),
and one perpendicular axis.

By Gram equivalence and representative sign changes, take the tetrahedral
lines to be the cube diagonals \((1,\pm1,\pm1,0)/\sqrt3\), and the axis to be the last coordinate.
Orient each unbiased vector \(v=(x,y,z,t)\) so that \(t=1/2\).
Put \(r=\sqrt3/2\). The four remaining unbiasedness equations are
\[\begin{gathered}
 x+y+z=r\sigma_0,\qquad x+y-z=r\sigma_1,\\
 x-y+z=r\sigma_2,\qquad x-y-z=r\sigma_3,
\end{gathered}\]
where \(\sigma_i\in\{\pm1\}\). They force \(\sigma_0+\sigma_3=\sigma_1+\sigma_2\).
Exactly six sign patterns satisfy this, giving \((x,y,z)=(\pm r,0,0),(0,\pm r,0),(0,0,\pm r)\).
Thus all six remaining lines are exactly
\[
 (\pm\sqrt3/2,0,0,1/2),\quad
 (0,\pm\sqrt3/2,0,1/2),\quad
 (0,0,\pm\sqrt3/2,1/2).
\]
Together with the four cube diagonals in \(\R^3\times\{0\}\)
and the last coordinate axis, this is the Cohn--Woo construction
from Appendix A of \cite{CW12}.
Its absolute inner products are \(0,1/4,1/3,1/2\), whereas those
of the 24-cell deletion are only \(0,1/2\); the classes are distinct.
These computations also verify feasibility and complete the eleven-line
classification, including the initially possible block pattern \(5+5+1\).

For twelve lines in \(\R^4\), at least three singular blocks occur.
They must all have size four. After fixing one basis, all eight flat
lines must occur, giving the 24-cell uniquely. This proves
Theorem~\ref{thm:main4}.

\begin{remark}
More generally, for \(d\geq2\), Proposition~\ref{prop:blocks} gives
\(N\geq dr\geq d(N-D)\), and hence \(N\leq d(d+2)/2\).
For even \(d\), equality forces a union of \(d/2+1\) mutually
unbiased orthonormal bases. Levenshtein constructed systems attaining
this size when \(d\) is a power of four~\cite{L82}. Calderbank, Cameron,
Kantor, and Seidel proved the basis decomposition for extremal line sets
with absolute inner products \(0\) and \(1/\sqrt d\)~\cite[Proposition~3.12]{CCKS97}.
This structural statement does not classify all such basis systems,
nor their deletion-size equality cases. Those higher-dimensional
questions are outside the present classification.
\end{remark}

\section{Exact constructions for the remaining three-dimensional cases}
\label{sec:constructions}

\subsection{How an algebraic Gram matrix specifies a code}

Let \(c\) be an isolated real root of a rational polynomial \(P\).
All identities below can be checked by polynomial division modulo \(P\).
To prove a strict sign, evaluate on a rational isolating interval,
refining it by bisection until the interval has one sign.
If a rational denominator occurs, verify separately that it is nonzero.
No irreducibility assertion about \(P\) is used.

Here is a precise coefficient-certificate implementation of these checks.
Represent a polynomial by its rational coefficient list in increasing degree
order. Addition pads the shorter list with zeros; multiplication is the usual
convolution, or recursively
\[
 (a::p)q=aq+X(pq).
\]
To certify that a polynomial \(R\) vanishes at a root of \(P\), supply a
quotient \(Q\) and check that every coefficient of \(R-PQ\) is zero.
Evaluation then proves the assertion. Thus polynomial division is a way to
find a certificate, not an additional trusted operation. The Lean
implementation \filepath{LinePackings/Arithmetic/PolynomialCertificates.lean} interprets lists using
Mathlib's \code{Polynomial.ofCoeffList} and proves that these executable
operations agree with polynomial arithmetic.

For signs on a nonnegative interval \([l,u]\), use Horner evaluation.
The empty list has bounds \([0,0]\). If the tail has bounds \([L,U]\),
the list with constant coefficient \(a\) has bounds
\[
 \left[a+\min(lL,uL),\ a+\max(lU,uU)\right].
\]
Indeed \(x\geq0\) preserves the tail bounds on multiplication, and each
endpoint multiple lies between its values at \(l\) and \(u\).
This proves the recursion by induction and reduces every asserted interval
bound to rational arithmetic.

A symmetric matrix \(G\) with unit diagonal is a Gram matrix of rank three
if its leading \(3\times3\) block \(B\) is positive definite and
\begin{equation}\label{eq:gramrealization}
 G_{ij}=G_{i,I}B^{-1}G_{I,j},\qquad I=(0,1,2).
\end{equation}
Indeed the columns in this formula give vectors in the positive definite
inner product \(B^{-1}\). An orthonormal basis transfers them isometrically
to the ordinary Euclidean space. The same argument realizes any matrix
\(A^THA\) when \(H\) is positive definite; it is formalized in
\filepath{LinePackings/Geometry/Gram/GramRealization.lean}.

For clarity, the leading-minor test needed here is just square completion.
For
\[
 B=\begin{pmatrix}1&a&b\\a&1&d\\b&d&1\end{pmatrix},\qquad
 \Delta=1-a^2,\qquad D=1+2abd-a^2-b^2-d^2,
\]
the exact identity
\[
 v^TBv=(v_0+av_1+bv_2)^2+
 \Delta\left(v_1+\frac{d-ab}{\Delta}v_2\right)^2+
 \frac D\Delta v_2^2
\]
shows positive definiteness when \(\Delta,D>0\). The three squares
can vanish simultaneously only for \(v=0\).
This test is formalized in \filepath{LinePackings/Geometry/Gram/GramThree.lean}.
For \(c<1\), checking \(\abs{G_{ij}}\leq c\) for all \(i\ne j\)
proves feasibility. If the bound is attained, the equality pairs are
exactly the contacts.

\subsection{Eight lines}\label{sec:construction8}

Mixon and Parshall~\cite{MP19} recovered an exact Gram matrix from the
numerical eight-line packing of Conway, Hardin, and Sloane~\cite{CHS96}.
The following rational functions considerably shorten the expanded
degree-eight entries of a Gram matrix over \(\Q(c_8)\). Define
\begin{equation}\label{eq:fanfunctions}
\begin{gathered}
 F_2(c)=\frac{4c^2-c-1}{c+1},\qquad
 F_3(c)=\frac{c(9c^2-2c-3)}{(c+1)^2},\\
 F_4(c)=\frac{16c^4-7c^3-5c^2+3c+1}{(c+1)^3}.
\end{gathered}
\end{equation}
At \(c=c_8\), put
\begin{align*}
 A&=-\frac{57c^4-498c^3-196c^2+98c+43}
              {1537c^4+914c^3+96c^2+62c+31},&
 B&=-F_2(c),\\
 D&=-\frac{(c-1)(13c^3+3c^2-3c-1)}
                 {2c(c+1)(3c+1)},&
 E&=\frac{c(31c^3+11c^2-7c-3)}{(c+1)^2(3c+1)},\\
 F&=\frac{1537c^5+419c^4-582c^3-186c^2+29c+15}
               {8(65c^3+31c^2-4c-2)},\\
 H&=\frac{1537c^5-51c^4-1020c^3-284c^2+75c+31}
               {2(5c+3)(35c^2+10c-1)},&
 J&=-F_3(c),\qquad K=F_4(c).
\end{align*}
The required matrix is
\begin{equation}\label{eq:gram8}
G_8=\begin{pmatrix}
1&A&A&c&c&c&-c&-D\\
A&1&-c&c&-c&D&A&-c\\
A&-c&1&-c&c&c&F&-J\\
c&c&-c&1&B&-B&-c&B\\
c&-c&c&B&1&E&H&K\\
c&D&c&-B&E&1&J&-c\\
-c&A&F&-c&H&J&1&-c\\
-D&-c&-J&B&K&-c&-c&1
\end{pmatrix}.
\end{equation}
Polynomial reduction verifies \eqref{eq:gramrealization} and all packing
inequalities, with fourteen contacts and degrees
\((4,4,4,4,3,3,3,3)\).
For a short reproducible positivity check, reduce each displayed rational
function \(N/D\) to a polynomial \(q\) of degree at most eight by the extended
Euclidean algorithm modulo \(P_8\), and retain the quotient
\((Dq-N)/P_8\). Coefficient certificates check these eight identities;
Horner bounds on the stated isolating interval show that every denominator
is positive, \(0<A<17/100\), and each of
\(A,B,D,E,F,H,J,K\) has absolute value less than \(61/100<c\).
The leading block \(B_0=G_{I,I}\) has determinant
\[
 (1+c)(1-c-2A^2)>0,
\]
since \(c<13/20\), and its second leading minor is \(1-A^2>0\).
Finally check the polynomial identities
\(\det(B_0)G_{ij}-G_{i,I}\operatorname{adj}(B_0)G_{I,j}=0\)
by the same quotient certificates. These steps require only polynomial
arithmetic and the preceding Gram-realization lemma.
Lean checks the coefficient identities and realizes the resulting
matrix in \filepath{LinePackings/DimensionThree/Eight/Construction.lean}.

\subsection{Nine lines}\label{sec:construction9}

Conway, Hardin, and Sloane described two inequivalent nine-line
configurations whose minimum angles agreed numerically~\cite[\S~3]{CHS96}.
To give their Gram matrices, put \(c=c_9\) and
\[
 a=\frac{13c^2-4c-3}{2},\qquad
 b=\frac{13c^2-6c-1}{2}.
\]
Exact sign checks give \(0<a<b<c<1\).
The two Gram matrices are
\begin{equation}\label{eq:gram9a}
\begin{pmatrix}
1&-c&-a&-c&a&c&-c&-c&-a\\
-c&1&c&c&a&-c&a&a&-c\\
-a&c&1&c&c&a&-c&-a&-c\\
-c&c&c&1&c&-a&-a&c&-a\\
a&a&c&c&1&c&-c&b&a\\
c&-c&a&-a&c&1&-c&a&b\\
-c&a&-c&-a&-c&-c&1&b&b\\
-c&a&-a&c&b&a&b&1&c\\
-a&-c&-c&-a&a&b&b&c&1
\end{pmatrix}
\end{equation}
and
\begin{equation}\label{eq:gram9b}
\begin{pmatrix}
1&c&c&c&a&b&a&b&b\\
c&1&a&c&c&c&-a&-b&-a\\
c&a&1&-a&-c&b&c&c&a\\
c&c&-a&1&c&-a&-c&a&c\\
a&c&-c&c&1&a&-c&-c&a\\
b&c&b&-a&a&1&c&-b&-c\\
a&-a&c&-c&-c&c&1&a&-c\\
b&-b&c&a&-c&-b&a&1&c\\
b&-a&a&c&a&-c&-c&c&1
\end{pmatrix}.
\end{equation}
Both satisfy \eqref{eq:gramrealization} and the packing inequalities.
The Lean proof in \filepath{LinePackings/DimensionThree/Nine/Construction.lean} distinguishes their
congruence classes by the sums of squared Gram entries, which are
\[
 9+38c^2+26a^2+8b^2,\qquad 9+36c^2+24a^2+12b^2.
\]
Their difference is \(2(c^2+a^2-2b^2)>0\), since the root interval gives
\(c>2/3\) and \(0<b<21/50\). This sum is preserved by an orthogonal
map, a permutation, and representative sign changes.
Their minimum contact degrees are three.

\subsection{Ten lines: construction and the complete extra-line region}
\label{sec:ten}

Set
\[
 c=c_{10},\qquad t=\sqrt{2c-1},\qquad r=\sqrt{2-2c}.
\]
The nine-line core consists of the six representatives
\[
 h_k=(r\cos(k\pi/3),r\sin(k\pi/3),t),\quad k=0,\ldots,5,
\]
and the three equatorial lines at azimuths \(\pi/6,\pi/2,5\pi/6\).
The equation \(2c^2+3c-3=0\) gives \(r\sqrt3/2=c\).
Direct scalar products show that the core is feasible, has eighteen
contacts, and has degree four at every vertex. The pole supplies a
strictly noncontacting tenth line. Conway, Hardin, and Sloane observed
that this line can move while the minimum angle stays
fixed~\cite[\S~3]{CHS96}.

Represent any additional line in the northern hemisphere as
\[
 z=(\sin\theta\cos\phi,\sin\theta\sin\phi,\cos\theta),
 \qquad 0\leq\theta\leq\pi/2.
\]
Core symmetries reduce \(\phi\) to \([0,\pi/6]\). Pairing
\(h_k\) and \(h_{k+3}\) shows that all six latitude constraints are
equivalent to
\begin{equation}\label{eq:rattlerconstraints}
 a\sin\theta+t\cos\theta\leq c,\quad a=r\cos\phi,
 \qquad
 \sin\theta\cos(\pi/6-\phi)\leq c
\end{equation}
where the second inequality collects the equatorial constraints.
The symmetry reduction is also checked for arbitrary feasible vectors in
Lean. Rotation by \(\pi/3\) sends \(h_k\) to \(h_{k+1}\)
and \((e_0,e_1,e_2)\) to \((e_1,e_2,-e_0)\); reflection
\((x,y,z_3)\mapsto(x,-y,z_3)\) sends \(h_k\) to \(h_{-k}\)
and \(e_j\) to \(-e_{2-j}\). These are actual ambient isometries
applied to the extra vector as well as the core. After choosing its
northern representative, take \(\theta=\arccos z_3\) and the
complex argument of \(x+iy\) for an initial azimuth. The norm-times-
argument identities include the pole without division by the horizontal
radius. An integer multiple of \(\pi/3\), followed if necessary by
reflection, puts the azimuth in the closed sector. Thus the sector
conditions used below are produced from the original unit vector.
Here \(c\leq a\leq r\) and \(t<c\).
Here is an algebraic way to isolate the correct sublevel component, including
its boundary. Put \(u=\tan(\theta/2)\) and
\[
 Q(u)=(c+t)u^2-2au+c-t,\qquad
 s=\frac{a-\sqrt{a^2+t^2-c^2}}{c+t}.
\]
Since \(0<t<c\leq a\), the square root is at least \(t\) and less than
\(a\). Rationalizing gives
\[
 0<s=\frac{c-t}{a+\sqrt{a^2+t^2-c^2}}
       \leq\frac{c-t}{c+t}<1,\qquad Q(s)=0.
\]
For \(0\leq\theta<\pi/2\), we have \(0\leq u<1\) and
\[
 c-a\sin\theta-t\cos\theta=\frac{Q(u)}{1+u^2},\qquad
 Q(u)=(u-s)\bigl((c+t)(u+s)-2a\bigr).
\]
The second factor is strictly negative: \((c+t)u<c+t\),
\((c+t)s\leq c-t\), and \(c\leq a\). Thus the latitude inequality
holds exactly when \(u\leq s\). At \(\theta=\pi/2\), the equatorial
constraint fails because \(\cos(\pi/6-\phi)\geq\sqrt3/2>c\).
Consequently the exact feasible region is
\begin{equation}\label{eq:rattlerregion}
 0\leq\phi\leq\pi/6,\quad 0\leq\theta\leq\Theta(\phi),\qquad
 \Theta(\phi)=2\arctan
   \frac{a-\sqrt{a^2+t^2-c^2}}{c+t}.
\end{equation}
There is no other component. To verify that all equatorial inequalities are
strict on this component, the rough rational bounds
\(17/25<c<7/10\) and \(3/5<t<c\) suffice. They imply
\((c-t)/(c+t)<1/12\), whence
\[
 0<\Theta(\phi)<1/6,\qquad
 \sin\theta\leq\theta\leq\Theta(\phi)<1/6<c.
\]
We used only \(\arctan s\leq s\) for \(s\geq0\); also \(s<1\) gives
\(\Theta(\phi)<\pi/2\). The same inequalities prove feasibility on the
entire closed region: in the sector,
\(\abs{\cos(\phi-k\pi/3)}\leq\cos\phi\) for every \(k\), so the
latitude constraints follow by the triangle inequality, and the equatorial
ones follow from \(\abs{\cos x}\leq1\).

Before symmetry reduction the northern component is a closed
curvilinear hexagon. Its interior points have no contacts, an open
boundary arc has one, and a corner has two: the maximizing latitude
cosine has respectively no active equality, one maximizer, or two
adjacent maximizers. The equatorial constraints remain strict.
All values of \(\phi\) represent the same point when \(\theta=0\).

There are no further identifications in this parameter region. A useful
proof uses the same Gram-moment invariant that distinguished the two
nine-line constructions, and avoids identifying the core from contact degrees.
For any unit extension \(X=C\cup\{z\}\) of the fixed core, put
\[
 S_m(z)=\sum_{x\in C}\ip{x}{z}^m,\qquad
 I_m(X)=\sum_{x,y\in X}\ip{x}{y}^m.
\]
For even \(m\), \(I_m\) is unchanged by rigid motions, permutations, and
representative sign changes. Since
\(I_m(X)=I_m(C)+2S_m(z)+1\), congruent extensions have equal \(S_m\).
Here are all the moment calculations needed. For \(z=(x,y,z_3)\), write
\(u=x^2+y^2\) and \(H=x^6-15x^4y^2+15x^2y^4-y^6\).
Expanding the nine scalar products gives
\begin{align*}
 S_2&=(3r^2+3/2)u+6t^2z_3^2,\\
 S_6&=6t^6z_3^6+45r^2t^4uz_3^4
       +\frac{135}{4}r^4t^2u^2z_3^2\\
    &\quad+\left(\frac{15}{8}r^6+\frac{15}{16}\right)u^3
       +\frac{3}{32}(2r^6-1)H.
\end{align*}
In polar coordinates, \(u=\sin^2\theta\) and
\(H=\sin^6\theta\cos(6\phi)\), the latter following by the double-
and triple-angle cosine formulas. Thus
\[
 S_2=(15/2-6c)+(18c-27/2)\cos^2\theta.
\]
Its coefficient of \(\cos^2\theta\) is negative, and
\(0\leq\theta<\pi/2\), so equality of \(S_2\) forces equality of
\(\theta\). In \(S_6\), all remaining azimuthal dependence is
\((3/32)(2r^6-1)\sin^6\theta\cos(6\phi)\).
We have \(r^2<16/25\), hence \(r^6<1/2\). For \(\theta>0\),
this coefficient is nonzero. The cosine is injective on
\(0\leq6\phi\leq\pi\), so equality of \(S_6\) then forces equality
of \(\phi\). For \(\theta=0\), all azimuths give the identical pole.
Conversely, these parameter identifications plainly give identical codes.
This proves exactly
\[
 X(\theta,\phi)\cong X(\theta',\phi')
 \quad\Longleftrightarrow\quad
 \theta=\theta'\ \text{and}\ (\theta=0\ \text{or}\ \phi=\phi').
\]
Section~\ref{sec:assembly} proves the separate global assertion that every
optimum contains the core and therefore belongs to this family.

\subsection{Eleven and twelve lines}\label{sec:construction1112}

For the eleven-line configuration in \cite[Table~1]{CHS96}, put
\(c=c_{11}\), \(v=(1+\sqrt5)/4\), and
\[
 a=\sqrt{\frac{1+\sqrt5-4c}{5+\sqrt5}}.
\]
Take the pole and the representatives
\begin{align*}
 z_k&=(\sqrt{1-a^2}\cos(2k\pi/5),
       \sqrt{1-a^2}\sin(2k\pi/5),a),\\
 y_k&=(\sqrt{1-c^2}\cos((2k+1)\pi/5),
       \sqrt{1-c^2}\sin((2k+1)\pi/5),c),
       \qquad k=0,\ldots,4.
\end{align*}
The five pole-to-\(y\) contacts, ten nearest-ring contacts, and five
outer diagonals have respective scalar products \(c,c,-c\).
The defining equations are
\[
 a^2-(1-a^2)v=-c,\qquad
 ac+v\sqrt{(1-a^2)(1-c^2)}=c.
\]
Eliminating \(a\), with the displayed positive signs, gives
\[
 5c^3+(100+45\sqrt5)c^2-(45+20\sqrt5)c-20-9\sqrt5=0.
\]
For completeness, the following identities check the converse without
assuming any radical signs. Write \(s=\sqrt5\),
\(A=5c^3+100c^2-45c-20\), and \(B=45c^2-20c-9\).
Then \((A+sB)(A-sB)=5P_{11}(c)=0\). The root interval gives
\(357/500<c<143/200\), hence \(A>0\) and \(B<0\).
Thus \(A-sB>0\), which selects \(A+sB=0\), the displayed cubic.
Rationalizing the formula for \(a^2\) gives
\[
 a^2=\frac{s(c+1)}5-c,\qquad \frac15<a<\frac14;
\]
these bounds follow already from \(223/100<s<224/100\) and the preceding
bounds for \(c\). Define
\[
 T=\frac{5c^3s-15c^3+5c^2s+25c^2-cs-5c-s-5}{20}.
\]
Expansion, using \(s^2=5\), gives
\begin{align*}
 T&=c^2(1+a^2)-v^2(1-a^2)(1-c^2),\\
 T^2-4c^4a^2
  &=\frac{(c+1)^2((35-15s)c+15-7s)}{200}(A+sB)=0.
\end{align*}
The first identity gives \(T\geq 2c^2-1>0\), since
\(0<a<1\) and \(0<v<1\). Therefore \(T=2c^2a\), and
\[
 v^2(1-a^2)(1-c^2)=c^2(1-a)^2.
\]
Both square roots and \(c(1-a)\) are positive, proving the required
nearest-ring contact equation with its displayed signs.

The remaining pairs admit uniform bounds. Put \(q=(s-1)/4<1/3\).
For distinct vertices of one regular pentagon, the azimuthal cosine
is either \(q\) or \(-v\); between staggered pentagons it is at most
\(v\) and at least \(-1\). The outer-ring lower bound is the diagonal
contact \(-c\), and its upper bound is
\(a^2+(1-a^2)/3<c\). The inner-ring products lie between
\(2c^2-1>0\) and \(c^2+(1-c^2)/3<c\).
For cross-ring pairs let \(h=\sqrt{1-a^2}\sqrt{1-c^2}\).
Since \(h\leq\sqrt{1-c^2}<c\), their products lie between
\(ac-h>-c\) and \(ac+vh=c\). Pole products are \(a<c\) and \(c\).
This proves feasibility and exact coherence for the displayed coordinate list.
Lean uses these representatives in \filepath{LinePackings/DimensionThree/Eleven/Construction.lean}.
The contact degrees are
\((5,4,4,4,4,4,3,3,3,3,3)\).

For the twelve rhombicuboctahedral lines we use the coordinates given
by Fickus, Jasper, and Mixon~\cite[\S~6.1]{FJM18}.
Put \(a=1+\sqrt2\), \(D=a^2+2=5+2\sqrt2\).
Take the normalized permutations of
\((\pm a,\pm1,\pm1)\), identifying antipodes. There are twelve lines.
Their common shortest Euclidean chord before normalization has length
two, hence the contact scalar product is
\[
 1-\frac2D=\frac{a^2}{D}=\frac{7+4\sqrt2}{17}=c_{12}.
\]
There are twenty-four projective contacts, four at every vertex.
The supporting planes with normals of types \((\pm1,\pm1,\pm1)\),
coordinate axes, and permutations of \((\pm1,\pm1,0)\) give
eight triangles and eighteen squares on the antipodal sphere.
These coordinates and every pairwise inequality are checked directly
in \(\Q(\sqrt2)\). Lean proves attainment for the normalized coordinate
list in \filepath{LinePackings/DimensionThree/Twelve/Rhombicuboctahedron.lean}. Section~\ref{sec:twelve}
classifies every realization of their signed contact map.
For 24 points free to move independently on \(S^2\), Robinson proved
that the vertices of the snub cube maximize the minimum
separation~\cite{R61}.

\section{One isolation-and-selection principle}
\label{sec:selection}

The same argument handles an isolated optimum, finitely many isolated
optima, and a fixed rigid core with an admissible extra line.
It is important to prove isolation among \emph{all} competitive
configurations, including those with fewer contacts than the reference.

\subsection{An algebraic isolation certificate for five lines}
\label{sec:five-gram-isolation}

For five lines there is a shorter alternative to the stress calculation
below. Put \(c=1/\sqrt5\), order the ten pairs lexicographically as
\(01,02,03,04,12,13,14,23,24,34\), and put
\[
 \sigma=(-1,1,-1,1,1,-1,-1,-1,1,1).
\]
For \(z\in\R^{10}\), let \(G(z)\) be the symmetric matrix with diagonal entries one and
upper-triangular entries \(\sigma_i z_i\), and set
\[
 F(z)=-\sum_{r=0}^4\det G(z)_{\widehat r,\widehat r},
 \qquad p=(c,\ldots,c).
\]
For a configuration \((x_a)_{a=0}^4\), its signed coordinates are
\(z_i=\sigma_i\ip{x_a}{x_b}\), where \(i\) indexes the pair \(ab\).
The Gram matrix of the five-line reference, after choosing its signs
and order, is \(G(p)\). Every unit configuration in \(\R^3\) satisfies
\(F(z)=0\), since each displayed minor has order four. Every competitive
configuration satisfies \(z_i\leq c\), regardless of the signs of its
actual scalar products.

Here is a purely algebraic way to check local isolation. Let
\(z^{[i]}\) denote \(z\) with its first \(i\) coordinates replaced by
\(c\). The polynomial
\[
 q_i(c,z)=\frac{F(z^{[i]})-F(z^{[i+1]})}{z_i-c}
\]
means polynomial division, not a function with an exceptional value at
\(z_i=c\): the numerator is divisible by \(z_i-c\). Telescoping gives
\[
 F(z)-F(p)=\sum_{i=0}^9(z_i-c)q_i(c,z).
\]
Expansion of the five determinants gives
\begin{gather*}
 F(p)=-5(c-1)(c+1)(5c^2-1)=0,\\
 q_i(c,p)=
 \begin{cases}
 -2c(c-1)(5c+3),&i\in\{0,2,4,8,9\},\\
 -2c(c+1)(5c-3),&i\in\{1,3,5,6,7\}.
 \end{cases}
\end{gather*}
Both values are positive for \(0<c<3/5\). Continuity therefore makes
all ten coefficients positive in some neighborhood of \(p\).
If \(z_i\leq c\) and \(F(z)=F(p)\) there, every term in the sum is
nonpositive and their sum is zero, so each \(z_i=c\).
Thus the labelled Gram matrix is locally fixed. Equality of Gram
matrices gives an ambient orthogonal map, and signed permutations
transport these neighborhoods to every member of the reference
congruence class. This proves that the whole class is relatively open
in the competitive set. It does not require preservation of contacts
or a choice of coordinate frame.

This calculation is reconstructed by forming the displayed matrix,
expanding its five order-four determinants, and doing the ten exact
polynomial divisions above. The self-contained Lean files
\filepath{LinePackings/DimensionThree/Five/IsolationPolynomial.lean} and
\filepath{LinePackings/DimensionThree/Five/Isolation.lean}
check the identities and the neighborhood argument. The general
algebraic observation is in \filepath{LinePackings/Geometry/OrthantIsolation.lean}.

\subsection{Quantitative isolation from a positive stress}
\label{sec:isolation}

Tarnai studied rigidity of antipodal circle packings through their
contact graphs~\cite{T98}. Cohn, Jiao, Kumar, and Torquato used the
infinitesimal rigidity criterion of Connelly, Roth, and Whiteley to
test spherical codes by linear programming~\cite[\S~2]{CJKT11}.
Here a positive stress and a rank estimate give an explicit neighborhood
in which every competitive core is congruent to the reference core.

Let \(p_0,\ldots,p_{m-1}\in\R^3\) be reference representatives of a
rigid core, all of a common norm \(\rho>0\), with contact signs
\(s_{ij}\) and contact scalar products \(s_{ij}c\rho^2\).
Suppose positive weights \(w_{ij}\) on the unordered contact edges satisfy
\begin{equation}\label{eq:equilibrium}
 \sum_j w_{ij}(s_{ij}p_j-cp_i)=0,\qquad
 \Delta_i=\sum_j w_{ij}.
\end{equation}
Align a nearby competitive configuration, in the same scale, and write
its representatives as \(p_i+\eta_i\). Set \(T^2=\sum_i\norm{\eta_i}^2\).
Use either the fixed frame
\[
 p_0=(\rho,0,0),\quad p_1=(u,v,0),\quad v>0,
\]
for both configurations, or a best orthogonal alignment.
The corresponding three linear gauge equations are respectively
\(\eta_{0,2}=\eta_{0,3}=\eta_{1,3}=0\), or
\(\sum_i p_i\times\eta_i=0\).
For the latter, minimize the squared alignment error over the entire
congruence orbit, including representative signs and labels. A minimizer
exists: the orbit is bounded and is closed by the finitely many signed
Gram-matrix equations. Here is an algebraic proof of its gauge equations.
For orthonormal vectors \(u,v\), compose reflection in \(\R u\) with
reflection in \(\R(u+tv)\), calling the resulting isometry \(R_t\).
Writing \(q_i=p_i+\eta_i\), put
\[
 \alpha=\sum_i(\ip{p_i}{u}\ip{u}{q_i}+\ip{p_i}{v}\ip{v}{q_i}),\qquad
 \beta=\sum_i(\ip{p_i}{v}\ip{u}{q_i}-\ip{p_i}{u}\ip{v}{q_i}).
\]
The reflection formula \(x\mapsto2\ip{w}{x}w/\norm w^2-x\) gives
\[
 \sum_i\ip{p_i}{R_tq_i}-\sum_i\ip{p_i}{q_i}
   =\frac{2}{1+t^2}(t\beta-t^2\alpha).
\]
Minimality of the alignment error implies \(t\beta\leq t^2\alpha\)
for every real \(t\). Taking \(t=1,-1\) gives \(\alpha\geq0\), and
then \(t=\beta/(\alpha+1)\) forces \(\beta=0\).
Apply this to the three coordinate planes and use \(p_i\times p_i=0\)
to obtain \(\sum_i p_i\times\eta_i=0\).

Define the norm and contact linear forms
\[
 N_i=\ip{p_i}{\eta_i},\qquad
 L_{ij}=s_{ij}(\ip{p_i}{\eta_j}+\ip{p_j}{\eta_i}).
\]
Equal norms and the packing inequalities give
\begin{equation}\label{eq:quadraticbounds}
\begin{gathered}
 N_i=-\tfrac12\norm{\eta_i}^2,\\
 L_{ij}\leq-s_{ij}\ip{\eta_i}{\eta_j}
       \leq\tfrac12(\norm{\eta_i}^2+\norm{\eta_j}^2)
       \leq\tfrac12T^2.
\end{gathered}
\end{equation}
Summing over the unordered contact edges gives the stress identity
\begin{equation}\label{eq:stressidentity}
 \sum_{ij}w_{ij}L_{ij}
   =c\sum_i\Delta_iN_i
   =-\frac c2\sum_i\Delta_i\norm{\eta_i}^2.
\end{equation}
Bounding every other contact from above gives, for each edge,
\[
 L_{ij}\geq-\frac{(1+c)\max_i\Delta_i}{2w_{ij}}T^2.
\]
Thus every norm or contact form is bounded in absolute value by
\(MT^2\), where
\[
 M\geq\max\left\{\tfrac12,
      \frac{(1+c)\max_i\Delta_i}{2\min_{ij}w_{ij}}\right\}.
\]

Put the norm, contact, and three gauge rows in a matrix \(A\).
It may be rectangular; selecting an invertible square submatrix is optional.
For any rational matrix \(B\), a certified residual
\(\varepsilon=\norm{I-BA}_\infty<1\) gives
\begin{equation}\label{eq:inversebound}
 \norm{\eta}_\infty
 \leq\frac{\norm B_\infty}{1-\varepsilon}\norm{A\eta}_\infty.
\end{equation}
This follows immediately by moving the residual term to the left;
it assumes neither a numerical inverse nor a singular-value estimate.
If the quotient is at most \(K\), then
\[
 T\leq\sqrt{3m}\,KM\,T^2.
\]
Consequently either \(T=0\), or \(T\geq1/(\sqrt{3m}KM)\).
This is uniform local isolation.

One useful strengthening avoids replacing every row of \(A\eta\)
by the same coarse bound. For either sign of a row of \(B\), write
its norm/contact coefficients as \(b_i,b_e\). Choose
\(\lambda\geq0\) so that \(b_e+\lambda w_e\geq0\) for every contact.
Adding \(\lambda\) times
\(\sum_e w_eL_e-c\sum_i\Delta_iN_i=0\) and using
\eqref{eq:quadraticbounds} shows that the signed row is at most \(DT^2\),
where it suffices that
\begin{equation}\label{eq:rowbound}
 D\geq\frac12\max_i
   \left(\sum_{e\ni i}b_e-b_i+\lambda(1+c)\Delta_i\right).
\end{equation}
Verify this for both signs of every row. Then
\(\norm{\eta}_\infty\leq CT^2\) for \(C\geq D/(1-\varepsilon)\).
For unit representatives, coordinate differences at most
\(1/(6mC)\) force \(T=0\).
The identities with nonconstant weighted degrees, the signed-row estimate
\eqref{eq:rowbound}, and this last nonlinear displacement implication are
checked in \filepath{LinePackings/Optimality/VariableStress.lean},
\filepath{LinePackings/Optimality/StressRows.lean}, and
\filepath{LinePackings/Geometry/InverseRowBounds.lean}. These general lemmas require the actual
stress, row, and residual certificates; they do not assume local isolation.

\paragraph{Stress and inverse certificates.}
Use the displayed Gram matrices for eight and nine lines. For ten
lines, let \(e_j\) be the
equatorial representative at azimuth \(\pi/6+j\pi/3\), and order the
nine core representatives as
\[
 (h_0,-h_2,-h_1,-h_5,e_1,-e_2,-h_3,-e_0,-h_4).
\]
For eleven lines use the order
\[
 (P,z_0,z_2,z_1,z_3,z_4,y_2,-y_3,-y_1,y_4,y_0)
\]
from Section~\ref{sec:construction1112}.
These orders fix only the numerical coordinate tolerances below.
Their Gram entries require no trigonometric approximation: the hexagon
cosines are \(1,1/2,-1/2,-1,-1/2,1/2\), and, with
\(q=(\sqrt5-1)/4\), the pentagon cosines are
\(1,q,-v,-v,q\), while the staggered cosines are
\(v,-q,-1,-q,v\). For the eleven-line arithmetic the identities
\begin{gather*}
 \sqrt5=-\frac{5c^3+100c^2-45c-20}{45c^2-20c-9},\qquad
 a=\frac{c^2-(1-c^2)v^2}{c^2+(1-c^2)v^2},\\
 \sqrt{(1-a^2)(1-c^2)}=\frac{c(1-a)}v
\end{gather*}
put every Gram entry in \(\Q(c)\). Polynomial reduction and the
positive signs verify these identities. For ten lines, use the
root interval \((0.686140,0.686141)\).

List contacts in lexicographic order of their endpoint pairs.
Construct the \(3m\)-by-\(E\) equilibrium matrix \(U\), using the
first three Gram columns as coordinates: in column \(ij\), its
three entries at vertex \(i\) are
\(s_{ij}G_{jk}-cG_{ik}\), \(k=0,1,2\), and similarly at \(j\).
All other entries vanish. These coordinates are related to Euclidean
coordinates by an invertible linear map, so the kernel is unchanged.
To propose a stress, find a kernel basis \(K\) by exact Gaussian
elimination. Projecting the all-ones vector onto the kernel gives
\begin{equation}\label{eq:canonicalstress}
 w=K(K^TK)^{-1}K^T\one.
\end{equation}
The projection is independent of the chosen basis. The Lean certificates
check positivity and equilibrium of the explicit weights described below.

For eight lines, the stress certificate sets one free edge weight to
one. Exact elimination from the displayed Gram formulas supplies its
fourteen polynomial weights. Their signs are checked on the refined
root interval
\[
 \frac{647588978734}{10^{12}}<c<\frac{647588978735}{10^{12}}.
\]
All sixty-four full Gram-column equilibrium identities are checked modulo
\(P_8\), not merely the first three columns. For any realization, the
equilibrium residual is orthogonal to every reference representative and
is itself a linear combination of them. Its squared norm is therefore
zero; no seed-spanning assumption is needed for this step.
\filepath{LinePackings/DimensionThree/Eight/StressData.lean} and
\filepath{LinePackings/DimensionThree/Eight/Stress.lean} prove positive
vector equilibrium for every realization of \eqref{eq:gram8} and supply
such a stressed configuration from the proved construction.

The positive-height seed frame and its normalization are also checked.
For seed Gram entries \(a,b,d\), put
\[
 q=\sqrt{1-a^2},\qquad h=\frac{d-ab}{q},\qquad
 t=\sqrt{1-b^2-h^2}.
\]
The public parameter domain is \(1-a^2>0\) and
\(1+2abd-a^2-b^2-d^2>0\); these imply \(q,t>0\).
In the frame \((1,0,0),(a,q,0),(b,h,t)\), the unique vector
with prescribed scalar products \(r_0,r_1,r_2\) is
\[
 \left(r_0,\frac{r_1-ar_0}{q},
 \frac{r_2-br_0-h(r_1-ar_0)/q}{t}\right).
\]
Existence and uniqueness are proved before defining this solver.
Applying it to the actual seed scalar products gives a normalization
induced by an ambient orthogonal map; it preserves the full Gram matrix.
Its explicit formula is continuous throughout the independent unit-seed
domain, without choosing a continuous family of orthogonal maps.
For the eight-line reference, every sufficiently near unit configuration
therefore has a congruent representative in the three frame gauges,
with the same coherence and coordinate errors less than any prescribed
\(\delta>0\). The neighboring Gram matrix and contacts may change.
These assertions are checked in \filepath{LinePackings/Geometry/Frames/SeedFrames.lean},
\filepath{LinePackings/Geometry/Frames/SeedFrameContinuity.lean},
\filepath{LinePackings/Geometry/SeedNormalization.lean},
\filepath{LinePackings/Geometry/SeedNeighborhoods.lean}, \filepath{LinePackings/DimensionThree/Eight/Frames.lean}, and
\filepath{LinePackings/DimensionThree/Eight/FrameNeighborhoods.lean}. They supply the geometric
normalization step used by the numerical certificate below.

For the eight-line numerical certificate,
all twenty-four actual reference coordinates are enclosed by rational
intervals with denominator \(10^8\), using the proved Gram polynomials,
rational comparisons for the two square roots, and positive division.
The matrix \(A\) has eight norm rows, fourteen contact rows, and the
three fixed-frame coordinate rows, hence size \(25\) by \(24\).
A rational midpoint calculation proposes \(B\) with denominator
\(2^{40}\). Integer endpoint arithmetic proves every residual row sum
strictly less than \(1/1024\). For both signs of each of the twenty-four
rows of \(B\), the checked compensation coefficients have denominator
\(10^6\); the shifted contact coefficients are nonnegative, and the
vertexwise bound in \eqref{eq:rowbound} is at most
\(467\cdot1023/1024\). Thus \(\norm\eta_\infty\leq467T^2\).
The closed coordinate condition \(\abs{\eta_{ik}}\leq1/22416\)
forces \(\eta=0\). No reference contact is required to persist in the
competitor. \filepath{LinePackings/DimensionThree/Eight/LocalIsolation.lean} proves this fixed-frame
statement and, using the continuous normalization, relative openness of
the entire signed and relabeled Gram class in the competitive set.
\filepath{LinePackings/DimensionThree/Eight/Selection.lean} applies the geometric selector to the actual
compact, relatively open class. The census and case proofs use this
selection to classify all competitive eight-line configurations.

The same argument supplies isolation for both nine-line forms
with different constants. Their seed Gram triples are
\((-c,-a,c)\) and \((c,c,a)\), where \(a=(13c^2-4c-3)/2\),
and the root is refined to
\[
 \frac{669362319281}{10^{12}}<c<\frac{669362319282}{10^{12}}.
\]
Exact elimination supplies nineteen and eighteen candidate stress
weights; Lean checks all thirty-seven signs and all eighty-one full
Gram-column identities for each form. The actual frames have fifty-four
checked coordinate enclosures. Their fixed-frame matrices have sizes
\(31\) by \(27\) and \(30\) by \(27\); all fifty-four residual
row tests and all one hundred eight signed-row tests are checked against
the actual reference configurations. The resulting constants are
\(C=22\) and \(C=15\), giving the closed framed radii
\(1/1188\) and \(1/810\), respectively. No competitor contact is
assumed to persist. The two \filepath{LinePackings/DimensionThree/Nine/ALocalIsolation.lean} and
\filepath{LinePackings/DimensionThree/Nine/BLocalIsolation.lean} proofs give ambient local congruence;
\filepath{LinePackings/DimensionThree/Nine/LocalIsolation.lean} proves compactness and relative openness
of the full union of the two signed and relabeled Gram classes.
\filepath{LinePackings/DimensionThree/Nine/Selection.lean} uses that union to select a hypothetical
counterexample.

For eleven lines the same argument applies to the prescribed
pole-and-two-pentagons construction. With its parameters \(a,c\), use
the three positive stress values
\[
 \alpha=\frac{2(c^2-a)}{1-c^2},\qquad
 \beta=\frac{c(1-a)}{a(1+c)},\qquad \gamma=1
\]
on the pole-to-inner, outer-diagonal, and nearest cross-ring contacts,
respectively. The root and latitude bounds prove positivity. Exact
pentagon cosine tables identify the complete Gram matrix in the signed
ordering above. Polynomial identities prove all \(121\) Gram-column
equilibrium equations for these weights. The refined interval is
\[
 \frac{714434497394}{10^{12}}<c<\frac{714434497395}{10^{12}}.
\]
The first three vectors in this ordering have seed Gram triple \((a,a,-c)\),
whose positive minors follow from the construction bounds. Their
continuous normalization produces the actual reference frame and all
nearby unit competitors. All \(33\) frame coordinates have rational
enclosures with denominator \(10^8\). The fixed-frame derivative has
\(34\) rows and \(33\) columns; its proposed inverse has \(1122\)
integer numerators and denominator \(2^{40}\). Lean checks all \(33\)
strict residual-row bounds below \(1/1024\), all \(66\) signed-row
compensations, and the vertex bounds at \(6\cdot1023/1024\).
Thus \(C=6\) gives the closed framed radius \(1/396\), allowing
contacts to be lost. \filepath{LinePackings/DimensionThree/Eleven/LocalIsolation.lean} transports this
result to ambient local congruence and relative openness of the entire
signed and relabeled class of \code{elevenLines}. The radius \(1/396\)
is for the normalized seed frame.

For the ten-line family, the isolated object is its fixed nine-line core.
The signed ordering above has seed triple \((2-3c,-c,c)\), with
\(c=c_{10}\), and the refined interval is
\[
 \frac{686140661634}{10^{12}}<c<\frac{686140661635}{10^{12}}.
\]
The seed determinant is \(57c-39>0\), using
\(2c^2+3c-3=0\). One positive stress assigns
\((63+40c)/67\) to latitude--latitude contacts and
\((40+2c)/67\) to latitude--equator contacts. Lean checks all
eighteen signs and all eighty-one full Gram-column equilibrium equations
against the actual core. All twenty-seven frame coordinates are
enclosed with denominator \(10^8\). The fixed-frame matrix has size
\(30\) by \(27\); its inverse witness has \(810\) integer
numerators and denominator \(2^{40}\). The twenty-seven strict
residual-row tests below \(1/1024\) and fifty-four signed-row tests
give \(C=8\) and the closed framed tolerance \(1/432\), with no
contact-persistence requirement. \filepath{LinePackings/DimensionThree/Ten/CoreIsolation.lean} transports
this to local congruence of the original nine-line core.

The extra vector remains free in its entire closed feasible region.
\filepath{LinePackings/DimensionThree/Ten/SectorReduction.lean} proves that every unit feasible extra
vector yields an admissible family member, including the pole and the
boundary. \filepath{LinePackings/Geometry/ConfigurationExtensions.lean} extends an actual core
congruence using the same ambient isometry on the tenth vector.
Pulling back the core neighborhood through restriction to nine labels,
then applying this extension and the sector reduction, proves relative
openness of the full ten-line family in \filepath{LinePackings/DimensionThree/Ten/LocalFamily.lean}.
The common selector in
\filepath{LinePackings/Geometry/Peeling/LargePeelingSelection.lean}
uses that openness and compactness to select a hypothetical nonmember.
The packed census and case proofs exclude it in \filepath{LinePackings/DimensionThree/Ten/Completeness.lean}.

Construct the unit Euclidean frame from the first three Gram rows
by \eqref{eq:seedframe}, with positive third coordinate, and obtain
each remaining point by solving its three scalar-product equations.
Use all norm rows, all contact rows, and the three frame gauges in
\(A\), in that order. Refine the root interval to width less than
\(2^{-200}\); enclose the frame entries by outward arithmetic at
\(80\) binary fractional bits. If \(A_0\) is the rational midpoint
matrix, calculate
\[
 B_0=(A_0^TA_0)^{-1}A_0^T,
 \qquad B=2^{-40}\operatorname{round}(2^{40}B_0)
\]
entrywise, rounding ties to the even integer. All operations defining
\(B_0\) are rational Gaussian elimination. Verify
\(\varepsilon=\norm{I-BA}_\infty<1/1024\).
For each signed row of \(B\), choose
\(\lambda=\max(0,\max_e(-b_e/\underline w_e))\), using positive
lower bounds \(\underline w_e\); evaluate \eqref{eq:rowbound} with
upper bounds for \(c\) and \(\Delta_i\). This gives the constants
in the following table. The residual and positive-weight checks,
not the midpoint construction, prove the assertions.

\begin{calculation}\label{calc:isolation}
The constructions above have positive stresses and the inverse
certificates just described. The verified unit-coordinate neighborhoods
are as follows:
\[
\begin{array}{c|r|r|c}
\text{core}&\text{contacts}&C&\text{coordinate tolerance}\\ \hline
8&14&467&1/22416\\
9\text{, matrix }\eqref{eq:gram9a}&19&22&1/1188\\
9\text{, matrix }\eqref{eq:gram9b}&18&15&1/810\\
10\text{, nine-line core}&18&8&1/432\\
11&20&6&1/396\\
12&24&\text{see below}&1/3000
\end{array}
\]
For the first five rows the norm and contact derivative has rank
\(3m-3\), and the frame gauges complete it to rank \(3m\).
The Lean isolation proofs check the stress and inverse data and apply
the bounds to the exact constructions. The five-line proof uses
the polynomial argument of Section~\ref{sec:five-gram-isolation}.
\end{calculation}

For twelve lines a particularly simple certificate uses the unnormalized
coordinates of Section~\ref{sec:construction1112}. Triangular contact
edges have weight \(1\), and the other contacts have weight
\(b=2-\sqrt2/2\). Then
\[
 \Delta_i=6-\sqrt2,\qquad c_{12}\Delta_i=2+\sqrt2,\qquad
 (1+c_{12})\Delta_i=8.
\]
Hence \(\abs{L_e}\leq4T^2\).
The best-alignment gauge and a rational inverse certificate give \(K=4\).
Thus \(T\leq96T^2\). Since \(\rho=\sqrt{5+2\sqrt2}<3\), a competitive
configuration at positive distance from the reference orbit has
unit product-space distance at least \(1/288\).
Unit-coordinate errors below \(1/3000\) have scaled product distance
below \(18/3000<1/96\), so they force congruence. In particular, a unit
configuration \(X\) of coherence at most \(c_{12}\) satisfying
\(\sum_i\norm{X_i-p_i/\rho}^2<1/100000\) is congruent to the reference:
its best aligned scaled squared error is below
\(9/100000<1/9216\), whereas a nonzero error has \(T^2\geq1/9216\).
The congruence class is therefore relatively open in the competitive set;
transport this neighborhood by the isometry, labels, and signs of any
reference congruence.
All entries in this calculation lie in \(\Q(\sqrt2)\);
the square roots needed for unit normalization need only the bound
\(\rho<3\). The following small-integer recipe reconstructs the stronger
inverse bound. Order the twelve representatives by the position of the
positive coordinate \(1+\sqrt2\), and within each group order the other
two signs as \((++),(+-),(-+),(--)\). Order contacts lexicographically.
Use the twelve norm rows, the twenty-four signed contact rows, and the
three coordinates of \(\sum_i p_i\times\eta_i\), in that order, with
columns ordered by vertex and then coordinate. Thus
\(A=A_0+\sqrt2 A_1\) for integer matrices \(A_0,A_1\).
Set
\[
 H=A_0+\frac{169}{120}A_1,\qquad D=10^6,\qquad
 Z=\operatorname{round}\bigl(D(H^TH)^{-1}H^T\bigr),\qquad B=Z/D,
\]
again rounding ties to the even integer. Define integer residuals
\(R_0=DI-ZA_0\) and \(R_1=-ZA_1\). For every row \(i\), check
\[
 \sum_k|Z_{ik}|\leq3D,\qquad
 4\sum_j\max\{|60(R_0)_{ij}+84(R_1)_{ij}|,
                  |60(R_0)_{ij}+85(R_1)_{ij}|\}\leq60D.
\]
Since \(7/5\leq\sqrt2\leq17/12\), the endpoint bound for an affine
function gives \(\norm B_\infty\leq3\) and
\(\varepsilon=\norm{I-BA}_\infty\leq1/4\); hence \(K=4\).
The integer data and residual checks are in
\filepath{LinePackings/DimensionThree/Twelve/IsolationData.lean}. The proof in
\filepath{LinePackings/DimensionThree/Twelve/LocalIsolation.lean} applies them to the actual construction.

\subsection{The common classification principle}

\begin{proposition}\label{prop:selection}
Fix \(N\geq4\) and a target coherence \(0<c_*<1\).
Let \(F\subset(S^2)^N\) consist of configurations with coherence at
most \(c_*\), and let \(\mathcal C\subset F\) be a compact family
of proposed optima, all with coherence \(c_*\).
Suppose the preceding isolation argument makes \(\mathcal C\)
relatively open in \(F\). If \(F\setminus\mathcal C\ne\varnothing\),
there is a configuration \(X\) outside \(\mathcal C\) with these properties:
\begin{enumerate}
\item \(X\) is a local minimum of coherence.
\item At every nonisolated contact vertex, the tangent contact
directions are not contained in a closed semicircle.
\item Write \(c=\coh(X)\) and \(E_c(Z)=\{ij:\abs{\ip{z_i}{z_j}}=c,\ i<j\}\).
There is no \(Y\in F\setminus\mathcal C\) with \(\coh(Y)\leq c\) and
\(E_c(Y)\subsetneq E_c(X)\).
\end{enumerate}
\end{proposition}
\begin{proof}
Both \(F\) and \(F\setminus\mathcal C\) are compact.
Sort the \(\binom N2\) absolute scalar products in nonincreasing order.
Each order statistic is continuous: the \(k\)-th largest is the
maximum over \(k\)-element subsets of their minimum.
Successively minimize these finitely many continuous functions on the
remaining compact minimizer sets. This gives a lexicographic minimum \(X\).
Small perturbations of \(X\) remain outside the closed set \(\mathcal C\).
A sufficiently small improvement of coherence would therefore contradict
the first minimized coordinate, proving local minimality.

At a contact vertex \(x\), orient the contact neighbors \(y\) so that
\(\ip{x}{y}=c=\coh(X)>0\); positivity follows because
\(N\geq4\) lines in \(\R^3\) cannot be mutually perpendicular.
If their tangent directions lie in a closed semicircle, choose a unit
tangent \(u\) with \(\ip{u}{y}\leq0\) for all of them.
Use the unit motion
\[
 x(t)=\frac{x+tu}{\sqrt{1+t^2}}.
\]
This is the great-circle motion with angular parameter \(\arctan t\).
For \(t>0\), it gives
\(\ip{x(t)}{y}\leq c/\sqrt{1+t^2}<c\).
For sufficiently small \(t\), continuity also keeps this scalar product
above \(-c\), and all noncontacts retain strict slack.
At least one contact is lost and none is added, strictly improving
the sorted list. This is impossible.

For the third assertion, the sorted list for such a \(Y\) would have fewer
entries equal to \(c\) and all other entries below \(c\). It is therefore
lexicographically smaller. Lean carries these three properties of the
selected packing through the cut and into the case proofs in
\filepath{LinePackings/Geometry/GeometricSelection.lean} and
\filepath{LinePackings/Geometry/Peeling/SelectedPeeling.lean}.
\end{proof}

The compactness and relative openness hypotheses hold for every family
used here. For an isolated code, its full congruence class is closed:
the signed Gram characterization expresses it as a finite union, over
permutations and representative signs, of sets defined by scalar-product
equalities. It lies in the compact product of unit spheres, so is compact.
This argument also covers configurations that do not span the ambient space.
The same argument proves compactness for the full congruence closure of
any compact family \(C\) of unit configurations. In the product of the compact
unit-configuration space and \(C\), the relation \(X\cong Y\) is closed,
again by the finite signed-Gram equations. Its projection onto \(X\) is
therefore compact. For ten lines, \(\Theta\) is continuous, and the admissible
parameter region is a closed subset of
\([0,1/6]\times[0,\pi/6]\), hence compact. The coordinate map is continuous,
so its image and then its full congruence closure are compact.
Uniform isolation of
its nine-line core applies independently of the extra line: once that
core is fixed, every competitive remaining line is already an allowed
extension. Thus the same proposition treats the boundary of the rattler
region as well as its interior.

The finite move used with the proposition is Danzer's
reflection~\cite{D86}, applied simultaneously at antipodes as in
\cite[\S~4]{MT15a}. If
\(\ip{x}{y}=\ip{x}{z}=c\) and \(-1<g=\ip{y}{z}<1\), reflecting \(x\)
across \(\operatorname{span}(y,z)\) gives
\begin{equation}\label{eq:danzer}
 x'=\frac{2c}{1+g}(y+z)-x.
\end{equation}
A certificate must check strict slack with \emph{every} other line.
An efficient exact check can also use
\[
 \ip{x'}{x_j}-\ip{x}{x_j}
   =-\frac{2\det(x,y,z)\det(x_j,y,z)}{1-g^2}.
\]
A known nonzero sign makes one of the old weak packing inequalities
strict after reflection; the other is checked directly.
The reflection rule requires a position for every line, so the slack
checks cover the entire configuration.
The moved line then has exactly two contacts. For five, eight, nine,
eleven, and twelve lines it cannot belong to a listed optimum, whose
minimum contact degree is at least three. For ten lines, if the
endpoint belonged to the stated family, the moved line would be its
extra line; the nine unchanged lines were already the required core,
so the starting configuration was also a family member. This too is
impossible. These checks justify all finite reflections used below;
local minimality alone would not justify them.

\section{Preliminary bounds and contact geometry}
\label{sec:geometry}

\subsection{Small exact polynomial bounds}\label{sec:lp}

Let \(\mu_N\) be the minimum coherence of \(N\) lines in \(\R^3\).
The following coarse lower bounds restrict the domains of the
exhaustive geometric calculations; they apply to every packing,
independently of the proposed values \(c_N\):
\begin{equation}\label{eq:lowerbounds}
 \mu_5\geq\tfrac1{\sqrt6},\quad \mu_8>\tfrac{121}{200},\quad
 \mu_9>\tfrac{63}{100},\quad \mu_{10}>\tfrac{13}{20},\quad
 \mu_{11}>\tfrac{69}{100},\quad \mu_{12}>\tfrac{181}{250}.
\end{equation}
The first is the trace bound \eqref{eq:tracebound} with \(N=5\).
For the others use even Legendre polynomials \(P_k\), defined by
\[
 P_0=1,\quad P_1(t)=t,\quad
 (k+1)P_{k+1}(t)=(2k+1)tP_k(t)-kP_{k-1}(t).
\]
If \(f=\sum a_kP_k\) has \(a_k\geq0\), \(a_0>0\),
\(f(t)\leq0\) for \(\abs t\leq s\), and \(f(1)<Na_0\), then
coherence at most \(s\) is impossible:
\begin{equation}\label{eq:lpbound}
 a_0N^2\leq\sum_{i,j}f(\ip{x_i}{x_j})\leq Nf(1)<a_0N^2.
\end{equation}
This is the two-point linear programming bound for spherical
codes~\cite{DGS77}. Even polynomials give bounds on unoriented lines,
as in the projective-code bounds of Delsarte, Goethals, and
Seidel~\cite{DGS75} and Levenshtein~\cite{L82}. An exploratory
calculation for twelve lines also tested sampled three-point bounds,
following the spherical semidefinite method of Bachoc and
Vallentin~\cite{BV08} and its projective application by Cohn and
Woo~\cite{CW12}.

For completeness, the positivity of each kernel needed here has a
finite algebraic proof. Write \(P_k(t)=\sum_np_nt^n\), and homogenize:
\[
 K_k(x,y)=\sum_np_n(\ip{x}{y})^n
       (\norm x^2\norm y^2)^{(k-n)/2}.
\]
In the monomial vector \(v_k(x)=(x^\alpha)_{\abs\alpha=k}\), this is
\(v_k(x)^TM_kv_k(y)\). With \(j=(k-n)/2\), the multinomial theorem
puts the rational contribution
\[
 p_n\binom n\gamma\binom j\delta\binom j\epsilon
\]
in entry \((\gamma+2\delta,\gamma+2\epsilon)\).
For every degree used below, rational square completion proves
\(M_k\succeq0\): at a positive pivot \(p\), replace the remaining
block \(B\) by \(B-rr^T/p\); at a zero pivot require its remaining
row to be zero. The identity
\[
 p t^2+2t r^Tz+z^TBz
   =p(t+r^Tz/p)^2+z^T(B-rr^T/p)z
\]
proves the test by induction. Thus
\(\sum_{i,j}b_ib_jP_k(\ip{x_i}{x_j})\geq0\) for all real weights,
proving the first inequality in \eqref{eq:lpbound}.

The Lean proof writes each vector using a complex coordinate and a
height. Define
\[
 R_0(s,t)=1,\quad R_1(s,t)=s,\quad
 R_{m+2}(s,t)=2sR_{m+1}(s,t)-tR_m(s,t).
\]
The identity \(z\bar z=\abs z^2\) gives
\(R_m(\Re z,\abs z^2)=\Re(z^m)\), including \(z=0\).
Let \(D_{km}=P_k^{(m)}\), \(\lambda_{k0}=1\), and
\(\lambda_{km}=2(k-m)!/(k+m)!\) for \(1\leq m\leq k\).
For each \(k\in\{0,2,4,6,8,10,12,14\}\), the finite identity
\[
 P_k(s+ab)=\sum_{m=0}^k\lambda_{km}D_{km}(a)D_{km}(b)
 R_m\bigl(s,(1-a^2)(1-b^2)\bigr)
\]
is checked by exact polynomial arithmetic. For unit vectors
\(x=(\Re z,\Im z,a)\) and \(y=(\Re w,\Im w,b)\), put
\(s=\Re(w\bar z)\). Then \(1-a^2=\abs z^2\), and each summand
is a positive multiple of the real Gram kernel of
\(D_{km}(a)z^m\). Weighted double sums are therefore nonnegative
squared norms. No polar angle or division by a radius occurs, so the
poles are included. The recurrence, these eight complete identities,
and their actual unit-vector and finite-sum consequences are checked in
\filepath{LinePackings/Arithmetic/LegendrePolynomials.lean}, \filepath{LinePackings/Arithmetic/PowerKernels.lean},
\filepath{LinePackings/Arithmetic/LegendreKernels.lean}, the degree modules in
\filepath{LinePackings/Arithmetic/Legendre/},
and \filepath{LinePackings/Arithmetic/LegendreBounds.lean}. For degrees four through fourteen, the
Lean checker constructs the coefficients of each derivative from the
finite binomial formula for $P_k$. It clears rational denominators by
least common multiples and compares normalized integer polynomials.
A single proof identifies evaluation of those polynomials with the two
sides of the identity at every real triple $(a,b,s)$. Each degree then
requires one closed coefficient check. When applying the linear
programming inequality, only degrees with nonzero coefficients require
a kernel positivity proof.

For \(N=8,9,10,11\), take \(a_0=1\), with the following other
nonzero coefficients; omitted coefficients are zero:
\[
\begin{array}{c|c|rrrrr}
N&s&a_2&a_4&a_6&a_{10}&a_{12}\\ \hline
8&121/200&3.80875514&2.64475560&0&0.41936724&0\\
9&63/100&4.079016&3.068878&0&0.492260&0\\
10&13/20&4.396873&3.556380&0&0.568691&0\\
11&69/100&4.055090&4.018152&1.630229&0&0.133362
\end{array}
\]
The terminating decimals are exact rationals. Each row has \(f(1)<N\).
Negativity on \([-s,s]\) is checked by rational Bernstein subdivision
in \(y=t^2\): on an interval, express the polynomial in the Bernstein
basis, whose nonnegative functions sum to one; negative coefficients
imply negativity. Explicitly, for \(q(y)=\sum_{i=0}^d q_i y^i\)
on \([0,L]\), its coefficients in
\(\binom dk(y/L)^k(1-y/L)^{d-k}\) are
\[
 b_k=\sum_{i=0}^k q_iL^i\frac{\binom ki}{\binom di}.
\]
Start with \(L=s^2\). To bisect, repeatedly replace a row by
the averages of adjacent entries. The first entries of the successive
rows give the left child's coefficients, and the last entries in
reverse order give the right child's. Check every terminal interval.

For \(N=12\), set \(s=(181/250)^2\) and take
\[
 f(t)=(t^2-s)(t^2-23/1250)^2(t^2-731/5000)^2
       (t^4-(20129/10000)t^2+10798/10000).
\]
The last factor is positive by completing the square.
Expansion by the recurrence gives nonnegative even Legendre
coefficients and \(f(1)/a_0<12\).
These inequalities concern the full \(N\)-line packing even when its
contact core has fewer vertices.
In Lean, a single sign test covers the four rows. For each interval
\([l,u]\) in the squared inner product, substitute
\(y=(l+ux)/(1+x)\) and multiply by \((1+x)^{d+1}\), where \(d=\deg q\).
Nonpositive coefficients of the resulting polynomial give the bound for
every \(x\geq0\), and the test checks \(q(u)\leq0\) separately. Bisecting
only when the test fails gives respectively \(5,7,7,6\) closed pieces.
The resulting universal bounds are proved in
\filepath{LinePackings/DimensionThree/Eight/CoherenceBound.lean},
\filepath{LinePackings/DimensionThree/Nine/CoherenceBound.lean},
\filepath{LinePackings/DimensionThree/Ten/CoherenceBound.lean},
\filepath{LinePackings/DimensionThree/Eleven/CoherenceBound.lean}, and
\filepath{LinePackings/DimensionThree/Twelve/CoherenceBound.lean}. None assumes a contact graph, a
minimizer, or the correctness of an external computation.

\subsection{The contact graph is embedded and connected}

Tammes posed the problem of maximizing the minimum separation of
points on \(S^2\)~\cite{T30}. Sch\"utte and van der Waerden~\cite{SW51}
and Danzer~\cite{D86} used contacts between closest pairs to solve
small cases. In the line-packing problem each point moves together
with its antipode.

In the rest of the three-dimensional proof let
\(\delta=\arccos c\in(0,\pi/2)\).
Lift each line to its two antipodal points, and join contacting lifted
points by their short great-circle arcs of length \(\delta\).
Two nonincident edges cannot cross: take an endpoint of each within
\(\delta/2\) of the crossing; the strict triangle inequality gives
two packing points less than \(\delta\) apart. Collinear overlap or
a vertex in an edge interior likewise violates separation.
Thus this is an embedded antipodal graph. Delete only its isolated
vertices, retaining them as packing points to be placed later.

Here is a purely algebraic verification of the same embedding assertion.
For unit vectors \(p,q\), the short arc is the set of unit vectors
\(ap+bq\), with \(a,b\geq0\). Equivalently it is the image of
\([0,1]\) under
\[
 t\longmapsto\frac{(1-t)p+tq}{\norm{(1-t)p+tq}}.
\]
When \(-1<\ip pq<1\), this is a continuous injective parametrization,
hence a closed embedding. The denominator never vanishes: the scalar
product of its numerator with \(p+q\) is \(1+\ip pq>0\).
That identity also shows that equality of two normalized points forces
equality of the denominators and then equality of the parameters.

More generally, suppose \(\ip pq,\ip rs\geq c\), while all four
cross scalar products are at most \(c\), where \(0\leq c<1\).
A putative intersection \(z=ap+bq=dr+es\), with all coefficients
nonnegative and \(\norm z=1\), would satisfy
\[
 (1+c)(a+b)^2\leq2,\qquad (1+c)(d+e)^2\leq2,\qquad
 1\leq c(a+b)(d+e).
\]
The first two follow by expanding the squared norms and using
\((1-c)(a-b)^2,(1-c)(d-e)^2\geq0\). They imply
\((1+c)(a+b)(d+e)\leq2\), contradicting the third inequality
because \(c<1\). Taking \(r=s\) excludes every other packing
vertex from an edge. If two edges share \(p\), compare the
coefficients of \(p\) in \(ap+bq=dp+er\). Unless the common point
is \(p\), both \(b,e\) are positive; according to whether
\(a\geq d\) or \(d\geq a\), this places \(r\) on the arc
\(pq\) or \(q\) on the arc \(pr\), already excluded.
Thus incident edges meet only at their common endpoint.
These statements, their compactness and topology, and their application
to the actual vertices \((i,\pm)\) are formalized in
\filepath{LinePackings/Geometry/Spherical/SphericalSegments.lean},
\filepath{LinePackings/Geometry/Spherical/SphericalArcTopology.lean}, and
\filepath{LinePackings/Geometry/Contact/LiftedContacts.lean}. The strict-star condition from the selector
is transported to these actual lifted neighbors in
\filepath{LinePackings/Geometry/Contact/LiftedContactStars.lean}.

\begin{lemma}\label{lem:connected}
A nonempty finite embedded geodesic graph on \(S^2\), without isolated
vertices, is connected if at every vertex the incident tangent directions
are not contained in a closed semicircle.
\end{lemma}
\begin{proof}
For two distinct graph components, let \(A,B\) be their geometric
traces, the finite unions of their closed edge arcs. These traces are
nonempty and compact, and embeddedness makes them disjoint. Maximize
\(h=\ip{x}{y}\) over \(x\in A,y\in B\).
Equality \(h=1\) would give \(x=y\), contradicting disjointness.
The other strict inequality uses the absence of isolated vertices:
\(A\) contains two distinct points of an edge. If \(h=-1\),
maximality and the unit-vector scalar-product bound would force both
points to equal \(-y\). Thus \(-1<h<1\).
Neither point is a vertex: the nonzero tangent projection
\(y-hx\) has positive scalar product with some incident direction,
along which \(h\) increases. At interior edge points, stationarity
gives unit tangents \(u,v\) perpendicular to both \(x\) and \(y\).
Their common orthogonal complement is one-dimensional, since
\(x,y\) are independent in \(\R^3\). Hence \(u=\pm v\);
reverse one interior parameter so \(u=v\). Moving both points a small common
distance gives scalar product
\[
 h\cos^2t+\sin^2t=h+(1-h)\sin^2t>h,
\]
a contradiction.
\end{proof}

Proposition~\ref{prop:selection} supplies the hypothesis.
The lifted core is therefore connected, as is its projective quotient.
It is nonempty because some pair attains \(c>0\).

For the actual contact graphs, the formal proof defines a component trace
directly as the union of arcs whose initial vertex is reachable from the
chosen vertex. The previously proved arc intersections give disjointness
of distinct traces, without assuming a separate graph-realization theorem.
The local variations can use the same rational parameter as the selector:
\[
 R_{x,u}(s)=\frac{x+su}{\sqrt{1+s^2}},\qquad R_{x,u}'(0)=u.
\]
At an interior arc point \(x=ap+bq\), both coefficients are positive.
For a tangent \(u=\alpha p+\beta q\), the coefficients of
\(x+su\) are \(a+s\alpha,b+s\beta\), so both signs of a sufficiently
small parameter stay on the actual arc after normalization. At an
endpoint, the outgoing tangent \(q-\ip pq p\) gives the corresponding
one-sided statement. Thus a positive first derivative excludes a vertex,
whereas an interior maximum gives zero first derivative. No positivity
assumption on the maximizing scalar product \(h\) is used.
The common-tangent identity is
\[
 \ip{R_{x,u}(s)}{R_{y,u}(s)}=\frac{h+s^2}{1+s^2}>h
 \quad(s\ne0).
\]
One algebraic check of the dimension-three tangent alignment uses the
Gram matrix of \(x,y,u,v\): its zero determinant is
\((1-h^2)(1-\ip uv^2)=0\), so \(\ip uv=\pm1\).
These steps are verified in \filepath{LinePackings/Geometry/Topology/ArcVariations.lean},
\filepath{LinePackings/Geometry/Topology/ArcTangents.lean},
\filepath{LinePackings/Geometry/Contact/ContactComponents.lean},
\filepath{LinePackings/Geometry/Contact/ContactComponentMaxima.lean}, and
\filepath{LinePackings/Geometry/Contact/ContactConnectedness.lean}.
The actual induced graph on the nonisolated vertices is proved connected,
including nonemptiness from positive coherence. Projection to the original
line labels then gives the projective-core conclusion in
\filepath{LinePackings/Geometry/Spherical/ProjectiveContacts.lean}. Finally,
\filepath{LinePackings/Geometry/Peeling/ConnectedSelection.lean}
applies both conclusions to the very same configuration produced by the
compact-family selector, retaining its local and contact-loss minimality.

\subsection{Convex hemispherical disk faces}\label{sec:faces}

\begin{lemma}\label{lem:faces}
Suppose a nonempty finite embedded graph on \(S^2\) has short geodesic edges,
no isolated vertices, and every consecutive tangent gap is less than
\(\pi\). Every complementary component is the interior of a convex
spherical polygon whose closure lies in an open hemisphere.
Its boundary is simple and its closure is a disk.
\end{lemma}
\begin{proof}
We first avoid assuming that the boundary is simple. Extend all edges
to great circles, add three mutually perpendicular great circles, and
triangulate the resulting cells. For a chosen component \(U\), glue
the closed triangles belonging to it across edges not in the graph,
keeping distinct occurrences of a boundary vertex separate.
This gives a compact intrinsic completion \(F\). Its local models are
spherical disks and spherical wedges of angle less than \(\pi\),
with artificial straight subdivisions of angle \(\pi\).
It has the same interior as \(U\).
Any two points of \(F\) have a shortest intrinsic path: uniformly
Lipschitz paths of bounded length have a uniformly convergent subsequence
in the finite compact gluing, by a diagonal subsequence on a countable
dense parameter set. Length, as a supremum of sums over partitions,
is lower semicontinuous.

A shortest path between interior points cannot meet a genuine corner:
two rays in a wedge of angle less than \(\pi\) can be shortened.
At a smooth boundary point it would be tangent to the boundary great
circle and continue along it until a corner, also impossible.
Thus the path is an interior great-circle arc.
It has length at most \(\pi\). Otherwise take an interior subarc
of length \(\ell\in(\pi,2\pi)\), with endpoints \(A,B\), midpoint
\(M\), and normal \(n\). Replacing the midpoint by
\(M_\epsilon=\cos\epsilon M+\sin\epsilon n\) increases both
endpoint scalar products from \(\cos(\ell/2)\) to
\(\cos\epsilon\cos(\ell/2)\). The two shorter joining arcs stay
inside \(U\) for small \(\epsilon\) and have smaller total length.

There are no antipodal interior points. If \(p,-p\in U\), at least
one great semicircle between them lies in \(U\). The set of its
allowed initial directions is open by compactness of the semicircle.
It is also closed. A limiting semicircle cannot meet a corner,
because opposite tangent rays cannot fit in a wedge of angle less
than \(\pi\); after a subsequence, the neighboring semicircles use
the same one of the finitely many wedges. If it touches an edge
interior it must be tangent, and continuation along that edge reaches
a genuine corner before either endpoint, since the edge is shorter
than \(\pi\). This is again impossible. The circle of initial
directions is connected, so all semicircles would lie in \(U\),
covering the sphere and contradicting the nonempty graph.
It follows that the unique short arc between any two points of \(U\)
lies in \(U\).

Let \(C=\{rx:r>0,x\in U\}\) and \(D=\overline C\).
Then \(C\) is an open convex cone not containing zero, \(D\) is
proper and has nonempty interior, and \(C=\operatorname{int}D\).
For the last equality, if \(b\in C\) and \(y\in\operatorname{int}D\),
write \(y=(1-t)b+tz\), with \(t<1\) sufficiently close to one
and \(z\in D\). Approximate \(z\) by \(z_j\in C\) and replace \(b\)
by \((y-tz_j)/(1-t)\in C\). Convexity gives \(y\in C\).
Properness follows because a point of \(C\) and an approximation
in \(C\) to its negative would, by openness, force zero into \(C\).

The cone \(D\) contains no line. If it contained \(\R p\), then
\[
 D=\R p+(D\cap p^\perp).
\]
The planar factor is a proper closed convex sector with nonempty
interior, of angle at most \(\pi\). Thus \(U\) would be the
interior of a spherical lune or hemisphere. A semicircular side
of length \(\pi\), subdivided into graph edges shorter than \(\pi\),
has an interior graph vertex where the face angle is \(\pi\).
This contradicts the strict tangent-gap hypothesis.

Set \(K=D\cap S^2=\overline U\). Its Euclidean convex hull does
not contain zero: a positive linear relation among its points
would put a point and its negative in \(D\).
This convex hull is compact. Indeed every convex combination
reduces to at most four points by eliminating coefficients along
an affine dependence, and the combinations of four points form a
compact set. Its minimum-norm point \(a\ne0\) satisfies
\(\ip a x\geq\norm a^2>0\) for all \(x\in K\).
Thus \(K\) lies in an open hemisphere.

Gnomonic projection onto \(\ip a z=1\) sends \(K\) to a compact
planar convex set with nonempty interior and boundary in finitely
many straight edges. It is a convex polygon with simple boundary.
Radial parametrization from an interior point identifies it with
a closed disk. Projection back proves the lemma.
\end{proof}

Face closures contain no antipodal pair, so quotienting by antipodes
is injective on each closure. The projective faces are therefore
disks with simple boundaries too. An isolated packing point lies
in a face interior: it cannot lie on a contact edge, where it would
be too close to an endpoint.

\subsection{The convex-hull proof and the face rotations}
\label{sec:hullfaces}

The proof of Lemma~\ref{lem:faces} uses intrinsic shortest paths. For
the actual packing there is a finite alternative, which is the proof
used in Lean. It identifies the faces by merging facets of a convex hull
and produces their ordered boundaries at the same time.

\paragraph{The hull and its contact edges.}
Let \(S\) be the nonisolated lifted vertices and \(H=\conv S\).
The strict-star condition forces \(S\) to span \(\R^3\), since a
unit normal to a proper span would be orthogonal to every tangent
direction at a core vertex. Antipodal symmetry then puts zero in the
interior of \(H\). Each ray from zero meets \(\partial H\) exactly
once, giving a radial homeomorphism \(\partial H\to S^2\).
For a contact \(p,q\), the functional \(\ip{p+q}{\,\cdot\,}\) has value
\(1+c\) at \(p,q\) and at most \(2c<1+c\) at every other generator.
It exposes precisely the chord \([p,q]\), which projects to the
whole contact arc.

For any supporting form \(f\leq1\), the height-one section is the
convex hull of the generators with \(f(x)=1\). This follows by
examining equality in the weighted average of the support values.
Supporting hyperplanes and finiteness give a cover of \(\partial H\)
by maximal proper exposed faces. Such a face has affine dimension
two. Otherwise a nonzero form \(g\) annihilating its active generators
would allow a tilt \(f+tg\), where
\[
 t=\min_{\substack{x\in S\\g(x)>0}}\frac{1-f(x)}{g(x)}.
\]
The tilt retains every active generator and adds at least one.
Full span and antipodality make the minimum positive and attained.
The resulting facets are convex polygons with all their generators
on a circle. Distinct facets have at most two common generators,
since three unit vectors of common positive height are linearly
independent and hence determine the normalized support. Their
intersection is empty, a vertex, or a whole ridge. At a ridge
\([p,q]\), the supports of height one at \(p,q\) form a one-parameter
pencil. Starting from a support exposing the ridge, the positive and
negative slack minima give the two endpoints of its supporting
interval. Exactly these endpoints add a third generator, so exactly
two facets contain the ridge. Their support difference separates the
two cones and vanishes on \(\operatorname{span}(p,q)\). These
arguments are formalized in \filepath{LinePackings/Geometry/Contact/ContactCoreHull.lean},
\filepath{LinePackings/Geometry/Contact/ContactExposedEdges.lean},
\filepath{LinePackings/Geometry/Contact/ContactCoreFacets.lean},
and \filepath{LinePackings/Geometry/Contact/ContactFacetIncidence.lean}.

\paragraph{Merging across noncontact ridges.}
For a facet \(F\) let \(Q_F\) be its radial image and \(K_F\) its
nonnegative cone. The normalized supporting plane \(f=1\) maps
homeomorphically onto the hemisphere \(f>0\) by radial projection,
with inverse \(z\mapsto z/f(z)\). Thus facet interiors and frontiers
map to the corresponding sphere-relative sets. At the interior of
a ridge the two incident facets are the only ones present. A
noncontact ridge has no trace in its open arc, since intersecting the
interior of an exposed contact chord would force the same endpoints.
Consequently the closures of the contact faces are precisely the
unions of the \(Q_F\)'s over components of the graph of facets joined
across noncontact ridges. To see completeness, group the facets whose
interiors belong to a given contact face. Their closures cover the
face closure by density of the facet interiors and finiteness of the
cover. If the group split into disconnected sets of facets, the two
finite closed unions would have to meet in the open contact face by
connectedness. Such an intersection is an open noncontact ridge and
gives a joining edge. See \filepath{LinePackings/Geometry/Contact/ContactFaceFacetReachability.lean}.

Grow one reachable group of facets by adding one incident facet at
a time, always across a noncontact ridge. The induction maintains
convexity of the union of the cones and absence of trace in the
interior of its unit section. Suppose the attachment is across
\([p,q]\). The open interior of the new facet cone is disjoint from
the old convex cone, so separation gives opposite weak signs for
their whole cones on a form with kernel \(\operatorname{span}(p,q)\).
Both cones contain \(p,q\) and zero, which fixes this kernel and
the zero threshold. Near \(p\), use the tangent chart
\(z\mapsto z/\ip pz-p\). The incident contact arcs are straight
rays, and the other arcs stay away from a sufficiently small ball.
The old and new interior patches in this ball are convex and
connected. Their closures meet on the open ridge off the trace,
so the patches lie in one common open sector between consecutive
contact rays. The same holds at \(q\). The closed sectors confine
the two cone sections locally and have widths less than \(\pi\).

The local sector at \(p\) bounds the tangential projection of
every \(x\) in either cone. Indeed
\[
 p+t(x-\ip px p)=(1-t\ip px)p+tx
\]
belongs to that cone for small \(t>0\), and normalization followed
by the tangent chart gives \(t(x-\ip px p)\). The sum of the two
unit boundary tangents of the sector is strictly positive on every
nonzero vector of the closed sector. It gives a linear form \(f_p\)
nonnegative on both cones with \(f_p(p)=0\) and \(f_p(q)>0\).
The analogous form \(f_q\) has \(f_q(q)=0\) and \(f_q(p)>0\).
On the separating plane these inequalities force a point \(ap+bq\)
of either cone to have \(a,b\geq0\). Thus their intersection is
exactly the cone of the shared ridge, and a segment joining points
in opposite cones crosses the separating plane in that intersection.
This proves convexity of the actual union. The form \(f_p+f_q\)
is positive on every nonzero point of the union, giving a common
open hemisphere. Only points of the shared ridge could introduce
trace into the enlarged interior. Its open arc is a noncontact, and
the local sectors exclude both endpoints from the interior.

The finite induction therefore gives a compact convex spherical
polygon in one open hemisphere for each component of the facet
graph. Its sphere-relative interior is the actual contact face.
Gnomonic projection makes its closure a planar convex polygon.
Radial parametrization from a planar interior point gives a disk
chart taking the open disk, closed disk and circle to the face,
closure and frontier. In particular antipodal face closures are
disjoint. The cone attachment and the disk chart are proved in
\filepath{LinePackings/Geometry/Convex/FacetBlockAttachmentGeometry.lean},
\filepath{LinePackings/Geometry/ReachableFacetBlockGeometry.lean},
\filepath{LinePackings/Geometry/Contact/ContactFaceConeGeometry.lean}, and
\filepath{LinePackings/Geometry/Contact/ContactFaceDisks.lean}.

\paragraph{From faces to rotations.}
At a boundary vertex the whole face occupies one of the strict
tangent sectors. Its intersection with a small tangent-chart ball
is connected by convexity, and its frontier there consists of the
two rays of that sector. An open point of a contact arc in the
frontier puts the entire arc in the frontier by the facet incidence
argument. Conversely, a contact arc joining two frontier vertices stays
in the face closure by convexity and cannot meet its open interior.
Hence the induced contact graph on all frontier vertices
has degree two and traces the whole frontier. A disconnected graph
would split the circle frontier into disjoint compact arc unions.
It is therefore a single simple cycle. Its projective labels are
distinct because the entire face lies in one open hemisphere.
Every contact arc has two distinct incident faces, since otherwise
the two hull facets at that edge would belong to the same merged
region and put the open contact arc in its interior.

Orient the tangent planes using the ambient determinant. At \(p\)
the positive rotation \(\rho\) of outgoing directed edges, or
\emph{darts}, moves to the next tangent in the positive direction.
The positive sectors have pairwise disjoint interiors and exhaust
the tangent circle apart from finitely many rays. Their angles
therefore sum to \(2\pi\). For the measure calculation, a short
sector on the unit tangent circle is a metric ball centered at the
normalized sum of its boundary tangents, of radius half the angle.
Write \(\bar e\) for reversal of a dart
\(e\) and \(A\) for its antipode. For \(e:p\to q\) the face \(L(e)\)
on its positive side has \(\det(p,q,z)>0\) in its interior.
The other face is \(L(\bar e)\). The two rays of the positive
corner at \(q\) give the successor
\(\phi(e)=\rho^{-1}(\bar e)\) around \(L(e)\). The entire orbit of
\(\phi\) is its boundary cycle. Antipodes reverse the tangent
rotations, \(A\rho=\rho^{-1}A\), and \(A\bar e\) lies in the
oppositely traversed boundary of the antipodal face. These
identifications, including the closing corner, are supplied by
\filepath{LinePackings/Geometry/Contact/ContactFaceBoundaryCycles.lean},
\filepath{LinePackings/Geometry/Contact/ContactTangentAngleSums.lean}, and
\filepath{LinePackings/Certificates/Geometry/RotationFaceOrbitsPacking.lean}.

One can recover the sphere directly from these finite data.
For each dart take a square with coordinates \((r,t)\in[0,1]^2\),
collapse \(r=0\), join its \(t=1\) seam to the \(t=0\) seam of
\(\phi(e)\), and identify \((1,t)\) with \((1,1-t)\) on \(\bar e\).
Use the same normalized chord parameter on the two sides of each
edge. Pull it back to the boundary of a disk chart for \(L(e)\),
and use the radius \(r\) in that chart. Within each face, equality
of the resulting sphere points means either two centers or equal
radii and equal boundary points. On the trace, equality means the
same edge point or a common original vertex. All dart occurrences
at a vertex are identified by following its full rotation. These
are exactly the stated seams, so the evaluation is a continuous
bijection from a compact quotient to the sphere. Paired face charts
can be taken to satisfy \(g_{-C}(z)=-g_C(\bar z)\), where here
\(\bar z\) is complex conjugation. Then the combinatorial map
\((e,r,t)\mapsto(A\bar e,r,1-t)\) realizes the antipode on the
whole sphere. Quotienting by it gives the projective cellulation.
Each closed face remains an embedded disk, and every isolated
line remains in an open face. The census uses the actual disk faces
and corner orders established above.

\subsection{Common local inequalities}\label{sec:localgeometry}

We use the spherical cosine rule, obtained by taking scalar products
of tangent projections of unit vectors, and the spherical area formula.
The latter has an elementary proof: a lune of angle \(\theta\)
has area \(2\theta\), by rotation invariance and subdivision of the
sphere. The three pairs of lunes of a triangle cover the sphere
once and the triangle and its antipode three times. Thus
\(4(A+B+C)=4\pi+4E\), where \(E\) is the triangle's area and
\(A,B,C\) its angles. Triangulating a convex
\(k\)-gon gives angle sum minus \((k-2)\pi\).

Put
\[
 \alpha=\arccos\frac{c}{1+c}.
\]
Two contact directions at a vertex are separated by at least
\(\alpha\), by the cosine rule applied to their neighbors.
Since \(c<1\), \(\alpha>\pi/3\), giving degree at most five;
the strict-star condition gives degree at least three.

Here is an algebraic proof of the upper degree bound, avoiding angular
ordering. Suppose a unit vector \(p\) has six distinct lifted contact
neighbors \(q_j\), so \(\ip p{q_j}=c\), and set
\[
 u_j=\frac{q_j-cp}{\sqrt{1-c^2}},\qquad s=\frac{c}{1+c}<\frac12.
\]
They are unit vectors in the real two-dimensional plane \(p^\perp\), and
\[
 \ip{u_i}{u_j}=\frac{\ip{q_i}{q_j}-c^2}{1-c^2}\leq s\quad(i\ne j).
\]
Identify this plane isometrically with \(\mathbb C\), writing its unit
vectors as \(z_j\). For the first-kind Chebyshev polynomials
\(T_0=1,T_1=t,T_{k+2}=2tT_{k+1}-T_k\), the unit equation gives
\[
 z^{k+2}+z^k=2\operatorname{Re}(z)z^{k+1},\qquad
 T_k(\operatorname{Re}z)=\operatorname{Re}(z^k).
\]
Consequently their real inner products satisfy
\[
 \sum_{i,j}T_k(\ip{z_i}{z_j})=
 \left\lvert\sum_i z_i^k\right\rvert^2\geq0.
\]
Now take \(f_s(t)=(t+1)(t+1/2)^2(t-s)\). Its Chebyshev coefficients
for degrees zero through four are, respectively,
\[
 \frac{4-5s}{4},\quad\frac{7-8s}{4},\quad
 \frac{9-8s}{8},\quad\frac{2-s}{4},\quad\frac18.
\]
All are positive for \(s<1/2\), while \(f_s(t)\leq0\) on
\([-1,s]\), and
\[
 f_s(1)=\frac92(1-s)<6\frac{4-5s}{4}.
\]
For six points the ordered double sum would therefore obey
\[
 36\frac{4-5s}{4}\leq\sum_{i,j}f_s(\ip{z_i}{z_j})
 \leq6f_s(1)<36\frac{4-5s}{4},
\]
a contradiction. This proves the lifted degree bound. Projection of the
lifted neighbor set onto the original line labels proves the projective
bound as well. The calculation itself also allows \(c=0\): opposite
lifts may then both be neighbors, but their scalar product is \(-1\)
and satisfies the required upper bound. No bijection between the two
neighbor sets is assumed at that endpoint.
The kernels, certificate, actual plane isometry, and degree bounds are
formalized in \filepath{LinePackings/Geometry/Circles/CircleKernels.lean},
\filepath{LinePackings/Geometry/Circles/CircleDegree.lean},
\filepath{LinePackings/Geometry/Circles/TangentCircleBound.lean}, and
\filepath{LinePackings/Geometry/Contact/ContactDegree.lean}.

A triangular face has all angles \(\alpha\).
For a nontriangular face, each corner angle is strictly larger than
\(\alpha\), since equality would add a diagonal contact.

For \(c>1/2\), \(\alpha<2\pi/5\).
An equilateral convex spherical quadrilateral has alternating
angles \(p,q\) satisfying
\begin{equation}\label{eq:rhombus}
 \cot(p/2)\cot(q/2)=c,\qquad
 \alpha<p,q<2\alpha,\qquad p+q>3\alpha.
\end{equation}
Here is a derivation. Its diagonals bisect opposite angles, by the
two-circle description or congruence of the triangles cut by a diagonal.
The spherical cosine rule for those triangles gives the cotangent
identity. Its decreasing involution
\[
 h_c(p)=2\arctan\frac{1}{c\tan(p/2)}
\]
takes \(\alpha\) to \(2\alpha\), so the noncontact diagonals give
the indicated strict range. Differentiation gives
\[
 h_c'(p)=-\frac{\sin q}{\sin p},\qquad
 h_c''(p)=\frac{\sin q(\cos q+\cos p)}{\sin^2p}<0.
\]
The sign follows from \(p+q>\pi\), the positive area of the rhombus.
Strict concavity above the chord between
\((\alpha,2\alpha)\) and \((2\alpha,\alpha)\) gives the last inequality.
All other face angles are less than \(\pi\).
Thus, if \(t,q,r\) count the incident triangles, quadrilaterals,
and larger faces at a vertex,
\begin{equation}\label{eq:cornerweight}
 2t+4q+5r>10.
\end{equation}
The Lean proof assigns each outgoing dart at a fixed lift to its positive
face. That face or its antipode occurs in the completed disk list, exactly
at a word whose projected labels contain the vertex. The assignments are
injective because the positive outgoing dart of a face at a vertex is
unique, and the same lift cannot belong to both antipodal copies. Summing
the strict corner inequalities and using the positive rotation's exact
angle sum proves the weight bound for the literal stored words.

A convex hemispherical polygon has perimeter less than \(2\pi\).
One elementary proof takes the inward normals to its successive
edge planes: the polar polygon has interior angles
\(\pi-\ell_i\), where \(\ell_i\) are the original side lengths.
Triangulation and the spherical triangle area formula give polar
area \(2\pi-\sum_i\ell_i>0\).
Consequently a \(k\)-face obeys \(k\delta<2\pi\).
For the eight- and nine-line searches the weaker bound
\(k\delta\leq2\pi\) already gives \(k\leq7\), since both candidate
coherences are below \(1/\sqrt{2}\). The Lean proof obtains the strict bound
directly from the oriented face. Project its vertices from the origin
onto a plane of height one and let \(d_i\) be the forward direction of
projected edge \(i\). On the sphere the edge endpoint lies on the arc
from its starting vertex to the normalized horizontal direction \(d_i\).
Adding these arc lengths and applying the angular triangle inequality
at successive vertices bounds the perimeter strictly by
\(\sum_i\angle(d_i,d_{i+1})\). Indeed, successive horizontal edge
directions are independent at a strict corner, and the common vertex
has positive height. The three vectors are therefore independent,
which excludes equality in the angular triangle inequality.
At each projected corner, every direction
strictly between the two inward normals exposes that corner uniquely.
The open normal sectors therefore have disjoint interiors and their
angles sum to at most \(2\pi\).

Since all upper coherences used for \(N\geq8\) are less than \(3/4\)
and \(\arccos(3/4)>2\pi/9\), these faces have at most eight sides.
For example, \(2\pi/9<7/10\) and
\(\cos x\geq1-x^2/2\) give \(\cos(2\pi/9)>3/4\).
For five lines, projective simplicity and at most five vertices
give at most five sides per face and degree at most four.

A negative closed walk in the projective map lifts to a path
between antipodes, of length at least \(\pi\). Thus there are at least
four edges for eight through eleven lines and five for twelve lines.
For five lines, simplicity already forces a negative closed walk
to have at least three edges. These are the only changes of
negative-girth parameter in the common census.

The short negative-walk exclusions also have direct algebraic proofs.
For a three-edge lift \(p,q,r,-p\), expansion gives
\(0\leq\norm{p-q+r}^2=3-6c\), so \(c\leq1/2\).
For a four-edge lift \(p,q,r,s,-p\), Cauchy--Schwarz gives
\[
 4c^2=\ip{q}{p+r}^2\leq\norm{p+r}^2,\qquad
 4c^2=\ip{s}{r-p}^2\leq\norm{r-p}^2.
\]
Adding yields \(c^2\leq1/2\). A two-edge lift would force
\(c=-c\). Hence \(c>1/2\) excludes all negative walks of length
at most three, and \(c^2>1/2\) excludes those of length at most
four. The proofs allow repeated vertices and are checked for actual
walks in the lifted graph in \filepath{LinePackings/Geometry/Contact/NegativeContactCycles.lean}.
For \(N\geq7\), the already proved orthoplex bound gives
\(c\geq1/\sqrt3>1/2\), so the four-edge cutoff needs no further
preliminary bound; this is checked in \filepath{LinePackings/Geometry/Contact/ContactGirth.lean}.
For twelve lines, the proved universal lower bound
\(c>181/250\) gives \(c^2>1/2\). Thus the five-edge cutoff
also applies without an additional numerical premise; this composition
is checked in \filepath{LinePackings/DimensionThree/Twelve/ContactGirth.lean}.

The executable short-path test is also linked to these actual walks.
A realized list of signed contact records has valid distinct labels and
the stated signed scalar product on every stored edge. Induction on its
depth shows that \code{pathWithin} returning true produces an actual
lifted contact walk of at most that depth, including its length-zero case.
The canonical list built from the configuration's contact pairs supplies
such a realization. A path to the opposite sign of a proposed neighbor,
followed by the antipode of the proposed contact, gives a negative walk
one edge longer. Thus the four-edge cutoff justifies the depth-two
insertion test, and the five-edge cutoff justifies the depth-three test
under its stronger coherence premise. These implications are checked in
\filepath{LinePackings/Census/ContactEdges.lean} and \filepath{LinePackings/Census/ContactPaths.lean}.
They require neither completeness nor uniqueness of the partial edge list;
they establish soundness of this filter, not coverage of the face-peeling
search or the separate degree-count invariants for lists with no repeated
edge records.

\section{One exhaustive census of signed contact maps}
\label{sec:census}

Musin and Tarasov enumerated irreducible spherical contact
graphs~\cite{MT14} and used graph enumeration and geometric
exclusions to solve the thirteen- and fourteen-point Tammes
problems~\cite{MT12,MT15b}. Mixon and Parshall applied this approach
to the antipodal lift of eight lines~\cite{MP22}.

Barnette gave a construction generating all triangulations of the
projective plane~\cite{B82}. In the initial investigation of twelve
lines we used Sulanke and Lutz's catalogue of \(114{,}478\)
twelve-vertex triangulations of the projective plane~\cite[Table~4]{SL09}.
We first generated the contact maps for that problem with Sulanke's
\texttt{surftri}~\cite{S17}, which extends the \texttt{plantri}
generator of Brinkmann and McKay~\cite{BM07}. The disk recursion in
Section~\ref{sec:recursion} generates the signed contact maps directly.

\subsection{Objects and the elementary cutting lemma}

A signed rotation system records, at each projective vertex \(i\), the
cyclic list of its neighbors and the signs \(s_{ij}\) of their contact
scalar products. The lift has vertices \((i,\epsilon)\),
\(\epsilon=\pm1\), with edges to \((j,\epsilon s_{ij})\).
The rotation at the negative lift is the reverse of that at the positive
lift. A walk is \emph{negative} when the product of its edge signs is
\(-1\), equivalently when it lifts to a path between antipodes.
The full rotations are essential: an abstract contact graph would omit
the faces and the antipodal gluing. A spherical cover means the finite polygonal cell surface encoded by the rotations.
In the printed encoding, letters \(a,b,\ldots\) stand for vertices
\(0,1,\ldots\); lowercase denotes a positive edge and uppercase
a negative edge. The initial integer is the number of vertices,
and the comma-separated words give their cyclic neighbor lists.
To trace lifted faces, from the directed edge \(u\to v\) take
the neighbor immediately preceding \(u\) in the rotation at \(v\),
and continue until that directed edge returns. Project each face
to vertex names and choose the lexicographically smallest cyclic
rotation in either direction. Sorting these keys gives a fixed
projective face order; each key occurs twice in the lift.

\paragraph{The cut along a shortest negative walk.}
The nonempty connected lifted core has a walk from a vertex to
its antipode. Choose such a walk of minimum length \(k\) over all
starting vertices. It has no repeated lifted vertex. A repeated
projective label among its first \(k\) vertices would be either a
repetition or a shorter antipodal subwalk. Thus its projection is
a simple negative cycle, with \(3\leq k\leq N\). Concatenating the
walk with its antipodal image gives a simple lifted cycle of length
\(2k\). Its contact arcs form a simple closed curve \(\Gamma\):
arcs meet only at their common endpoints. Parametrize each complete
arc by its normalized chord on a unit interval and glue the interval
ends in cyclic order. This gives an embedding
\(\Phi:\R/(2k\mathbb Z)\to S^2\) with
\(\Phi(t+k)=-\Phi(t)\). In particular the antipode preserves the
traversal order of this curve. The projected curve is parametrized
by the circle of period \(k\). The full marked parametrizations
and the shortest-walk argument are in \filepath{LinePackings/Geometry/Topology/CyclicSelection.lean}
and \filepath{LinePackings/Geometry/Spherical/AntipodalCycleEmbeddings.lean}.

\paragraph{Drawing all contact arcs as segments.}
For the separation and subsequent cuts we can use a single
Schlegel diagram. Use the hull \(H\) from
Section~\ref{sec:hullfaces} and its height-one facet supports \(a_F\).
Choose one facet \(F_0\), with support \(f=a_{F_0}\), and let \(u\)
be the average of all its generators. We have \(f(u)=1\) and
\(a_F(u)<1\) for every other facet \(F\), since each of them misses
at least one of those generators. With
\[
 M=\max_{F\ne F_0}a_F(u),\qquad v=(1+(1-M)/2)u,
\]
the point \(v\) lies beyond \(F_0\) and strictly inside all the other
supporting halfspaces. Central projection from \(v\) maps the
closed patch \(B=\partial H\setminus\operatorname{relint}(F_0)\)
homeomorphically onto \(F_0\). Its formula is
\[
 x\longmapsto v+\frac{f(v)-1}{f(v)-f(x)}(x-v).
\]
For \(y\in F_0\) the ray \(v+t(y-v)\) exits the hull at
\[
 t=\left(\max_{F\ne F_0}\frac{a_F(y-v)}{1-a_F(v)}\right)^{-1}.
\]
The maximum is positive by the opposite facet and at most one by
the halfspace inequalities at \(y\). These formulas give continuous
inverses on the entire closed patches, also on their common boundary.
Projection sends a whole chord in \(B\) to a whole straight segment:
its convex weights are multiplied by the positive endpoint
denominators and renormalized. Every contact chord is in \(B\),
since it belongs to two facets.

Identify the plane of \(F_0\) with the complex plane. To extend
the coordinates over the omitted cap, normalize the convex polygon
\(F_0\) to the unit disk by a plane homeomorphism. Invert in the unit
circle, interchanging zero and infinity, then undo the plane
homeomorphism. This identifies the cap with the closed exterior of
the planar polygon in the one-point compactification and fixes its
whole boundary. The two compact patch maps agree precisely there
and glue to a homeomorphism of \(\partial H\) onto the compactified
plane. Composing with inverse radial projection gives one
sphere-to-plane chart \(T\) under which the original marked curve
and every contact arc have their whole straight segment images.
We keep the original edge parameters even when their planar speed
is nonuniform. See \filepath{LinePackings/Geometry/Contact/ContactSchlegelRealization.lean},
\filepath{LinePackings/Geometry/Contact/ContactCapExtension.lean}, and
\filepath{LinePackings/Geometry/ContainedStraightCyclicSelection.lean}.

\paragraph{The two marked disks.}
Here is a finite polygon separation argument that also keeps the
marks needed in the recursion. Choose a planar direction in which
all vertex heights are distinct. Off the polygon, count horizontal
ray crossings modulo two, counting each edge at its lower endpoint
and omitting its upper endpoint. The incident edges account for
the change at each vertex height, so the count is locally constant
off the curve. It is even outside a large rectangle. The odd and
even regions have the whole marked curve as frontier. At an open
edge they occupy opposite sides. At a vertex a small affine chart
exhibits two connected local sides, also at a reflex corner or a
straight mark. For a component of one parity region, the portion
of the curve in its closure is nonempty and both open and closed
in the curve, by this local description. Connectedness of the
curve then makes each parity region connected. Thus there is one
bounded component and one unbounded component.

For the bounded disk, choose a corner minimizing a generic linear
functional. In its corner triangle \(abc\), take the diagonal
\(ac\) if there is no other vertex in the closed triangle. Otherwise
join \(b\) to the other vertex nearest it in height measured from
\(ac\), allowing vertices on \(ac\). An edge crossing the open
chosen segment would cross one of the two incident sides or have
an endpoint in the triangle at smaller distance in height from
\(b\). Thus the open diagonal avoids the whole boundary. The
corner sector on this side is in the bounded component, by the
supporting line at \(b\), so the diagonal lies there. Splitting
the boundary into its two old intervals and the opposite copies
of the diagonal gives two smaller simple polygons. Their bounded
regions lie in the old bounded region, have disjoint interiors,
and occupy opposite local sides of the open diagonal. Their
closed union therefore fills the old closed bounded region and
their closures intersect in precisely the diagonal.

Induct from triangles. A homeomorphism of the unit circle extends
to the closed disk by \(ru\mapsto r\,h(u)\). This lets a triangular
disk chart match every prescribed boundary parameter. In the
induction step use the two halves of a diamond as reference
triangles, with matching parameters on the shared segment. The
two smaller disk charts glue there, and the radial extension
adjusts the parent boundary to its original cyclic parameter.
All old edge intervals, including straight marks and the closing
seam, are retained. The bounded side lies in the Schlegel polygon,
since a point outside that convex polygon can be separated from
it by a whole unbounded halfplane. These constructions are in
\filepath{LinePackings/Geometry/ConnectedPolygonRegions.lean},
\filepath{LinePackings/Geometry/Topology/FilledPolygonSplits.lean},
and \filepath{LinePackings/Geometry/Topology/PolygonBoundedDiskCharts.lean}.

Antipodes permute the two complementary components of \(\Gamma\).
If the bounded-side disk transported back to the sphere were
preserved, its closure would have a fixed point by the fixed-point
theorem for the closed disk. The elementary proof of that theorem
sends \(x\) along the ray from its distinct image to \(x\) and on
to the circle, giving a retraction if the map has no fixed points.
The boundary loop of winding number one cannot contract in the
circle. Thus the antipode exchanges the two sides. Composing the
first disk chart with the antipode and shifting its boundary
parameter by \(k\) gives the other disk chart, with the same
original boundary values. This yields exactly one lift of each
nonboundary projective vertex in the chosen open disk, including
any isolated marks. Each face lies on one side, and exactly one
face from each antipodal pair is in the chosen disk.
See \filepath{LinePackings/Geometry/Topology/DiskFixedPoint.lean} and
\filepath{LinePackings/Geometry/ExchangedCyclicSelection.lean}.

\paragraph{Cutting off a face.}
A simple polygonal arc with distinct boundary marks as endpoints
and all other points inside a marked polygonal disk cuts it in
two. Form the two closed boundaries from the old intervals and the
arc in opposite directions. Apply the bounded-polygon argument
to each. The old exterior is outside both children. Neither child
can surround the other, since each retains an open interval of the
old boundary. The interiors are disjoint and meet the two local
sides of the interior of the arc. Their closures fill the parent
and intersect exactly in the whole arc. This gives marked disks
with every old and new parameter in the same chart \(T\).
The argument applies to any proper arc made of contact edges,
including a single edge. See \filepath{LinePackings/Geometry/Topology/FilledArcSplits.lean} and
\filepath{LinePackings/Geometry/Spherical/SphericalArcCuts.lean}.

In the current disk expose the inside face at its rooted boundary
edge. The edge-point incidence theorem supplies that face, whose
connected interior lies wholly in the disk. Read its full boundary
starting in the same direction as the rooted edge. The visits to
the old boundary are exactly its vertices on that boundary. Between
consecutive visits the path is either one old edge or a proper arc:
an interior edge point on the old boundary would identify the
entire edge as old. The proper arc cuts off the interval of the
old boundary that avoids the rooted edge. The inside face stays on
the side containing the rooted edge, so no intermediate old mark
of the cut-off interval belongs to that face. The same conclusion
holds when a visit is traversed in reverse. It forces the old
visits to be increasing in boundary order: the first two visits
are the root and its successor, and the first reversal would put
a visit strictly between the endpoints of another visit interval.
Simplicity precludes a repeated visit. Append the closing pair of
indices representing the return to the root.

Write the parent and face vertices as \(b_0,\ldots,b_n=b_0\)
and \(v_0,\ldots,v_m=v_0\), starting with the common edge. Drop
the visit \((0,0)\). For consecutive visits \((r,j),(s,l)\) in
face and parent positions, the gap has the boundary word
\[
 (b_j,\ldots,b_l,\ v_{s-1},\ldots,v_{r+1}).
\]
An old single edge gives a length-two word and no gap. To see
that the gaps are disjoint and exhaustive, after visit \((r,j)\)
keep the disk with rooted dart word consisting of the first \(r\)
face darts and the parent darts from \(j\) to \(n-1\). The next cut
preserves this form and discards precisely the displayed gap.
At \((m,n)\) the retained disk is the exposed face, since it has
the same frontier and contains that face. The same construction
therefore proves both the order and the exact gap inventory.
See \filepath{LinePackings/Geometry/Contact/ContactFaceOrderedVisits.lean},
\filepath{LinePackings/Geometry/Peeling/OrderedGapPeeling.lean},
and \filepath{LinePackings/Geometry/Contact/ContactPeelingTraversals.lean}.

\subsection{Parameters and one additional necessary filter}

The common enumerated class consists of simple signed maps with a
connected spherical cover, simple disk faces, degree at least three,
and the following parameters. The five-line row records the analogous
bounds for the separate signed-graph argument of Section~\ref{sec:five}.
\begin{equation}\label{eq:censusparameters}
\begin{array}{c|cccc}
N&\text{\shortstack{Maximum\\order}}&\text{\shortstack{Maximum\\degree}}&
 \text{\shortstack{Maximum\\face size}}&
 \text{\shortstack{Minimum negative\\cycle length}}\\ \hline
5&5&4&5&3\\
8,9,10,11&N&5&8&4\\
12&12&5&8&5
\end{array}
\end{equation}
For \(N\geq8\), also impose \eqref{eq:cornerweight}.
For \(N=5\) do not impose that inequality, whose coherence
hypothesis is unavailable.

For eleven lines we can further require: if two vertices have common
neighbors giving length-two paths of both signs, they have exactly
two common neighbors. To prove it, suppose there are three.
Two paths have the same sign; orient the endpoints so their scalar
product is \(A\) and these paths are positive. If \(B\) is the
scalar product of their corresponding common neighbors, the
two-circle identity gives
\[
 (1+A)(1+B)=4c^2,\qquad A\geq\frac{4c^2}{1+c}-1.
\]
The opposite-signed path gives \(A\leq1-2c^2\).
Together these imply \(c^3+3c^2-c-1\leq0\), impossible for
\(c>69/100\): the polynomial is positive at \(69/100\) and its
derivative is positive thereafter. The identity used here follows
by solving the two contact plane equations, as in
\eqref{eq:circleintersection} below. This forbidden pattern is
monotone under adding edges, so it is also a valid intermediate
pruning rule. It automatically holds when the negative girth is
at least five.

\subsection{The exhaustive recursion}\label{sec:recursion}

Tutte counted rooted planar maps~\cite{T63}, and Bender, Canfield,
and Robinson counted rooted maps on the projective plane by number
of edges~\cite{BCR88}. In our recursion, cutting along a shortest
negative cycle exposes a disk. A distinguished boundary edge then
determines which face to expose next.

For each permissible \(k\leq N\), initialize the boundary disk
\((0,1,\ldots,2k-1)\) and allow at most \(N-k\) interior vertices.
A state consists of the processed faces and an ordered list of
unfilled disks with simple boundary walks, together with the exposed
disk edges, their projective signed codes, and the fresh-name counter.
In its first disk
\(B=(b_0,\ldots,b_{L-1})\), expose the face at edge \(b_0b_1\).
Its remaining path goes from \(b_1\) back to \(b_0\).
Its old boundary visits increase from \(1\) to \(L\), where index \(L\)
denotes \(b_0\). The waiting open disks are the components of the
initial open disk after removing the closures of the processed faces.
The processed closures together with the waiting closures cover the
whole closed cut disk. The gap construction proves these invariants
after each step.

An exposed vertex in a waiting closure must be on its boundary,
since it is on the original cut or on a processed face. The same
test applies to the vertex's projective label. The opposite of a cut
vertex is another cut vertex, and the opposite of an interior vertex
is outside the whole closed cut disk. So a vertex of the new face
that is absent from the current boundary has a fresh projective
label. One can construct all the names at once by listing the first
half of the initial boundary and then the successive face words,
keeping the first occurrence of each projective label. Complete the
signed permutation on unused labels at the end. The fresh-name
counter before each insertion is exactly the length of this prefix
of projective names plus \(k\).

Try every such path of a permitted face length. At each step either
close at \(b_0\), visit any later unused boundary position, or insert
the next unused interior vertex. Name fresh vertices in order of
first appearance, losing only irrelevant labels.
If consecutive old positions are \(i<j\) with fresh vertices \(P\)
between them, the remaining gap is the disk
\[
 (b_i,b_{i+1},\ldots,b_j,\operatorname{reverse}P).
\]
A consecutive boundary edge with no fresh vertex leaves no gap.
The arc-cut lemma proves that all other gaps are precisely the
remaining disks. Process them in boundary order, followed by the
other waiting disks.

Boundary position \(i<k\) has projective name \(i\) and sheet \(0\);
position \(k\leq i<2k\) has name \(i-k\) and sheet \(1\).
A new interior name \(i\geq2k\) has projective name \(i-k\)
and sheet \(0\). Edge transition bits are the xor of endpoint
sheets. The two boundary copies of each cut-cycle edge are
initialized as one projective edge.
The face recursion uses the following necessary conditions.
\begin{enumerate}
\item Reject a loop or a new repeated projective endpoint pair.
An existing disk edge can be reused only on the current unfilled boundary.
\item Reject a degree above the maximum in \eqref{eq:censusparameters}.
\item Before adding an edge \(uv\) of sign \((-1)^s\), reject an
old path from \((u,0)\) to \((v,1-s)\) of length at most \(k-2\).
It would create a negative cycle shorter than \(k\).
Conversely every newly created shorter negative cycle contains the
new edge exactly once, and is found by this test.
\item Reject a face repeating a projective vertex or exceeding the
maximum face size.
\item If \(C_v\) corners have already been processed at \(v\), reject
\(C_v\) above the degree bound. When the weight filter is active,
also reject \(W_v+5(5-C_v)\leq10\), where processed triangular,
quadrilateral, and larger corners have weights \(2,4,5\).
\item If a vertex is absent from all remaining boundaries, its incident
faces are complete. Require its final degree to be at least three, its corner count to
equal its degree, and, when active, its final weight to exceed ten.
\item For eleven lines, reject the common-neighbor obstruction above.
\end{enumerate}
Fresh names enforce the maximum order. All degrees, corner counts,
and forbidden-pattern counts used in pruning are monotone in the
required direction.

The geometry justifies the guards on a partial face as well as on a
completed one. An old edge of the current face in the disk must be
on the current boundary, by the whole-arc incidence and waiting-region
identities. Two disk edges with the same projective endpoints are
equal or antipodal, since the packing fixes their sign. Both
antipodal copies can be in the closed disk only on the original cut,
where both were already initialized. The stored degree counts distinct
actual neighbors, so a genuinely new edge leaves room under the degree
bound. The short-path test uses only actual stored contacts, and
appending the new edge would shorten the original antipodal walk.

Each processed projective corner corresponds to an outgoing dart
at one fixed lift, using the antipodal face if necessary. Two
different processed faces cannot give the same dart. At a used vertex
with complete incidence every incident face pair has been processed, since a remaining
incident face would put that vertex on a waiting boundary. Thus both
the stored degree and the corner count equal the actual degree there.
The same argument gives its final weight, which exceeds ten when
\eqref{eq:cornerweight} applies. The weight bound for an unfinished
vertex follows by allowing weight five for each remaining corner.
These facts justify the closure test without assigning positive
degree to an unused isolated line. The geometric trace and its
acceptance by the list recursion are proved in
\filepath{LinePackings/Geometry/Contact/ContactPeelingTraversals.lean},
\filepath{LinePackings/Geometry/FirstAppearanceVertexNames.lean},
\filepath{LinePackings/Geometry/Contact/ContactPeelingEdgeInsertions.lean}, and
\filepath{LinePackings/Geometry/Peeling/BoundedContactPeelingSearch.lean}.

\begin{theorem}[Census completeness]\label{thm:census}
The recursion just specified, for all permitted \(k\), enumerates
every map in the stated class, up to signed map isomorphism.
It terminates without a state or time limit.
\end{theorem}
\begin{proof}
Cut any target map along a shortest negative cycle and assign
first-appearance names to its interior vertices. Its next exposed
face is among the paths tried. None of the necessary pruning rules
rejects that target completion. The arc-cut rule gives exactly its
remaining disks. Induction on the unprocessed faces reaches its
completed disk and recovers the target by gluing.

Each recursive visit adds at least three corners, while there are
at most \(N\) projective vertices and at most five corners at each.
Path lengths and available vertex names are bounded. Thus the
recursion is finite. A budget-limited implementation is not an
exhaustive run and is never used to assert this theorem's finite output.
\end{proof}

To glue a disk, add each oriented face and its antipodal copy in
reverse order. Its corners determine the cyclic links of the lifted
vertices. Check reciprocal edges, one cyclic link at each vertex,
the faces and Euler characteristic of the sphere, and all stated
filters. These are assertions that abort on failure, not silent
extra pruning criteria.

Deduplicate only at completed maps. Try every rooted directed edge
of the connected cover in both sphere orientations. Start a queue
with its initial vertex, starting that cyclic neighbor list at the
terminal vertex of the root edge. Whenever a projective vertex is
first encountered, assign it the next label, choose the encountered
lift as representative, append it to the queue, and start its later
neighbor list at its parent. Process the queue in insertion order;
record a negative sign exactly when a neighbor is the opposite of
its chosen representative. Record the complete signed rotations.
The smallest such encoding
is canonical. Each encoding is an explicit signed relabelling, so
equal encodings imply isomorphism. Conversely every isomorphism
maps a tried root and orientation to one tried on the other map;
the traversals then agree. No unproved isomorphism pruning occurs
inside the recursion.

\subsection{Checking the census in Lean}\label{sec:checkedcensus}

For the Kepler conjecture, Nipkow, Bauer, and Schultz verified the
enumeration of tame plane graphs~\cite{NBS06}, and Nipkow verified
an efficient enumeration up to isomorphism~\cite{N11}. In the present
census an isomorphism must also preserve the antipodal lift.

There are three interfaces to the finite proof. The geometric
construction supplies a path through the list recursion to a terminal
state containing the actual signed edges and ordered face words.
The numerical census supplies a checked match for every eligible
terminal state. Finally the match transports the edge, face and
corner data back to the packing for the case proof.

In the first interface, the edge lists record the initial boundary
and the sides of the processed faces, keeping the first occurrence
of each raw edge and of each signed projective edge. At termination
the processed faces give one representative of every antipodal
face pair. Therefore every contact occurs in the signed list, and
every stored contact has the correct sign. The used projective
labels are exactly the contact core. To obtain the rotation,
join the predecessor and successor around each corner. For the
directed version use both lifted copies of every word, reversing
the antipodal copy. Each waiting edge either inherits its
direction from the original boundary or runs opposite the
processed edge it borders. This invariant follows from the
forward old interval and reversed face interval in the gap
word. No two waiting disks can share such an edge, since its
processed or exterior side would give a third incident face.
Consuming an old edge in its inherited direction therefore gives
at most one predecessor assignment for each directed key.
Terminal face coverage gives all the assignments.
The original boundary, whose antipode preserves its cyclic
direction, is paired with the opposite direction in the second
disk. The two copies therefore give the complete rotations of
the same packing. See \filepath{LinePackings/Geometry/Contact/ContactTerminalLinks.lean} and
\filepath{LinePackings/Geometry/Peeling/BoundedContactPeelingDirections.lean}.

The packed search uses the same signed adjacency and face
recursion, storing positive and negative neighbor masks separately.
One integer row per vertex carries degree, number of completed
corners, and weight. Boundary words store a base-\(32\) label
sequence and a second sequence of single-bit position masks.
The path-state transitions read one additional vertex or close
the current face. The simulation keeps the original path, the
last old-boundary position, the fresh-name counter, the gap list,
and the partial signed edge inventory. The final corner weight
of the actual disk bounds each prefix, and equality of the
corner and degree counts identifies completed vertices in the
packed guard. The two terminal encodings have the same order, signed
edges and ordered faces. The bridge theorem
\code{bounded_leaf_matched_by_census} returns this correspondence
together with the in-range catalogue index and its signed match.
The list simulation and the finite kernel are in
\filepath{LinePackings/Census/PackedDiskBridge/WholeFaces.lean} and
\filepath{LinePackings/Census/PackedDisk/Kernel.lean}.

For each terminal, a proposed table index, signed label map and
one orientation are enough to check the match. The map must be
a bijection on projective core labels and send paired cut
vertices to opposite lifts. The checker uses all face corners
and both antipodal copies. It verifies the successor at each
directed key, checks that the corner keys are distinct, and
compares their mask with the full table dart mask. Thus a
missing contact or a wrong face cannot pass by matching only
the supplied edges. The geometric adapters check, in particular,
that each face follows a genuine sequence of darts and closes
at its initial dart with distinct projective vertices. Across
joined face words the direction convention must be common.
These checks are in \filepath{LinePackings/Census/PackedDisk/Leaf.lean},
\filepath{LinePackings/Census/PackedDisk/Statement.lean}, and
\filepath{LinePackings/Certificates/Geometry/RotationMatch.lean}.

The finite checker regenerates the children at each address.
One certificate may cover a group of children of a checked size
using a mask. A successful group proves coverage of every child
it selects, and the complementary children must be checked by
other groups or by recursion. Each leaf consumes a checked
match, and exhausted depth at a nonterminal cannot return
success. Induction on the checker and the partition of the
children proves the universal statement about reachable
terminals. The soundness theorem in \filepath{LinePackings/Census/PackedDisk/Sound.lean}
turns the finite checks into a match for every reachable terminal.

The eight-line proof uses the packed match on all \(86\)
indices. The nine-line proof uses the list-census
implementation in \filepath{LinePackings/Census/NineFullCensus/Coverage.lean}.
Its cycle-four
branch uses the seven-sided perimeter bound. Once all vertex
names have been introduced, the remaining mass of a polygon
of length \(l\) is \(l-2\). Cutting off an old-vertex \(m\)-gon
consumes \(m-2\) of this mass, by the gap-word length formula.
A vertex can gain at most \(2(m-2)\) from that corner. Thus twice
the sum of the masses of the waiting polygons containing either
lift of a projective vertex bounds its future weight. When the
current weight plus that bound is at most ten, the whole branch
is excluded. The applicable cycle-five terminal histories
match a single row, which is excluded by a grounded stress.
Longer cycles have no eligible terminals. See
\filepath{LinePackings/DimensionThree/Eight/CatalogueCoverage.lean},
\filepath{LinePackings/DimensionThree/Nine/ShortestCycle.lean},
and \filepath{LinePackings/DimensionThree/Nine/Completeness.lean}.

For ten, eleven, and twelve lines, \filepath{LinePackings/Geometry/Peeling/LargePeelingSelection.lean}
supplies actual disks with at most eight sides per face. The packed
censuses cover \(4\leq k\leq N\) for \(N=10,11\) and \(5\leq k\leq 12\)
for \(N=12\), where \(k\) is the length of the selected antipodal walk.
For eleven lines the bridge checks the mixed-sign common-neighbor filter
when adding an edge. For twelve lines the bound \(c>181/250\) gives
\(c^2>1/2\) and hence the five-edge cutoff. The resulting catalogue sizes
are \(13473\), \(37289\), and \(30861\), respectively.
The coverage theorems are in \filepath{LinePackings/Census/PackedDisk/Order10.lean},
\filepath{LinePackings/Census/PackedDisk/Order11.lean}, and
\filepath{LinePackings/Census/PackedDisk/Order12.lean}.

\section{Area and angle certificates}
\label{sec:angles}

\subsection{Isolated lines and cap area}

An isolated point \(x\) in a convex contact face of a packing with
\(c>1/2\) requires at least six sides. For consecutive boundary
vertices \(u,v\), put \(a=\ip xu\), \(b=\ip xv\), and
\(t=c/(1+c)\). If their directions from \(x\) made an angle
\(\theta\) with \(\cos\theta\leq t\), then
\[
 c=ab+\sqrt{1-a^2}\sqrt{1-b^2}\cos\theta
 \leq t+(1-t)\frac{a^2+b^2}{2}
 <t+(1-t)c^2=c,
\]
using \(\abs a,\abs b<c\).
Thus every such \(\theta<\alpha\). They sum to \(2\pi\), and
\(\alpha<2\pi/5\), proving the assertion.

Let a \(k\)-face have angle sum \(S\pi\) and contain \(r\) isolated
points. Set \(C=\cos(\delta/2)\).
The caps of radius \(\delta/2\) about packing points have disjoint
interiors. The isolated points contribute whole caps inside the
face, and a boundary vertex contributes a cap sector with its face
angle. To justify containment, if \(x\) is at distance at least
\(\delta\) from both endpoints of a contact edge, every point of
that edge has scalar product with \(x\) at most \(c/C<C\).
Indeed normalize a nonnegative linear combination of the endpoints;
its norm is at least \(C\) times the sum of its coefficients.
So the distance to that edge is greater than \(\delta/2\).
Apply this to all nonincident edges and all isolated points.
Comparing cap-sector areas with the polygon area gives
\begin{equation}\label{eq:caparea}
 \pi(S-k+2)\geq\pi(S+2r)(1-C),\qquad
 S\geq\frac{k-2}{C}+2r\left(\frac1C-1\right).
\end{equation}
Allowing the \(r\)'s to be nonnegative real numbers, with total
\(N-n\) over the projective faces, is a necessary relaxation of
the integer placement problem.

\subsection{The regular-polygon area bound}\label{sec:polygonarea}

The spherical polygon isoperimetric theorem, used by Maehara in the
thirteen-spheres problem~\cite{M01}, says that the regular \(k\)-gon
maximizes area at fixed perimeter. On \(S^2\) the angle sum exceeds
the area by \((k-2)\pi\), giving the following bound.

\begin{lemma}\label{lem:polygonarea}
A convex hemispherical equilateral spherical \(k\)-gon of side
\(\delta\), with \(k\delta<2\pi\), has angle sum at most
\[
 k\gamma_k,\qquad
 \gamma_k=2\arcsin\frac{\cos(\pi/k)}{\cos(\delta/2)}.
\]
\end{lemma}
\begin{proof}
We give the maximization argument, including its degeneracies.
For a spherical triangle with two fixed sides \(r,s\) and third
side \(e\), put \(A=\cos r\), \(B=\cos s\), \(z=\cos e\), and
\[
 D=1+2ABz-A^2-B^2-z^2,\qquad H=1+A+B+z.
\]
The area is \(E=2\operatorname{atan2}(\sqrt D,H)\), as follows
from the spherical cosine and half-angle formulas.
The identities
\[
 H^2+D=2(1+A)(1+B)(1+z),\quad
 (AB-z)H-D=(1+A)(1+B)(A+B-z-1)
\]
give
\begin{equation}\label{eq:trianglevariation}
 \frac{dE}{de}
    =\tan(e/2)\frac{1+z-A-B}{\sqrt D}.
\end{equation}
If \(u,v\) are the endpoints of side \(e\), let
\(m=(u+v)/\norm{u+v}\) and let \(n\) point normally towards the
third vertex. The circumcenter chosen with positive common scalar
product is \(O=\eta m+\xi n\), \(\eta>0\), with
\[
 \frac{\xi}{\eta}
   =\sin(e/2)\frac{1+z-A-B}{\sqrt D}.
\]
For a convex quadrilateral split along a diagonal, the two
triangle normals are opposite. Stationarity of its area with
four boundary sides fixed therefore equates their circumcenters.
Every stationary such quadrilateral is cyclic.

A maximizing sequence of equilateral convex \(k\)-gons has a
convergent vertex subsequence. Its limiting perimeter is
\(k\delta<2\pi\). Taking a limit of hemisphere centers puts it
in a closed hemisphere; antipodal points, necessarily on its
boundary, would give two boundary paths each of length at least
\(\pi\). Thus a nondegenerate limit has no antipodal pair.
A compact geodesically convex set without antipodal points is
in an open hemisphere: its Euclidean convex hull avoids zero
(a minimal positive dependence would generate an antipode by
positive combinations), and its minimum-norm point separates it.
Area is continuous, by triangulation and the displayed triangle
formula. A one-dimensional limit has zero area and cannot maximize
against the regular polygon.

Nor can a maximum have a flat corner. Temporarily collapse straight
boundary chains; there are at least three genuine corners.
Choose a chain from a genuine corner \(a\) to \(c\), containing
a flat vertex \(b\), and let \(d\) be the next genuine corner.
Keep \(a,d\) fixed and shorten \(ac=ab+bc\) by \(\epsilon>0\),
preserving \(ab,bc,cd\). The nondegenerate triangle \(acd\)
changes area by \(O(\epsilon)\). Place \(b\) on the other side of
\(ac\); the new triangle \(abc\) gains \(K\sqrt\epsilon+O(\epsilon)\)
with \(K>0\). Explicitly at \(e=r+s-\epsilon\),
\begin{gather*}
 D(0)=0,\qquad D'(0)=2\sin r\sin s\sin(r+s)>0,\\
 H(0)=4\cos(r/2)\cos(s/2)\cos((r+s)/2)>0.
\end{gather*}
The gain dominates the loss. Convexity persists at the genuine
corners, and reinserting the original side-\(\delta\) subdivisions
preserves all side lengths, a contradiction.

At a strictly convex maximum, vary any four consecutive vertices
while preserving their three boundary sides and the chord joining
the first and last. Their quadrilateral is stationary and hence
cyclic. Overlapping quadruples share three noncollinear vertices,
so the whole polygon is cyclic. Equal chords on its circle give
angular gaps \(\theta\) or \(2\pi-\theta\). A large gap together
with the other \(k-1\) equal-chord gaps would exceed \(2\pi\);
thus all gaps equal \(2\pi/k\). The maximum is regular.
Its isosceles center triangles give the stated angle formula.
For \(k=3\) regularity is immediate.
\end{proof}

\subsection{A single linear relaxation}

Musin and Tarasov used linear relaxations of the face-angle constraints
to eliminate spherical contact graphs~\cite{MT12,MT15b}. Mixon and
Parshall used the same strategy for eight lines~\cite{MP22}.
Here the relaxation also includes area constraints for faces
containing isolated points.

Measure angles in units of \(\pi\). Use one triangle angle
\(\alpha/\pi\), two alternating variables per quadrilateral,
and one per corner of every larger face. Impose:
vertex sums equal two; the triangle bounds; all inequalities in
\eqref{eq:rhombus}; larger corner angles in \((\alpha,\pi)\);
positive face area; \eqref{eq:caparea}; and
Lemma~\ref{lem:polygonarea}.
Counts for missing isolated points are zero on faces of fewer
than six sides and sum to \(N-n\) on the others.
For five lines the separate Gram argument below makes this
relaxation unnecessary.

To linearize the regular-polygon upper bounds, put
\(A_k=4\cos^2(\pi/k)\). In terms of \(\alpha\),
\[
 \gamma_k(\alpha)=\arccos(1-A_k+A_k\cos\alpha),\qquad
 \gamma_k''(\alpha)
 =\frac{A_k^2(A_k-1)(1-\cos\alpha)^2}{\sin^3\gamma_k}>0.
\]
The chord through certified upper endpoint values therefore
lies above the graph. If its domain ends before the proposed
right endpoint, take an endpoint inside the domain with upper
value \(\pi\); the increasing line exceeds \(\pi\) thereafter
and still bounds every convex face angle.
All needed endpoints and bounds for \(1/C\) in \eqref{eq:caparea}
are rational, verified by alternating Taylor bounds for cosine.
A rational enclosure for \(\pi\) follows from
\(\pi=16\arctan(1/5)-4\arctan(1/239)\): the tangent formulas give
tangent one for the quarter-angle, and its range fixes the branch.
The alternating arctangent series supplies the enclosure.

A certificate is a nonnegative rational linear combination of
these rows for which all variable coefficients cancel and the
constant is negative. A zero constant also gives a contradiction
if a positively weighted row was strict. Equalities can be added
with either sign. This is a direct arithmetic proof of
inconsistency, requiring no optimization theorem or trusted
linear-programming solver.

\paragraph{Explicit constants and certificate generation.}
Here are all endpoint constants used by the angle calculations.
Write \(a=\alpha/\pi\), and choose \(L<a<U\) and
\(1<\kappa<1/C\). The entries headed \(L,U\) in this table
are integers in units of \(10^{-6}\); \(\kappa\) is unscaled.
The row \(11_4\) is used when a negative four-cycle is present.
The row \(12_s\) uses a tighter upper angle bound on the same
twelve-line coherence interval.
\[
\begin{array}{c|rr|c}
 N&L&U&\kappa\\ \hline
 8&371419&376974&1101769/1000000\\
 9&368673&373683&6841/6250\\
 10&366599&371112&10891/10000\\
 11&363180&366128&270019/250000\\
 11_4&364056&366128&135299/125000\\
 12&359649&364057&500/467\\
 12_s&359649&362047&500/467
\end{array}
\]
For each \(k\), the next table gives \((y_L,y_R)\), again in
units of \(10^{-6}\). Put
\[
 \ell_k(a)=y_L+\frac{y_R-y_L}{E-L}(a-L).
\]
Use \(E=U\) except for the eight-line heptagon, which uses \(E=0.374531\),
and the octagons in rows \(11\) and \(12\), which use \(E=0.364056\).
Then \(\gamma_k(\pi a)/\pi<\ell_k(a)\) throughout the required
domain. A dash means that perimeter already excludes that face size.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|ccccc}
\(N\)&\(k=4\)&\(k=5\)&\(k=6\)&\(k=7\)&\(k=8\)\\ \hline
8&(568616,579153)&(700483,717428)&(806497,835341)&(922818,1000000)&--\\
9&(563465,572891)&(692392,707291)&(793629,817735)&(893976,959745)&--\\
10&(559599,568039)&(686394,699570)&(784380,805019)&(876511,919089)&--\\
11&(553268,558723)&(676704,685045)&(769873,782329)&(852045,872870)&(958340,1000000)\\
\(11_4\)&(554885,558723)&(679164,685045)&(773510,782329)&(857925,872870)&--\\
12&(546784,554886)&(666931,679166)&(755707,773513)&(830315,857931)&(906433,1000000)\\
\(12_s\)&(546784,551181)&(666931,673542)&(755707,765244)&(830315,844755)&(906433,936889)
\end{tabular}
\end{center}
The checks are short rational inequalities. For a coherence interval
\([l,u]\), verify
\[
 \cos(\pi L)>\frac{u}{1+u},\quad
 \cos(\pi U)<\frac{l}{1+l},\quad
 \kappa^2(1+u)<2.
\]
At \(x=L,E\), verify
\[
 \cos(\pi y_x)<1-4\cos^2(\pi/k)(1-\cos(\pi x)).
\]
For \(y_x=1\), this says that \(x\) lies strictly inside the
domain; the continuation beyond \(E\) was justified above.
Use the lower bounds \eqref{eq:lowerbounds} and the printed upper
root endpoints; for \(11_4\), replace the upper endpoint by
\(707107/10^6>1/\sqrt2\). For twelve lines an upper enclosure
\((7+4\cdot1.414213562374)/17\) suffices.
Machin's formula with the first \(26\) arctangent terms, and
the first \(24\) cosine terms, followed by their alternating
remainders, verify all these comparisons.

To generate the linear system, give a triangle the repeated corner
variable \(a\), a quadrilateral the cyclic list \((p,q,p,q)\),
and a larger face independent corner variables. Add the corner,
rhombus, vertex-sum, cap-area, and polygon inequalities specified
above, replacing \(1/C\) by \(\kappa\). For a \(k\)-face with
\(k\geq4\) and corner sum \(S\), the two area rows are explicitly
\[
 -S+2(\kappa-1)r\leq-\kappa(k-2),\qquad
 S-k\ell_k(a)\leq0.
\]
For triangles use the first row only, with \(S=3a\) and \(r=0\).
Set \(r=0\) when \(k<6\); otherwise introduce \(r\geq0\),
and impose \(\sum r=N-n\). These allocation constraints are weak.
The basic corner and rhombus bounds are strict for a full contact
map; the rounded endpoint bounds above have strict slack too.
For eight through eleven lines the added area and endpoint rows can be
weakened. Lean's local checker uses the triangle and quadrilateral cap
rows and the quadrilateral secants. The larger-face secants give the
numerical bounds for the full relaxation above.

One practical way to find a certificate is to maximize a common
slack \(\epsilon\) in \(A_jx+e_j\epsilon\leq b_j\), where
\(e_j=1\) for strict rows and zero otherwise. A numerical dual
solution merely suggests a support. On that support solve
\(A^T\lambda=0\), \(e^T\lambda=1\) over \(\Q\), and check
\(\lambda\geq0\), \(b^T\lambda\leq0\) exactly.
Thus the linear solver is replaceable, and none of its output is
trusted. A solver-free alternative is to enumerate supports and
solve either
\[
 A^T\lambda=0,\ b^T\lambda=-1,
 \qquad\text{or}\qquad
 A^T\lambda=0,\ b^T\lambda=0,\ e^T\lambda=1,
\]
with \(\lambda\geq0\). Supports of size at most the number of
equations suffice: a dependence among supported columns permits
motion until a coefficient first vanishes, preserving the target.
Repeated elimination gives an independent support. This describes
both certificate generation and exact verification without an
external optimization theorem.
The proofs in \filepath{LinePackings/Certificates/Angles/Bounds.lean}
check the parameter domains, cap bounds, and all thirty-one secants
by exact rational inequalities.

For a worked exclusion, consider the eight-line map
\[
 \texttt{8 bcd,ade,aefg,aFGb,bhfc,cehD,cDH,eGf}.
\]
It has a triangular face \((0,1,3)\), a quadrilateral
\((0,1,4,2)\), and larger faces at the remaining sectors of
vertices \(0,1\). Let \(p,q\) be the quadrilateral angles at
these vertices, in units of \(\pi\), and \(u,v<1\) the larger
face angles there. The vertex equations give
\(a+p+u=a+q+v=2\), and hence
\[
 p+q>2-2a\geq2-2(0.376974)=1.246052.
\]
The quadrilateral secant, increasing in \(a\), instead gives
\(p+q\leq2\ell_4(a)\leq2(0.579153)=1.158306\).
This is exactly the kind of rational weighted contradiction stored
by the general angle calculation; its certificate contains no
geometric assertion beyond the specified rows.

\subsection{Local angle certificates in Lean}

Many of the linear contradictions use only a few complete vertex stars
and positive contact quadrilaterals. The Lean checker stores those rows
and a sparse list of rational multipliers. The realization proof
identifies the stars and face words in the matched disk, so the variables
are actual angles. It supplies the full vertex-angle sums and the
necessary bounds for the indicated face corners.
For eight lines the local certificate can use the strict
quadrilateral inequality
\begin{equation}\label{eq:eightquadstrictrow}
  2p+2q+4a<4.
\end{equation}
with the full vertex sums and the triangle rows.
Multipliers \(1\) and \(2\) give zero weighted column sums and
zero right side. The strict row then gives the contradiction.
The catalogue incidences for these exclusions are checked in
\filepath{LinePackings/DimensionThree/Eight/CatalogueAngleExclusions.lean}.
The angle rules for larger packings are in
\filepath{LinePackings/Certificates/Angles/PackingBounds.lean}.

Here is a direct proof of the quadrilateral inequality used in
\eqref{eq:eightquadstrictrow}. Let \(x_0,x_1,x_2,x_3\) be the actual four
unit vectors in \(\R^3\), with successive inner products equal to
\(0\leq c<1\), and distinct opposite vertices. Write
\(A=x_0\cdot x_2\) and \(B=x_1\cdot x_3\).
The vanishing four-vector Gram determinant factors as
\[
 (1-A)(1-B)\bigl((1+A)(1+B)-4c^2\bigr)=0.
\]
Distinct unit vectors have inner product strictly below one, so
\begin{equation}\label{eq:eightquadactualdiag}
 (1+A)(1+B)=4c^2.
\end{equation}
This identity is derived from the actual vectors inside the Lean theorem.
It is not supplied as a certificate premise.

Let \(P,Q\in[0,\pi]\) be the successive actual angles between the contact
tangent projections at \(x_0,x_1\). Their cosines are
\[
 \cos P=\frac{B-c^2}{1-c^2},\qquad
 \cos Q=\frac{A-c^2}{1-c^2}.
\]
The same formulas prove equality of opposite corner angles. Equation
\eqref{eq:eightquadactualdiag} gives
\[
 (1+\cos P)(1+\cos Q)=c^2(1-\cos P)(1-\cos Q).
\]
Put \(U=\cos(P/2)\cos(Q/2)\) and
\(V=\sin(P/2)\sin(Q/2)\). Both are nonnegative, and the last identity
implies \(U=cV\). Consequently
\[
 (c+1)V=\cos((P-Q)/2)\leq1,
 \qquad
 \cos((P+Q)/2)=(c-1)V\geq\frac{c-1}{c+1}.
\]
The principal angle ranges now give
\[
 P+Q\leq2\beta,\qquad
 \beta=\arccos\frac{c-1}{c+1}.
\]
For \(c>1/2\), comparison of the cosine arguments gives
\[
 \alpha+\beta<\pi,\qquad
 \alpha=\arccos\frac{c}{1+c},
\]
and hence \(P+Q+2\alpha<2\pi\). Dividing by \(\pi\) and doubling gives
\eqref{eq:eightquadstrictrow}. All these claims, including the actual
four-vector corner bound, are proved in Lean without a polygon-area premise.

Three of the angle cases admit a still more direct contact-graph exclusion.
At a lifted vertex \(u\) with precisely the three possible lifted neighbors
\(a,b,t\), the original strict contact star implies
\begin{equation}\label{eq:eightthreestardiag}
 a\cdot b+a\cdot t\leq2c^2.
\end{equation}
Here the letters denote their actual unit vectors and every incident inner
product with \(u\) equals \(c\). To prove the inequality, use the explicit
tangent \(w=2cu-b-t\). Then \(u\cdot w=0\), and
\[
 \|w\|^2=2(1+b\cdot t-2c^2),\qquad
 w\cdot b=w\cdot t=2c^2-1-b\cdot t\leq0.
\]
If \eqref{eq:eightthreestardiag} failed, then \(w\cdot a<0\), so \(w\ne0\).
Its normalization would have nonpositive inner product with every actual
lifted neighbor, contradicting the original strict star. The theorem derives
this tangent and its properties internally. If \(a,t\) also form a contact,
it follows that \(a\cdot b\leq2c^2-c\). The same conclusion holds if the
triangle instead uses the neighbor \(b\).

Suppose two adjacent vertices of a contact quadrilateral each have three
contacts and each meet a contact triangle along one of their quadrilateral
edges. Applying the preceding estimate at these two vertices bounds both
opposite inner products by \(2c^2-c\). Unit vectors give \(1+A,1+B\geq0\),
whereas for \(1/2<c<1\),
\[
 0\leq1+2c^2-c<2c.
\]
Thus \((1+A)(1+B)\leq(1+2c^2-c)^2<4c^2\), contradicting
\eqref{eq:eightquadactualdiag}. This exclusion uses only the actual signed
contact graph and the original strict stars, with no angle assignment,
rotation-row reconstruction, or Euler assertion.

The three original angle cases \(0,1,5\) have this obstruction. The exact
lifted quadrilaterals and their two additional neighbors are
\[
\begin{array}{c|c|c}
\text{case}&(u_0,u_1,u_2,u_3)&(t_0,t_1)\\ \hline
0&(0^+,1^+,4^+,2^+)&(3^+,3^+)\\
1&(1^+,4^+,6^-,3^+)&(0^+,7^+)\\
5&(0^+,2^+,6^+,3^+)&(1^+,4^-).
\end{array}
\]
Lean checks the required local edges and signs, and tests every entry of
each relevant matrix row to verify the complete three-neighbor lists. The
underlying matrices retain all eight vertices, every signed edge and every
nonedge. For every original eight-line
packing, the already-proved preliminary bound gives
\(c>121/200>1/2\), while the packing property gives \(c<1\).
These bounds are supplied inside the exclusion theorem, not added to its
inputs. The theorem consumes the original packing, its strict stars and the
indicated contact-graph case. A strengthened counterexample selector calls
the original selector once, retains every previous conclusion and its exact
minimum antipodal walk, and excludes all three patterns on the same packing.

\paragraph{Two adjacent trivalent stars.}
A single corner of an actual contact quadrilateral is at most
\(2\alpha\), where \(\alpha=\arccos(c/(1+c))\). For four successive
unit vertices \(x_0,x_1,x_2,x_3\), put
\(A=\langle x_0,x_2\rangle\), \(B=\langle x_1,x_3\rangle\).
The already checked Gram identity and the original packing bound give
\[
 (1+A)(1+B)=4c^2,\qquad A\leq c,
 \qquad 4c^2\leq(1+c)(1+B).
\]
The cosine of the corner at \(x_0\) is
\((B-c^2)/(1-c^2)\). For \(0<c<1\), the last inequality therefore
implies
\[
 \cos\angle(x_1-cx_0,x_3-cx_0)
 \geq 2\left(\frac{c}{1+c}\right)^2-1=\cos(2\alpha).
\]
Both angles lie in \([0,\pi]\), so the corner is at most
\(2\alpha\). Every diagonal estimate and the Gram identity are derived
inside the original-packing consumer.

The full tangent-star angle sum specializes to all three pairwise
angles at a vertex with exactly three named neighbors. The entire actual
tangent partition has at least three entries, while completeness of the
three-neighbor list injects it into a three-element set. Thus it has
exactly three entries. Each possible order gives the same three unordered
pairs, whose sum is \(2\pi\). No ordering is assumed as an additional
geometric input.

Here is the resulting four-quadrilateral obstruction. Let the complete
neighbors of \(u\) be \(v,a,b\), and those of \(v\) be \(u,c,d\).
Assume the contact four-cycles are
\[
 (u,v,c,a),\quad (u,v,d,b),\quad (u,a,e,b),\quad (v,c,f,d),
\]
with the eight displayed lifted vertices distinct. Writing \(\mu\) for
the coherence, put
\(\Theta_x(y,z)=\angle(p_y-\mu p_x,p_z-\mu p_x)\) for the actual corner
of the lifted packing. Put
\begin{gather*}
 R=\Theta_u(a,b),\qquad S=\Theta_v(c,d),\\
 t_1=\Theta_u(v,a),\quad t_2=\Theta_u(v,b),\quad
 s_1=\Theta_v(u,c),\quad s_2=\Theta_v(u,d).
\end{gather*}
The complete three-contact stars give
\(R+t_1+t_2=S+s_1+s_2=2\pi\). The first two quadrilaterals give
\[
 t_1+s_1+2\alpha<2\pi,\qquad
 t_2+s_2+2\alpha<2\pi,
\]
and the other two give \(R,S\leq2\alpha\). Adding these inequalities
contradicts the sum \(4\pi\) of the two star identities.

The literal original signed graphs supply this patch as follows:
\begin{center}
\begin{tabular}{c|cccccccc}
case&\(u\)&\(v\)&\(a\)&\(b\)&\(c\)&\(d\)&\(e\)&\(f\)\\
\hline
6&\(3^+\)&\(6^+\)&\(0^+\)&\(4^+\)&\(2^+\)&\(7^+\)&\(1^+\)&\(5^-\)\\
7&\(6^+\)&\(7^-\)&\(2^+\)&\(3^+\)&\(4^-\)&\(5^-\)&\(0^+\)&\(1^-\)
\end{tabular}
\end{center}
Lean checks every required contact edge and both complete neighbor lists
against the full signed matrices, including every nonedge and both lifts.
For each original eight-line packing, the necessary bound \(\mu>1/2\) is
derived internally from the universal bound \(\mu>121/200\); the bound
\(\mu<1\) follows from the packing property. No numerical, angle, Gram,
map or Euler certificate is added to the case statement.

\paragraph{Two quadrilaterals with opposite diagonals.}
In original angle case 8, the signed contact graph has positive lifted
cycles \((0,1,6,2)\) and \((1,4,-2,5)\). Write \(c\) for the actual
coherence and set \(g=G_{12}\), \(h=G_{06}\), and \(t=G_{45}\). The
quadrilateral identity gives
\[
 (1+h)(1+g)=4c^2,\qquad (1-g)(1+t)=4c^2.
\]
The packing bound gives \(h\le c\) and \(|g|\le1\). The two other signed
contacts \(G_{34}=c\) and \(G_{35}=-c\) give
\(2c=x_3\cdot(x_4-x_5)\), so \(4c^2\le 2-2t\) by Cauchy--Schwarz.
Therefore
\[
 4c^2\le (1+c)(1+g),\qquad 4c^2\le (1-g)(2-2c^2).
\]
Multiplying the first bound by \(2(1-c)\) and adding yields
\(4c^2-2c^3\le 1\). Its left side exceeds \(126/125\) because
\(3/5<c\le1\) and
\[
 4c^2-2c^3-126/125=(c-3/5)\bigl(2c(1-c)+(4/5)c+42/25\bigr).
\]
Lean proves the exclusion on arbitrary distinct labels and checks the
required contacts against the case matrix.

\section{Metric and orientation identities}
\label{sec:metric}

The angle relaxation must be supplemented by the requirement that all
corners belong to one configuration in \(\R^3\). The following identities
are shared by the Gram and coordinate calculations.

\subsection{Paths, fans, and determinants}

When \(c>1/2\), a signed contact path of \(j\leq3\) edges with
sign product \(s\) gives
\[
 s\,G_{uv}\geq T_j(c),\quad
 T_1(c)=c,\quad T_2(c)=2c^2-1,\quad T_3(c)=4c^3-3c.
\]
Indeed its spherical length is \(j\delta<\pi\). These polynomials
increase for \(c>1/2\). Paths of both signs give both bounds.
Across \(j\) consecutive triangular sectors the exact scalar product
of the oriented neighbors is
\[
 F_j(c)=c^2+(1-c^2)T_j\!\left(\frac{c}{1+c}\right).
\]
Here \(F_1=c\), and \(F_2,F_3,F_4\) were given in
\eqref{eq:fanfunctions}. Their derivatives are
\[
 1,\quad\frac{4c(c+2)}{(c+1)^2},\quad
 \frac{(c+3)(3c-1)(3c+1)}{(c+1)^3},\quad
 \frac{16c(c^3+4c^2-c-1)}{(c+1)^4}.
\]
They are positive on \([3/5,3/4]\): the last cubic equals
\(7/125\) at \(3/5\) and has positive derivative thereafter.
Thus endpoint evaluation is valid for all cases \(N\geq8\).
At a degree-\(k\) vertex, let \(j\) be the smaller of the two
numbers of sectors between a pair of directions, so
\(1\leq j\leq\lfloor k/2\rfloor\leq2\).
Both angular arcs contain at least \(j\) sectors, so the smaller
angle is at least \(j\alpha\). If \(k-j\geq3\), the opposite arc
is greater than \(\pi\), and the smaller angle is at most
\(2\pi-(k-j)\alpha<\pi\). These give upper
bound \(F_j(c)\) and, in the latter case, lower bound \(F_{k-j}(c)\);
otherwise \(2c^2-1\) is a valid lower bound.
The Lean readout checks the complete signed neighbor row and an actual
face containing each consecutive corner. The positive rotation follows
this row in one of its two directions. Composing the tangent-plane
rotations gives the cosine of an arc sum, and the two complementary
arc sums add to \(2\pi\). The rational forms of \(F_1,\dots,F_4\) and
their monotonicity on the computational interval are checked. Across
two contact triangles the equilateral quadrilateral reflection also
gives the exact scalar product and transfers the first triangle's
determinant sign to the two-step determinant.

Write \([abc]=\det(x_a,x_b,x_c)\).
Every positively ordered triple of a strictly convex contact face has positive
determinant in its consistent lift, by gnomonic projection.
At a degree-five vertex any two consecutive sectors have sum less
than \(\pi\), giving further determinant signs.
Lean proves the two-step sign on the actual positive rotation. Each of
the other three angles exceeds \(\pi/3\), and the rotation sums to
\(2\pi\), so the two angles add to less than \(\pi\). The determinant
of the two-turn tangent pair is the sine of their sum in the oriented
unit tangent plane, and rescaling to the original lifts preserves its sign.
For the eight-line key
\code{8 bcd,ade,afg,aFGhb,bhf,ceD,cDH,dGe}, the checked face words
are transported to the original packing's boundary darts, including the
reversed antipodal copies. The heptagon
\((0^+,2^+,6^+,7^-,4^-,5^-,3^+)\) puts \(6^+\) on the closed
face side of the edge \(3^+0^+\). Its corner and that of the quadrilateral
\((2^-,6^-,3^+,5^-)\) force two successive turns between \(0^+\) and
\(6^-\) through \(5^-\) at the degree-five vertex \(3^+\).
Reversing the turn reverses both determinant signs. In either direction,
the two-turn strict inequality, after switching \(6^-\) to \(6^+\),
contradicts the closed-side inequality. This excludes the map on the
selected packing.
The circle certificate also uses the weak side inequalities of the lifted
face words. Two different faces with opposite copies of a boundary edge
must use the same orientation convention, since each oriented dart has
one positive face. Checked joins propagate the convention to every word
of the matched entry. A normalized reconstruction with both a strictly
positive and a strictly negative directed side determinant violates the
common convention in either ambient orientation. Each test checks its
edge and third vertex against the same stored face.
For a contact-losing reflection leaf, the reconstructed Gram entries
hold for the same packing before the seed isometry. The checker uses the
two signed parent contacts and strict slack against all five other lines.
The reflected packing has a degree-two vertex and so is outside the
attaining class, while its strictly smaller contact set contradicts
the selected packing's contact minimality.
For three contact neighbors in their cyclic order, oriented as
\[
 y_\theta=(\sqrt{1-c^2}\cos\theta,\sqrt{1-c^2}\sin\theta,c),
\]
direct expansion gives, for \(\alpha_0<\beta_0<\gamma_0<\alpha_0+2\pi\),
\begin{equation}\label{eq:neighbororientation}
 \det(y_{\alpha_0},y_{\beta_0},y_{\gamma_0})
 =4c(1-c^2)
  \sin\frac{\beta_0-\alpha_0}2
  \sin\frac{\gamma_0-\beta_0}2
  \sin\frac{\gamma_0-\alpha_0}2>0.
\end{equation}
Convert signs back by multiplying representative signs.
Propagate any of these strict signs with the rank-three identity
\begin{equation}\label{eq:plucker}
 [abc][ade]-[abd][ace]+[abe][acd]=0.
\end{equation}
Here a term includes its displayed coefficient \(+1\) or \(-1\).
Two terms of the same strict sign force the remaining signed term
to have the opposite sign. Divide this sign by its coefficient
and one known determinant sign to determine the other determinant's
sign. Three terms of the same strict sign give a contradiction.
Unknown determinants may be zero;
no general-position assumption is made.

\subsection{Two-circle reconstruction and four-cycles}

For unit \(y,z\), let \(g=\ip yz\), \(\abs g<1\). The unit vectors
with scalar product \(c\) with both are
\begin{equation}\label{eq:circleintersection}
 x=\frac{c}{1+g}(y+z)
    \ \pm\sqrt{\frac{1+g-2c^2}{(1+g)(1-g^2)}}(y\times z).
\end{equation}
This follows by resolving \(x\) along \(y+z\) and \(y\times z\).
A known strict determinant sign selects the branch and forces a
positive radicand. If the other intersection \(t\) is already a
distinct packing line, then
\begin{equation}\label{eq:reflectionidentity}
 x=\frac{2c}{1+g}(y+z)-t.
\end{equation}
Distinctness is essential here; a plan cannot simply discard one
intersection.

For a positive signed four-cycle, its two compatibly oriented
diagonal entries \(A,B\) therefore satisfy
\begin{equation}\label{eq:quadrilateralgram}
 (1+A)(1+B)=4c^2,\qquad A,B\geq F_2(c).
\end{equation}
The second assertion uses \(A,B\leq c\).
Taking the scalar product of \eqref{eq:reflectionidentity} with
every other vector gives linear relations between four Gram entries;
all their rearrangements are valid interval contractions.
For a negative four-cycle, with consecutive contacts \(c,c,c,-c\)
and diagonals \(x,y\), the rank-three determinant equation gives
\begin{equation}\label{eq:negativefour}
 (1-x^2)(1-y^2)=4c^2(1-c^2),\qquad
 \abs x,\abs y\leq1-2c^2.
\end{equation}
The latter bounds follow from the two-step paths of both signs.
Lean proves these bounds by applying Cauchy--Schwarz to the sum of the two
unit vectors with equal contact inner products. It derives the positive
reflection by squaring the norm of
\((1+g)(x+t)-2c(y+z)\) and substituting the positive diagonal identity.
The corresponding vector equality and its inner product with any test
vector are in \filepath{LinePackings/Geometry/SignedQuadrilateralIdentities.lean}.
A negative four-cycle requires \(c\leq1/\sqrt2\).
The equality case, which can be planar, is retained.
This also supplies a simple perimeter exclusion: if \(N\leq10\),
or if the map has a negative four-cycle, then \(c\leq1/\sqrt2\)
and \(\delta\geq\pi/4\). An eight-sided face would have perimeter
at least \(2\pi\), which is impossible. The census deliberately
keeps this weaker combinatorial bound separate from its resolution.

More generally the unit vector with
\(\ip xy=p,\ip xz=q\) has the form
\begin{equation}\label{eq:generalcircle}
 x=\frac{p-gq}{1-g^2}y+\frac{q-gp}{1-g^2}z
       +\sigma\sqrt{\frac{R}{1-g^2}}(y\times z),\quad
 R=1-p^2-\frac{(q-gp)^2}{1-g^2}.
\end{equation}
Each use requires a justified branch \(\sigma\), or explicit coverage
of both branches, including zero when its determinant is not forced
to be strict.

Three unit seed vectors with Gram entries \(g_{12},g_{13},g_{23}\)
and \(\abs{g_{12}}<1\)
can be written
\begin{equation}\label{eq:seedframe}
\begin{gathered}
 x_1=(1,0,0),\qquad x_2=(g_{12},\sqrt{1-g_{12}^2},0),\\
 x_3=(g_{13},h,\sigma\sqrt{1-g_{13}^2-h^2}),\quad
 h=\frac{g_{23}-g_{12}g_{13}}{\sqrt{1-g_{12}^2}}.
\end{gathered}
\end{equation}
A reconstruction plan successively uses \eqref{eq:generalcircle}
or \eqref{eq:reflectionidentity}, with contact values, known fan
values, or additional Gram parameters. Every extra parameter
receives its full necessary range, initially within \([-c,c]\).
The checker verifies each plan step and every unused contact,
noncontact, norm, and orientation condition.
Induction shows that every possible realization occurs in this
parameterization up to an orthogonal transformation.
Lean's two-axis gauge lemma retains both possible third coordinates,
including zero. A separate rational square-root rule proves the outward
endpoints by scaling to an integer square-root computation.
The checked circle evaluator uses the cross-product and reflection
formulas after verifying their contact and distinctness hypotheses.
It tests the unit norm and the known scalar products of each enclosed
vector, with strict bounds at noncontacts. One may split on a Gram
entry as well as on coherence, carrying earlier restrictions into
both children. The circle proofs and the scalar proofs below can
share these enclosures.

For a Gram calculation without reconstruction, impose the unit
diagonal, symmetry, all packing and path bounds, the identities
above, and the nonnegative principal determinants
\[
 \Delta(x,y,z)=1+2xyz-x^2-y^2-z^2\geq0.
\]
Whenever a seed triple is certifiably independent,
\eqref{eq:gramrealization} supplies all remaining rank-three
conditions. If independence cannot be certified, that particular
test gives no conclusion.

\subsection{Tangent-circle contractions and alternate coordinates}
\label{sec:circlecoordinates}

For oriented contact neighbors \(y_u,y_j,y_k\) of \(x_v\), set
\(r^2=1-c^2\), \(A=\ip{y_u}{y_j}-c^2\), and
\(B=\ip{y_u}{y_k}-c^2\). Resolving their tangent projections along
that of \(y_u\) gives
\begin{equation}\label{eq:tangentcircle}
 \ip{y_j}{y_k}
 =c^2+\frac{AB+\sigma\sqrt{(r^4-A^2)(r^4-B^2)}}{r^2},
\end{equation}
where \(\sigma\) is the product of the two known determinant signs.
The squared radical factors as
\(r^4-(g-c^2)^2=(1-g)(1+g-2c^2)\).
For three such neighbors with mutual scalar products \(x,y,z\),
the \(4\times4\) Gram determinant, or a direct circle-area
calculation, gives
\begin{equation}\label{eq:neighbordeterminant}
 (1-c^2)\Delta(x,y,z)=2c^2(1-x)(1-y)(1-z).
\end{equation}
For \(1/2<c<3/4\), this implies
\(\Delta\geq2c^2(1-c)^2/(1+c)\geq9/224\).
Thus neighbor triples are uniformly independent and can provide
well-conditioned seed frames. Lean checks the identity by the vanishing
four-vector Gram determinant in \(\R^3\), then proves the lower bound
using the three packing inequalities on \(x,y,z\).

An auxiliary Gram parameter can instead be a tangent-angle cosine.
For \(\ip vu=p\) and a reference \(w\) with \(\ip uw=g\),
\[
 v=p u+\sqrt{\frac{1-p^2}{1-g^2}}\,
       \bigl(t(w-gu)+\sigma\sqrt{1-t^2}(u\times w)\bigr),
       \quad -1\leq t\leq1.
\]
This describes the entire circle with the selected orientation.
When \(1+\epsilon t\) is bounded away from zero, the half-angle
coordinate
\[
 z=\sqrt{\frac{1-\epsilon t}{1+\epsilon t}},\quad
 t=\epsilon\frac{1-z^2}{1+z^2},\quad
 \sqrt{1-t^2}=\frac{2z}{1+z^2}
\]
gives the same full domain by monotone endpoint conversion.
These coordinate changes do not add geometric assumptions.
Norm equations and linear scalar-product equations can further
contract coordinate intervals, and every resulting Gram enclosure
can be intersected with the earlier ones.

\section{Variational certificates and sparse stress supports}
\label{sec:stress}

Connelly and Whiteley developed the relation between equilibrium
stresses and second-order flexes for tensegrity frameworks~\cite{CW96}.
Here a contact constrains a signed scalar product, and each velocity
is tangent to the sphere.

This section provides all implications used by certificates that exclude
local optimality rather than geometric realizability. The full contact
set is required throughout. Isolated lines are kept fixed, and their
strict slack persists under sufficiently small motions.

\subsection{A strict linear alternative and normalized motions}

For tangent velocities \(v_i\perp x_i\), define
\[
 (Rv)_{ij}=s_{ij}(\ip{x_i}{v_j}+\ip{x_j}{v_i}),\qquad
 q_{ij}(v)=2s_{ij}\ip{v_i}{v_j}
                  -c(\norm{v_i}^2+\norm{v_j}^2).
\]
Equivalently, on arbitrary ambient velocities use the row matrix
\[
 (Au)_{ij}=\ip{s_{ij}x_j-cx_i}{u_i}
                +\ip{s_{ij}x_i-cx_j}{u_j}.
\]
Projecting \(u_i\) tangentially leaves \(Au\) unchanged.
The paths \(\operatorname{normalize}(x_i+tu_i)\) have first
contact derivatives \(Au\). Thus \(Au<0\) componentwise
contradicts local minimality. Full row rank of \(A\) suffices.

The elementary strict alternative says that either \(Rv<0\),
or there is a nonzero \(\lambda\geq0\) with \(\lambda^TR=0\).
One direct proof tests whether zero belongs to the convex hull of
the finitely many rows of \(R\). If not, its minimum-norm point
strictly separates them from zero and its negative is a descent
direction. If so, the convex coefficients give \(\lambda\).
Hence local minimality forces the equilibrium equations
\begin{equation}\label{eq:nonnegativeequilibrium}
 \sum_j\lambda_{ij}(s_{ij}x_j-cx_i)=0,\qquad\lambda_{ij}\geq0.
\end{equation}
Assign the same weight to the two spherical edges above each
projective contact. The displayed equations then give equilibrium
at both lifts of every vertex. This is the antipodally invariant
stress used by the geometric theorem below.
The Lean necessity theorem proves a convex combination of the gradients of
half the squared contact inner products vanishes. At a contact that gradient
is \(c\) times the corresponding row of \(A\), so \(c>0\) gives the
equilibrium equations above. The simultaneous path uses tangent velocities
and normalizes each original representative, including zero velocities at
fixed lines. The proof controls the two signs of every contact using the
quadratic inner-product numerator and controls every noncontact by continuity.

We also need its affine version:
\begin{equation}\label{eq:affinealternative}
 Ra+q<0\ \text{is solvable}
 \quad\Longleftrightarrow\quad
 \lambda^Tq<0
 \ \text{for every nonzero }\lambda\geq0,\ \lambda^TR=0.
\end{equation}
The Lean proof also obtains this alternative by appending a column with
entries \(q\) and the additional row \((0,-1)\). A homogeneous descent
has positive last coordinate, by the extra row, so dividing by that
coordinate gives an affine descent. Otherwise the homogeneous alternative
gives nonnegative equilibrium weights. The weight of the added row equals
the sum \(\lambda^Tq\), contradicting the strict inequality for \(\lambda\).
For completeness, project onto \((\operatorname{im}R)^\perp\).
The image of the open negative orthant is an open convex cone
in that space. If the projected \(q\) is outside it, separation
gives a nonzero functional nonnegative on \(q\) and nonpositive
on the cone. Such a functional is a vector \(\lambda\geq0\)
orthogonal to \(\operatorname{im}R\).
The finite-dimensional separation used here follows by taking the
nearest point of a closed convex set to an exterior point:
differentiation along segments gives its separating normal.
For a boundary point of an open convex set, take limits of unit
separating normals at exterior points. The identity
\(\operatorname{int}\overline C=C\) for an open convex set is proved
by the convex-combination argument in Lemma~\ref{lem:faces}.
This proves the required separation and \eqref{eq:affinealternative}.

If \(Rv=0\) and \eqref{eq:affinealternative} supplies \(a\), the paths
\[
 x_i(t)=\operatorname{normalize}
       \left(x_i+tv_i+\tfrac12t^2a_i\right)
\]
have zero first contact derivatives and second derivatives
\((Ra)_{ij}+q_{ij}(v)<0\). They improve coherence, a contradiction.

\subsection{Finite rank and second-order checks}
\label{sec:secondorder}

A common rational direction \(u\) can be certified by interval
upper bounds \((Au)_e<0\). Alternatively certify a square row minor
\(M\) by \(\norm{I-BM}_\infty<1\) for a rational \(B\).
Then every enclosed actual \(M\) is invertible, by
\eqref{eq:inversebound}. Interval Gaussian elimination with
nonzero pivot intervals is another direct valid rank test.

If an \((E-1)\)-square minor of \(A\) is invertible, hypothetical
local minimality forces \(\rank A=E-1\). Its unique stress,
normalized to be one on the omitted row, is nonnegative by the
strict alternative. Solve for it with that minor; negative
certified entries already give a contradiction. Prescribe free
coordinates of \(u\) and solve the same minor to make \(Au=0\).
Tangential projection gives \(Rv=0\). A certified
\(\lambda^Tq(v)<0\) now excludes local optimality by
\eqref{eq:affinealternative}.

The inverse residual also rigorously encloses the solutions of
these systems. For \(Mx=b\), put \(R_0=I-BM\), \(z=Bb\).
For any rational center \(x_0\),
\[
 \norm{x-x_0}_\infty
 \leq\frac{\norm{z-x_0+R_0x_0}_\infty}
             {1-\norm{R_0}_\infty}.
\]
Further intersections with \(z+R_0x\) remain valid.
Approximate arithmetic may suggest \(B\), selected rows, or free
velocities; only these exact inequalities accept them.

There is also a Gram-only second-order test. Define the signed
stress matrix
\begin{equation}\label{eq:stressmatrix}
 M_{ii}=c\sum_j\lambda_{ij},\qquad
 M_{ij}=-s_{ij}\lambda_{ij}\ (ij\text{ a contact}),\qquad
 M_{ij}=0\ \text{otherwise}.
\end{equation}
Equilibrium is \(MX=0\), for the matrix \(X\) of position rows.
Choose three independent position rows \(B\), and let \(T\) be
the other indices. If \(M_{TT}>0\), then \(M\succeq0\) and
\(\ker M=\operatorname{col}X\): subtract \(Xa\) from any vector
to make its coordinates on \(B\) zero, and use \(MX=0\).
Positive definiteness can be certified by a rational congruence
whose diagonal lower bounds exceed the sums of off-diagonal
absolute upper bounds; expanding the quadratic form and using
\(2\abs{ab}\leq a^2+b^2\) proves that test.

If in addition the stress space is one-dimensional and
\(E\leq2n-3\), then
\(\dim\ker R=2n-E+1\geq4\), so choose a tangent flex \(v\)
that is not a rotation. The quadratic identity
\begin{equation}\label{eq:stressquadratic}
 \lambda^Tq(v)
   =-\sum_{\ell=1}^3(v^\ell)^TMv^\ell
\end{equation}
is strictly negative. Indeed equality would give \(v_i=Bx_i\)
for one linear map \(B\). Tangency and \(Rv=0\) imply
\[
 x_i^T\Sym(B)x_i=0,\qquad
 x_i^T\Sym(B)x_j=0\quad(ij\text{ a contact}).
\]
The strict contact star spans the tangent plane at each vertex;
hence \(x_i\) and its neighbors span \(\R^3\), forcing
\(\Sym(B)x_i=0\) for all \(i\), and thus \(\Sym(B)=0\).
This would be a rotation. Equation~\eqref{eq:affinealternative}
now supplies the improving acceleration.

\subsection{Cofactor reduction of equilibrium}

At a trivalent vertex orient the three neighbors to have scalar
product \(c\) with it. Their tangent projections have a unique
dependence with all coefficients positive, because the three
cyclic gaps are less than \(\pi\).
The coefficient on edge \(vu\), up to common scale, is
\begin{equation}\label{eq:cofactor}
 k_{vu}=\sqrt{(1-g_{wz})(1+g_{wz}-2c^2)},\qquad
 g_{wz}=s_{vw}s_{vz}G_{wz},
\end{equation}
where \(w,z\) are the other two neighbors.
This is the magnitude of the oriented tangent area, since its
square is \((1-c^2)^2-(g_{wz}-c^2)^2\).
Every stress, even one of mixed sign, therefore has equal ratios
\(\lambda_{vu}/k_{vu}\) at the three edges.

Join edges when they meet at such a vertex. In each resulting
component, a spanning tree of these ratios writes
\(\lambda_e=r_et_j\), with \(r_e>0\).
Unused ratios and scalar products of
\eqref{eq:nonnegativeequilibrium} with contact tangents give
a reduced homogeneous system \(Kt=0\), including the rows
\[
 \sum_{w\sim v}r_{vw}t_{\operatorname{component}(vw)}
       (s_{vu}s_{vw}G_{uw}-c^2)=0.
\]
Full column rank of \(K\), or a strict separator of its columns
from nonnegative kernel vectors, contradicts local optimality.
If \(K\) has \(r\) columns, an invertible \((r-1)\)-square minor
bounds the stress space by one and permits the preceding
second-order test. Explicitly, after permuting rows and columns write
\[
 K=\begin{pmatrix}D&a\\ B&b\end{pmatrix},\qquad D\text{ invertible}.
\]
A nonzero kernel vector must have a nonzero last coordinate,
so local minimality forces \(b-BD^{-1}a=0\).
These are the necessary equations used for parameter contraction.

All divisions require a strictly positive denominator enclosure.
A directed forest of valid ratio divisions is sufficient: relations
between its groups are retained as two-column equations, so no stress
is lost. If the full trivalent-edge incidence graph is connected,
every nonzero stress is nonzero on every edge. Products of ratios
around any cycle may then be divided by their common scale and
squared, giving the polynomial identities
\[
 \prod_v k_{v,\mathrm{out}}^2
       -\prod_v k_{v,\mathrm{in}}^2=0.
\]
Every selected cycle supplies its own necessary equation; no
completeness of the selected cycle list is assumed.

\subsection{The geometric stress theorem, proved from volume}
\label{sec:fan}

We now remove the need to compute individual stress matrices in many
sparse cases. The geometric input is a positive equilibrium stress
on an embedded antipodal graph with convex hemispherical faces and
strictly spanning stars. Geodesic edge lengths may vary within
\((0,\pi)\), so equilibrium now means
\[
 \sum_j\lambda_{ij}\bigl(x_j-\ip{x_i}{x_j}x_i\bigr)=0.
\]
Here a star is \emph{strictly spanning} if its tangent directions
are not contained in a closed semicircle.

\begin{lemma}[The volume inequality needed here]\label{lem:volume}
For full-dimensional convex polytopes \(A,B\subset\R^d\), \(d=2,3\),
and \(0<t<1\),
\[
 \vol((1-t)A+tB)^{1/d}
 \geq(1-t)\vol(A)^{1/d}+t\vol(B)^{1/d}.
\]
In dimension two, if \(A,B\) have the same positive area and their
Minkowski midpoint has that same area, they are translates.
\end{lemma}
\begin{proof}
We use Knothe's transport proof of the Brunn--Minkowski
inequality~\cite{K57}. First assume equal volumes. Transport uniform
measure from \(A\) to \(B\) successively in the first coordinate, then
the conditional second coordinate, and then, in dimension three, the
conditional third coordinate, using increasing cumulative-distribution maps.
This gives a triangular map \(T\). On the piecewise smooth
interiors of the projections and sections its diagonal derivatives
\(d_i\) are positive, and differentiation of the distribution
identities gives \(\prod_i d_i=1\); the conditional densities
cancel. Exceptional section boundaries have measure zero.
The map \(S=(1-t)\operatorname{id}+tT\) is injective, successively
by strict monotonicity in each coordinate, and its image lies
in \((1-t)A+tB\). Change of variables and the weighted
arithmetic-geometric mean inequality give
\[
 \vol((1-t)A+tB)
 \geq\int_A\prod_i(1-t+td_i)
 \geq\int_A\prod_i d_i^t=\vol(A).
\]
The integrations can be carried out on the piecewise smooth
interiors; their boundaries contribute zero.
For arbitrary volumes set \(a=\vol(A)^{1/d}\),
\(b=\vol(B)^{1/d}\), and \(L=(1-t)a+tb\). Apply the equal-volume
case to \(A/a,B/b\) with coefficient \(tb/L\), then dilate by \(L\).

For planar equality, the arithmetic-geometric mean step forces
\(d_1=d_2=1\) almost everywhere. After a horizontal translation,
\(T_1(x)=x\), the vertical sections have equal heights, and
\(T_2(x,y)=y+b(x)\).
If \(l(x),u(x)\) are the section endpoints of \(A\), those of \(B\)
are \(l+b,u+b\). These functions are continuous piecewise affine
on the common interior projection. The image \(S(A)\) has endpoints
\(l+b/2,u+b/2\). Containment and equality of area force these to
be the section endpoints of the midpoint sum as well.
At a differentiability point, the permissible lower-boundary value
\[
 \tfrac12\{l(x+\epsilon)+l(x-\epsilon)+b(x-\epsilon)\}
\]
is minimized at \(\epsilon=0\), so its derivative
\(-b'(x)/2\) vanishes. Thus \(b\) is constant on every affine
interval, hence everywhere by continuity. The polygons are translates.
\end{proof}

Izmestiev expressed the entries of the volume Hessian in terms of
the faces of a polytope and determined its signature~\cite{I10}.
We use the following three-dimensional form.

\begin{lemma}[Volume Hessian]\label{lem:hessian}
Let \(P(h)=\{y:\ip{u_i}{y}\leq h_i\}\) be a bounded
three-dimensional polytope with distinct unit facet normals and
every listed facet of positive area \(A_i\). Its volume Hessian \(H\)
satisfies \(f^THf\leq0\) whenever \(\sum_i A_if_i=0\), and has kernel
\[
 \{(\ip{u_i}{a})_i:a\in\R^3\}.
\]
If adjacent facets \(i,j\) meet along an edge of length \(L_{ij}\)
and their normals make angle \(\theta_{ij}\), its entries are
\begin{equation}\label{eq:volumehessian}
 H_{ij}=\frac{L_{ij}}{\sin\theta_{ij}}\quad(i\ne j),\qquad
 H_{ii}=-\sum_{j\sim i}L_{ij}\cot\theta_{ij},
\end{equation}
where \(j\sim i\) means adjacency; nonadjacent off-diagonal
entries are zero. In particular opposite parallel facets do not
enter the diagonal sum.
\end{lemma}
\begin{proof}
Translate the origin inside \(P\), so \(h_i>0\).
Moving plane \(i\) adds a slab, giving
\(\partial_iV=A_i\), its facet area.
In facet \(i\), moving plane \(j\) moves an edge through distance
\(dh_j/\sin\theta_{ij}\); moving plane \(i\) changes that
relative support through \(-\cot\theta_{ij}\,dh_i\).
The planar strip-area formula gives \eqref{eq:volumehessian}.
These derivatives remain continuous at nonsimple vertices:
newly created edges have lengths tending to zero.
More explicitly the support domain splits into finitely many
regions with vertices affine in \(h\); the slab and strip
formulas agree on their boundaries. Thus \(V\) is \(C^2\)
in a neighborhood where all listed facets remain present.

Since \(P((1-t)h+tk)\) contains \((1-t)P(h)+tP(k)\),
Lemma~\ref{lem:volume} makes \(V^{1/3}\) concave locally.
The Hessian \(H\) is therefore nonpositive on the hyperplane
orthogonal to \((A_i)\).
Translations give the asserted subspace of the kernel.

Suppose \(Hf=0\). For small positive \(t\), the combinatorial
type of each facet polygon of \(P(h+tf)\) is fixed, and its area
has the exact form
\[
 A_i(t)=A_i+\alpha_it+\beta_it^2,\qquad
 \alpha_i=(Hf)_i=0.
\]
Its defining in-plane supports are affine in \(t\).
Here moving facet planes are identified with their original planes
by translation in their normal direction.
The two-dimensional volume inequality makes \(\sqrt{A_i(t)}\)
concave, hence \(\beta_i\leq0\).
The pyramid formula
\(3V(h+tf)=\sum_i(h_i+tf_i)A_i(t)\), together with
\(f^THf=0\), gives \(\sum_i h_i\beta_i=0\).
Since all \(h_i>0\), every \(\beta_i=0\).
Thus each facet polygon has constant area for an interval of \(t\).
Its midpoint contains the Minkowski midpoint of the endpoint
polygons; the planar equality case shows those polygons are
translates. Every facet is therefore a translate of its original.

Adjacent facet translations agree. The relative interior of an
original edge has positive slack in all other facet inequalities;
for small \(t\) its corresponding segment in either translated
facet is their common edge. A bounded segment has a unique
translation to a given parallel segment.
Facet adjacency is connected (join interior facet points by a
generic path on the polytope boundary), so all translations agree.
Their normal components are \(tf_i\). Hence
\(f_i=\ip{u_i}{a}\) for one \(a\), proving the kernel assertion.
\end{proof}

\begin{proposition}[Positive spherical stresses]\label{prop:fan}
For an antipodally invariant positive equilibrium stress on an
antipodal embedded geodesic
graph with convex hemispherical faces and strictly spanning stars,
the projective signed stress matrix is positive semidefinite,
with kernel spanned by the three position-coordinate columns.
\end{proposition}
\begin{proof}
Work first on the spherical lift, with adjacent positions \(x_i,x_j\).
Write \(M_{ij}=-\lambda_{ij}\) on edges and
\(M_{ii}=\sum_j\lambda_{ij}\ip{x_i}{x_j}\).
Equilibrium gives \(MX=0\).
On the dual graph prescribe gradient differences
\begin{equation}\label{eq:dualgradients}
 Y_{\mathrm{left}}-Y_{\mathrm{right}}
        =\lambda_{ij}(x_i\times x_j)
\end{equation}
across oriented edge \(i\to j\).
Their sum around a dual face is
\(x_i\times\sum_j\lambda_{ij}x_j=0\).
Every dual closed walk splits into simple cycles. Each cycle is
the sum of the consistently oriented face boundaries in either
disk that it bounds, with internal edges cancelling.
Thus the gradients \(Y_F\) exist, up to translation.

Define \(h(z)=\ip{Y_F}{z}\) on the cone over face \(F\).
The definitions agree across common cones. Equation
\eqref{eq:dualgradients} makes every fold convex and strict:
\(x_i\times x_j\) points towards the left-hand face, where its
scalar product with \(z\) is positive.
Along a line avoiding lower-dimensional cones, slopes are
nondecreasing; perturbation proves the same on every line.
Thus \(h\) is a convex homogeneous piecewise linear function,
the support function of \(P=\conv\{Y_F\}\).
Strict folds give the prescribed normal fan: merging nonadjacent
linear regions would force linearity across an intervening fold.
The facet with normal \(x_i\) has cyclic edge vectors
\(\lambda_{ij}(x_i\times x_j)\). Their strict spanning and
positive weights give a convex polygon of positive area.
Hence \(P\) is three-dimensional with all the prescribed facets.

Antipodes reverse left and right and preserve the stress.
Equation~\eqref{eq:dualgradients} therefore makes
\(Y_{-F}+Y_F\) independent of \(F\). Subtract half this common
vector from every gradient to arrange \(Y_{-F}=-Y_F\).
Thus \(P=-P\), and opposite facets have equal areas.
The dual edge has length \(\lambda_{ij}\sin\theta_{ij}\), so
Lemma~\ref{lem:hessian} gives \(H=D^2V=-M\), with coordinate kernel.
An odd vector \(f\), meaning \(f_{-i}=-f_i\), is orthogonal to
the facet-area vector. Volume concavity therefore gives
\(f^THf\leq0\). Also \(H\) preserves the odd subspace, by its
displayed entries and antipodal symmetry. The kernel of that
restriction is therefore \(\ker H\) intersected with the odd subspace.
The three position-coordinate columns are odd, so the odd
restriction of \(M=-H\) is positive semidefinite with exactly
their span as kernel. Identifying odd values on antipodal pairs
gives the projective signed stress matrix.
\end{proof}

The Lean proofs use case-specific tests for the stress-matrix properties,
as described in the next two subsections. The variational identities use
the matrix \(cM\), where \(M\) is the projective signed stress matrix.
The complete-contact equilibrium puts the position columns in its kernel.
The weighted sum of \(c q_{ij}(v)\) is minus the sum of the coordinate
quadratic forms of \(cM\).
For a positive semidefinite stress, a velocity column outside its kernel
therefore makes the weighted second variation strictly negative.

\subsection{Sparse-map exclusions, including vanishing stresses}
\label{sec:supports}

If the trivalent-edge incidence graph is connected, every nonzero
nonnegative stress is positive on every edge.
For \(E\leq2n-3\), \(\rank R\leq E-1\) gives
\(\dim\ker R\geq2n-E+1\geq4\).
Choose a nonrotational flex.
Proposition~\ref{prop:fan} and the equality argument following
\eqref{eq:stressquadratic} show that its quadratic expression is
strictly negative for \emph{every} nonzero nonnegative stress.
The affine alternative gives an improving acceleration.
Thus this purely combinatorial condition excludes local optimality.

For the eight-line catalogue key
\code{7 bcd,ade,afE,agFb,bCG,cGD,dEF}, Lean uses a specific positive
principal block to establish the stress conclusion. The checked contact
list has eleven edges on seven active labels and leaves the eighth line
isolated. Trivalent incidence connects the entire edge set. Taking the
scalar product of a tangent equilibrium with any one of its unit directions
shows that the corresponding weight is at most half the incident total.
The induced block on \(0,1,5,6\) consists of the edges \(01\) and \(56\).
Since \(c>1/2\), both diagonal entries of each normalized two-vertex block
strictly exceed its off-diagonal magnitude. The full scaled matrix is
therefore positive semidefinite with kernel spanned by the three position
columns and the isolated axis. The positive triangle \(0,1,3\) spans
\(\R^3\). The eleven contact derivatives have rank at most ten on the
fourteen-dimensional active tangent space, so three independent rotation
coordinates can be fixed while retaining a nonzero flex. The gauge and
the triangle equations fix its three triangle velocities, and the
isolated velocity is zero by construction. If every velocity column lay
in the stress kernel, its triangle entries would force its position
component to vanish, and the isolated entry would force its remaining
component to vanish. Thus the same flex gives strict negativity for
every nonzero nonnegative equilibrium on this map. The normalized path
given by the affine alternative contradicts the selected packing's local
minimum, which is preserved by the checked signed relabelling.

For 34 eight-line and 198 nine-line catalogue entries there is a shorter
stress argument. Work on the active contact core. Isolated lines may be
held fixed during a sufficiently small variation of the core, since
every pair involving an isolate has strict slack. Remove two labels $p,q$ and switch signs on the remaining
vertices so that every edge between them is positive. Denote by $A$ the
resulting principal block of the scaled stress matrix. Its off-diagonal
entries are nonpositive. A list of contacts joined through trivalent
stars leaves a forest of omitted contacts. Every endpoint of a
positive-weight contact needs a second positive incident weight, by the
half-incident-total bound above. Repeatedly removing leaf edges from the
omitted forest shows that it cannot support a nonzero equilibrium by
itself. Trivalent propagation then makes every listed weight positive.
The list contains a spanning tree of the block, giving a connected
graph of strictly negative entries.

Let $h$ be the signed position column in direction $x_p\times x_q$,
choosing either overall sign. Its omitted entries vanish, so $Ah=0$.
The positions span space and the two lines are distinct, giving $h\ne0$.
The checked face-side signs give $h_i\ge0$ at the indicated vertices.
The vertices with undetermined height induce a matching, possibly with
isolated vertices. If a negative minimum occurred at a vertex $i$ with
an undetermined neighbour $j$, its row sum on this pair would be
positive: $A_{ii}+A_{ij}=c^2\sum_{e\ni i}w_e-cw_{ij}>0$ by
$c>1/2$ and $2w_{ij}\leq \sum_{e\ni i}w_e$. The row equation would
then have a strictly negative left side. At an isolated undetermined
vertex the same argument uses $A_{ii}>0$.
A zero would propagate across every strictly negative entry. Thus
$h_i>0$ throughout the block. For $u_i=y_i/h_i$, symmetry and $Ah=0$
give the identity
\[
 2y^TAy=\sum_{i,j}(-A_{ij})h_i h_j(u_i-u_j)^2 .
\]
Its right side is nonnegative and it vanishes only for constant $u$.
Deleting one further coordinate therefore gives a positive definite
block of order three less than the active core size. Together with the three position columns in the
kernel this proves positivity and the exact kernel on the full space.
The sparse-map flex bound then excludes local minimality. The finite
certificates specify the deleted labels, sign switches, trivalent joins
and oriented triples. At eight lines they include catalogue indices
13, 56, 65, 76 and 79.

For the stronger test let \(S\) be the vertex support of a nonzero
nonnegative stress. There is no support-degree-one vertex.
At a support-degree-two vertex, the tangents are opposite and
the two edge weights equal. Its chains follow a great circle in
steps \(\delta\). Throughout \(1/2<c<3/4\),
\[
 T_4(c)+c=(c+1)(1-8c^2(1-c))<0.
\]
Indeed \(c^2(1-c)>1/8\) on that interval.
Four steps with distinct projective endpoints would violate packing.
Unless the chain closes projectively in four steps, it therefore
has at most two internal degree-two vertices.
Suppress these vertices. The resulting arcs have lengths
\(\delta,2\delta,3\delta<\pi\), and branch stars strictly span.
Indeed a positive equilibrium on at least three distinct tangent
directions cannot lie in a closed semicircle: taking its scalar
product with an inward normal would force all directions onto
the same diameter, which has only two available contact points.
The connectedness and face lemmas apply to the suppressed graph.
No loops or multiple edges arise in the spherical lift: short arcs
between nonantipodal endpoints are unique, and the original graph
was embedded. The projective quotient may have parallel edges of
opposite signs; their contributions are added in the odd restriction
of the lifted stress matrix.

Eliminate the degree-two vertices by a Schur complement.
For a two-step path the internal block is \(2c\lambda\);
for a three-step path it is
\(\lambda\left(\begin{smallmatrix}2c&-1\\-1&2c\end{smallmatrix}\right)\).
They are positive definite for \(c>1/2\).
The new edge weights are, respectively,
\[
 \lambda,\qquad \frac{\lambda}{2c},\qquad
 \frac{\lambda}{4c^2-1},
\]
for one, two, and three steps; their diagonal contributions are
the new weight times \(\cos(r\delta)\).
Thus Proposition~\ref{prop:fan}, which allowed varying edge lengths,
applies to the Schur complement. Congruence with the positive
internal blocks makes the full support matrix positive semidefinite,
with the same coordinate description of its kernel.
For any full-contact flex, equality in
\(\lambda^Tq(v)\leq0\) holds precisely when its restriction to
\(S\) is one common infinitesimal rotation. The branch stars
give the symmetric-part argument, and the branch positions span
\(\R^3\), since a great circle cannot have a strictly spanning star.
The coordinate-kernel representation includes the eliminated vertices.

There is one possible exception to suppression: a negative
four-cycle at \(c=1/\sqrt2\). It is important not to omit it in
the eleven-line problem. Normalize stresses to have total weight
one. If a normalized stress is not unique on its positive support,
move in both directions in that affine stress space until a
coordinate becomes zero. This writes it as a convex combination
of stresses on smaller supports. Iteration yields finitely many
extreme stresses, at most one for each support.
A four-step return through degree-two vertices has equal weights;
the stress carried by that great-circle cycle alone is in
equilibrium, and subtracting it leaves a nonnegative stress.
An extreme stress containing the chain must therefore be exactly
that cycle. The same reasoning treats a component with no branches.

For this exceptional cycle, its signed adjacency matrix satisfies
\(A^2=2I\) and \(\tr A=0\). The stress matrix
\(w(\sqrt2 I-A)\) is positive semidefinite, with two-dimensional
kernel given by the planar position coordinates.
Equality in its quadratic expression gives \(v_i=Bx_i\)
for one map from the cycle plane to \(\R^3\).
Tangency at directions \(0,\pi/4,\pi/2\) kills the symmetric
part of its planar block; the normal component is an arbitrary
linear form. These are precisely restrictions of a three-dimensional
infinitesimal rotation. Thus the same equality characterization
holds for every extreme stress.

To obtain one flex improving all stresses, let \(Z_S\) be the
space of full-contact flexes vanishing on a possible support \(S\).
Suppose a finite calculation gives \(\dim Z_S\leq b_S\).
The flexes restricting to a rotation on \(S\) then have dimension
at most \(3+b_S\). If
\begin{equation}\label{eq:supporttest}
 2n-E+1>3+b_S
\end{equation}
for every possible extreme support, these are finitely many
proper subspaces of \(\ker R\). They cannot cover it:
choose a nonzero linear form vanishing on each proper subspace;
their product is a nonzero polynomial and cannot vanish
identically on a real vector space, by induction on its variables.
A flex outside this union has negative quadratic expression
for every extreme stress, hence for every nonzero nonnegative
stress. Equation~\eqref{eq:affinealternative} again gives improvement.

Here is the finite upper bound \(b_S\), with no generic-rank
assumption. Mark the support vertices fixed. A vertex with two
fixed contact neighbors is fixed too whenever the corresponding
three-vector determinant is proved nonzero: its two tangent
equations are independent. Repeat this propagation.
Require every remaining vertex to have a fixed neighbor; otherwise
this particular test is inconclusive. Such a vertex has a velocity
parallel to its cross product with that neighbor, hence one scalar
parameter. A contact from another unfixed vertex determines this
scalar when the corresponding determinant is nonzero.
A directed spanning forest with \(b_S\) roots expresses all
remaining velocities in at most \(b_S\) parameters.
If such a forest is unavailable, the test is inconclusive.
For a fixed reproducible choice, propagate the lexicographically
first available triple \((v,u,w)\), then choose each remaining
vertex's least fixed neighbor as anchor. Put an arc \(u\to v\)
when \(uv\) is a contact and the triple consisting of \(v\),
its anchor, and \(u\) has a certified nonzero determinant.
Among unassigned vertices, choose a root reaching the largest
number of unassigned vertices, breaking ties by label. Take its
breadth-first spanning tree, remove those vertices, and repeat.
The number of roots is \(b_S\). All these operations are on
the signed map and its propagated determinant signs.

Possible supports are overestimated by all nonempty unions of
trivalent-edge incidence components. Reject unions having
support degree one, or support degree two with certified
nonzero tangent determinant. For every remaining union perform
the fixed-vertex and forest calculation and require
\eqref{eq:supporttest}. Extra unrealizable supports cause no
unsound exclusion. This proves the complete sparse-support
certificate used for sparse supports.

\subsection{Certifying stress matrices by elimination and minors}
\label{sec:stressminors}

The Lean proofs certify positivity and its equality case by finite
algebra on the signed matrix of an actual equilibrium.
For each possible positive support,
restrict \(M\) in \eqref{eq:stressmatrix} to its occupied labels.
Its diagonal is positive, each supported off-diagonal entry has sign
\(-s_{ij}\), and \(MX=0\) on that support. Multiplying
the matrix by \(c>0\), as in Lean, preserves these properties
and the definiteness tests below.

Let \(F\) be the space of tangent flexes of the full contact set, with
isolated lines fixed. If the core has \(n\) vertices and \(E\) contacts,
the nonzero equilibrium relation between contact derivatives gives
\(E+\dim F>2n\). For each possible positive support \(S\), let
\(F_S\subset F\) consist of the flexes that vanish at its vertices.
The sparse-map certificate bounds \(E+3+\dim F_S\leq 2n\) using the
pinning test of Section~\ref{sec:supports}. The flexes that restrict to a
rotation on \(S\) lie in the sum of \(F_S\) and the at most three-dimensional
space of infinitesimal rotations of the core. Each such sum is proper in
\(F\). Thus one flex avoids all these subspaces at once. If the packing
is locally optimal, the affine alternative gives a nonnegative stress
with nonnegative second variation on this flex. Normalizing the weights
and decomposing by support gives one with minimal positive support and
the same nonnegative inequality. See \filepath{LinePackings/Certificates/Geometry/StressFlexDimension.lean}
and \filepath{LinePackings/Certificates/Geometry/StressSupport.lean}.

The finite support checker starts with groups of contact edges forced
positive together by trivalent equilibrium. It covers every nonempty
admissible union of these groups. A degree-one star is impossible in
the support, as is a degree-two star with independent tangents.
At ten and eleven lines, a support consisting of a negative four-cycle
forces the flex to restrict to a rotation by the cycle argument above.
At twelve lines, any support of degree two at every occupied vertex
would force \(c^2=1/2\) by following four great-circle steps. The
preliminary bound excludes that value. For each surviving support the
checker identifies its exact directed-edge set and applies a positivity
certificate for the corresponding principal matrix. Its equality case
forces a rotation on the support, contradicting the choice of the flex.
See \filepath{LinePackings/Certificates/Geometry/SphericalStressSupports.lean},
\filepath{LinePackings/Certificates/Geometry/SphericalStressSupportChains.lean}, and
\filepath{LinePackings/Certificates/Geometry/SphericalStressRouted.lean}.

For the rotation test, if the variation vanishes on a positive
semidefinite support, the equality argument for
\eqref{eq:stressquadratic} gives \(v_i=Bx_i\) on that support.
Write \(S=(B+B^T)/2\). At a supported center \(i\) with three
supported contact neighbors, the equations of tangency and of
first variation make \(Sx_i=0\), since the center and its
neighbors span space. Two such centers give two independent
kernel vectors for \(S\). The tangency equation at a supported
point outside their span then forces \(S=0\). A single center
of stress degree three suffices as well. Its positive equilibrium
gives three distinct tangent lines, since any collinear pair
would force the third tangent to be collinear too. The restriction
of the quadratic form of \(S\) to this tangent plane vanishes
along those three lines, so the binary quadratic form vanishes
identically. This also gives \(S=0\). The finite test checks
these alternatives against the support and the full contact
graph. See \filepath{LinePackings/Certificates/Geometry/StressBranchCheck.lean} and
\filepath{LinePackings/Certificates/Geometry/StressBranchSound.lean}.

\paragraph{Schur pivots from determinant signs.}
On an unmodified row the original diagonal is already positive.
After eliminating some vertices, a height column
\[
 h_i=\det(x_a,x_b,x_i)
\]
is still killed by the current Schur matrix, because \(X\) was in
the original kernel. A modified pivot at \(i\) is positive if
\(h_i>0\), every term \((-M_{ij})h_j\) is nonnegative for
\(j\ne i\), and at least one is positive. This follows from the
\(i\)-th row of \(Mh=0\). The labels \(a,b\) give two exact zeros
and the oriented face and star rules supply strict signs for the
other heights as needed. After a positive pivot, the negated
off-diagonal entry \(z_{ij}=-M_{ij}\) becomes
\[
 z_{ij}+\frac{z_{ip}z_{pj}}{M_{pp}}.
\]
Keep a sign when both terms have that sign or one term is zero.
Allow an unknown sign when opposite contributions can cancel.
Checking this update and every pivot proves positive definiteness
on the pivot labels by square completion. For a support of order
\(n\), \(n-3\) distinct positive pivots and three independent
position columns suffice for positivity and the exact kernel
on the whole support. See \filepath{LinePackings/Certificates/Geometry/SphericalStressFill.lean},
\filepath{LinePackings/Certificates/Geometry/SphericalStressPivots.lean}, and
\filepath{LinePackings/Certificates/Geometry/SphericalStressSchur.lean}.

\paragraph{A mixed minor for the last positive direction.}
Suppose we can prove positivity on \(n-4\) independent directions.
Partition the supported labels into an ordered common list \(V\)
of size \(n-6\) and two ordered triples \(A,B\), each with a
certified nonzero position determinant. Put \(R=(V,A)\) and
\(C=(V,B)\). Equilibrium gives
\[
 \det(M_{RR})\det(X_A)=-\det(M_{RC})\det(X_B).
\]
Indeed multiply \(M_{RR}\) on the right by the block matrix
with first column block \((I,0)^T\) and second column block
\((X_V,X_A)^T\). This gives the same result as multiplying
\(M_{RC}\) by the block diagonal matrix with blocks \(I,-X_B\).
The sign comparison is invariant under a common reversal of
the ambient orientation. A check that
\(-\det(M_{RC})\det(X_A)\det(X_B)>0\) proves
\(\det(M_{RR})>0\). Because \(X_B\) is invertible, subtract a
position column combination to set all coordinates on \(B\)
to zero. This transfers the known positive directions into
the space on \(R\). On that \((n-3)\)-dimensional space,
positive definiteness on a codimension-one subspace together
with the positive determinant gives the final positive pivot.
It follows that the whole support matrix is positive semidefinite
and its kernel consists of the position columns. See
\filepath{LinePackings/Certificates/Geometry/SphericalStressMixed.lean}.

To check the mixed determinant, expand it as a polynomial in the
positive magnitudes \(|M_{ij}|\) of supported off-diagonal entries
and the positive diagonals, using one variable per unordered
edge. Collect like monomials. A strict coefficientwise sign
certificate has all coefficients of the indicated sign and at
least one nonzero coefficient. To improve the test, replace each
diagonal variable by a positive slack plus a sum of selected
incident magnitudes before expanding. The half-incident-total
bound \(2c|M_{ij}|\leq M_{ii}\) permits a shift by one magnitude
when \(c>1/2\). For \(c^2>1/2\), allow up to two selected
neighbors in each row, provided a row selecting two selects no
other such row. Scale the corresponding heights by \(\sqrt2\)
at the rows selecting two and by one elsewhere. Then
\(2/(2c)<\sqrt2\) and \(\sqrt2/(2c)<1\) make each diagonal
slack positive in the congruently scaled matrix. Positive row
and column factors preserve the sign of the mixed determinant.
These polynomial checks are in \filepath{LinePackings/Certificates/Geometry/SphericalStressMinorModel.lean},
\filepath{LinePackings/Certificates/Geometry/SphericalStressMinorPolynomial.lean}, and
\filepath{LinePackings/Certificates/Geometry/SphericalStressMinorPrograms.lean}.

For the \(n-4\) positive directions, one may use a partial Schur
elimination or a principal block with strict weighted diagonal
dominance. A matching of supported edges suffices by the same
half-total estimate. When \(c^2>1/2\), an induced union of paths
of at most two edges suffices, by the \(\sqrt2\) scaling of the
middle vertices. More generally a positive integer scale \(r_i\)
and upper bounds on sums of incident magnitudes can certify
\(M_{ii}r_i>\sum_{j\ne i}|M_{ij}|r_j\) in a chosen block.
For example, at twelve lines the checked bounds on the fractions
of total incident weight in one edge, in a positive triangle
pair, or in a positive quadrilateral pair are \(1/2\), \(109/200\),
and \(141/200\). The pair bounds follow by projecting equilibrium
on the sum of the two corresponding unit tangents. If their
cosine is \(t\), the projection in magnitude onto its unit
direction is \(\sqrt{(1+t)/2}\), giving the bound
\(1/(1+\sqrt{(1+t)/2})\) on the fraction. Use the contact or
four-cycle diagonal identity for \(t\). Cover each \(r_j\) with
a sum of integer charges for such bounds. The resulting row
inequality gives strict dominance by rational comparison with
the preliminary lower bound on \(c\). See
\filepath{LinePackings/Certificates/Geometry/SphericalStressChargeBounds.lean} and
\filepath{LinePackings/Certificates/Geometry/SphericalStressScaledMinor.lean}.

For a small example, the ten-line Petersen row \(12213\) uses
\(V=(1,2,3,4)\), \(A=(0,6,7)\), \(B=(5,8,9)\), with equally
oriented triples and a negative mixed minor. The shifts at both
ends of \(1\)--\(4\) make the coefficient test succeed. Its
six-dimensional positive block consists of the three edges
\(0\)--\(3\), \(4\)--\(7\), and \(5\)--\(6\). The proof and the
finite data are in \filepath{LinePackings/Certificates/Geometry/PetersenStressForm.lean}.
Section~\ref{sec:casecoverage} explains how the case theorems combine
these tests with geometric exclusions of entire maps.

\section{Exact interval certificates and missing points}
\label{sec:intervals}

\subsection{A single soundness invariant}

Every parameter box carries an overestimate of all realizations
represented by its parameters. The standing hypothesis remains
\(c\leq c_N\) exactly, even when a rational box endpoint rounds
\(c_N\) upwards. In particular an isolation leaf uses this exact
competitive-packing hypothesis, and makes no assertion about
slightly worse packings in the excess of the rounded box.
An interval is a pair of integers
divided by \(D=2^p\). Addition and subtraction are exact on these
endpoints. For multiplication, take the minimum and maximum of
the four integer endpoint products, divide by \(D\), and round
down and up respectively. For division by a positive interval,
do the same with the four endpoint quotients multiplied by \(D\).
For a negative denominator interval, negate both intervals first.
For squaring use zero as
the lower bound if the interval contains zero. A square-root
interval has endpoints \(\lfloor\sqrt{D\max(0,a)}\rfloor\) and
\(\lceil\sqrt{Db}\rceil\), where \([a,b]/D\) is the input and
\(b\geq0\). Integer square root computes both endpoints.
Clipping a radicand to zero is allowed only when nonnegativity
is necessary for a realization; it never certifies a strict
positive determinant or a differentiable formula at zero.
Any necessary equality, inequality, reconstruction, or intersection
proved above preserves the following invariant:
\begin{quote}
Every actual realization in the original box remains in the
current enclosures and satisfies every imposed necessary condition.
\end{quote}
A disjoint intersection, a wrong strict determinant sign, a
negative radicand, or a violated packing inequality therefore
excludes the box. A denominator interval meeting zero gives
no conclusion. In particular a failed numerical solve or an
undefined midpoint does not exclude a realization.

For stronger contractions use identities
\[
 f(x)=f(m)+\sum_i s_i(x,m)(x_i-m_i).
\]
There are two separate justifications. In derivative mode \(m\)
is in the box, all raw formulas are differentiable throughout it,
and interval partial derivatives enclose the integrated gradient
along the segment from \(m\) to \(x\).
No constraint valid only at realizations may clip a derivative
or a raw expression along that segment.
In algebraic difference mode, \(m\) may be outside the box and
only endpoint formulas are needed. Starting from parameter
differences, use the exact coefficient rules
\begin{align*}
 S(fg)&=S(f)g(x)+f(m)S(g),\\
 S(f/g)&=\{S(f)-(f(m)/g(m))S(g)\}/g(x),\\
 S(f^2)&=(f(x)+f(m))S(f),\\
 S(\sqrt f)&=S(f)/(\sqrt{f(x)}+\sqrt{f(m)}).
\end{align*}
They follow by subtraction and factoring. Positive reference
radicands and valid denominators are required, but a feasible
endpoint radicand may be zero. Feasible endpoint enclosures
may be intersected with necessary bounds; raw reference
enclosures may not. This distinction is needed for soundness
near singular parameterizations.
Any shortcut using monotonicity, such as endpoint evaluation of
\(F_j\), must also be valid on the reference interval where it is used.

For an equation \(f=0\), isolate any coordinate whose coefficient
interval avoids zero:
\[
 x_k-m_k=\frac{-f(m)-\sum_{i\ne k}s_i(x_i-m_i)}{s_k}.
\]
For inequalities use the corresponding one-sided bounds.
Fixed rational multiples of necessary equations may be added
to any constraint before contraction. Their values vanish at
realizations, so this remains sound. Prefix constraints recorded
before a later expression becomes undefined are still usable,
provided endpoint and reference roles are kept distinct.
Arithmetic-size limits merely make a calculation inconclusive.

A certificate is a finite binary tree. Each internal node splits
a parameter into two closed intervals whose union contains the
current necessary box. Contraction before splitting is allowed:
it has removed only impossible points.
A specified rational cut, even outside the box, is sound when
both closed half-spaces are intersected and both subtrees parsed.
All initial sign branches and complete parameter ranges must
be covered. Every leaf must be one of:
\begin{enumerate}
\item a contradiction of a necessary geometric or algebraic condition;
\item a certified first- or second-order improvement;
\item a contact-losing reflection \eqref{eq:danzer} satisfying the
full strict checks and the comparison-family argument;
\item a certified isolation neighborhood of a proposed optimal core,
with all other represented lines feasible;
\item a complete placement-cover calculation as below.
\end{enumerate}
The checker rejects unfinished branches, invalid axes, extra
unparsed tokens, and unverified leaves. Induction on the tree,
using the invariant, proves its conclusion for its entire
initial box. Searching for a tree or a reconstruction plan
need not be exhaustive; the validated tree and domain coverage do.

\subsection{Scalar certificates and geometric witnesses}
\label{sec:scalarcertificates}

A rank-three certificate can work directly with a symmetric grid of
Gram intervals. Start with the unit diagonal, the signed contact
intervals, and the packing bound on the other pairs, using strict
noncontact inequalities when the conclusion needs them. Intersect
with path, fan and cyclic-sector bounds from
Section~\ref{sec:metric}. The necessary sector inequalities are
installed only after checking the indicated neighbor order or
face words against the matched rotation. With a negative
four-cycle one may use \(c\leq1/\sqrt2\), including equality.
The eleven-line certificates that use a shorter domain check
that four-cycle in the same map before narrowing the domain.

For a typical scalar contraction choose two unit reference
vectors \(p,q\) with \(g=\ip pq\) and \(D=1-g^2>0\). For a unit
\(x\), put \(t_x=\ip qx-g\ip px\) and \(u_x=\det(p,q,x)\).
Expanding in the orthogonal directions \(p,q-gp,p\times q\) gives
\[
 u_x^2=D(1-\ip{p}{x}^2)-t_x^2,\qquad
 D\bigl(\ip xy-\ip px\ip py\bigr)=t_xt_y+u_xu_y.
\]
The first identity bounds the magnitudes of \(u_x,u_y\).
A pair of justified directed side signs determines the sign of
their product, since a common reversal changes both signs.
With unknown sign, intersect both possibilities with the old
Gram interval and take the hull of the survivors. A positive
lower bound on \(D\) permits division, and an empty intersection
rejects the box. Other instructions implement the positive and
negative four-cycle identities and the reflection relation. Each
instruction is interpreted as an intersection with a necessary
enclosure of the same actual Gram entry. See
\filepath{LinePackings/Geometry/Gram/RankThreeGram.lean},
\filepath{LinePackings/Geometry/Gram/RankThreeAngleReplay.lean},
and \filepath{LinePackings/Arithmetic/ScaledGramReplay.lean}.

A shared subgraph certificate needs only a signed injection of
its template's required contacts into a map. Check those signs
and use the weak packing inequalities for the remaining pairs.
An exclusion using just these constraints then applies to every
row with that template. A certificate needing the full star or
the order of a face checks that data on the entire row. Such a
rule can replace a stress calculation for that row, since it
already precludes the selected realization. The two interfaces
are in \filepath{LinePackings/Certificates/Direct/Subgraphs.lean} and
\filepath{LinePackings/Certificates/Direct/FaceCases.lean}.

At a split one can check branches in separate modules using the
same entering Gram intervals. At an interval partition, verify
that the first interval starts low enough, each next one starts
at or before the preceding upper endpoint, and the last reaches
the old upper bound. For a pair-entry split, update only the
two symmetric slots for that pair, retaining the other bounds.
Combining the proof of coverage with the proof for every
fragment gives one rule on the original whole domain.
The near-candidate tree for twelve-line row \(30362\) uses
this composition. See
\filepath{LinePackings/Certificates/Map/GramNearSplit.lean} and
\filepath{LinePackings/Certificates/Geometry/Near30362.lean}.

Large certificates also specify intermediate Gram grids after short
blocks of contractions. Each intermediate grid is checked against the
computed result from its entering state. At a split, the two new
grids are checked against the corresponding updates of that state.
Composing these equalities with the subtree proofs gives the check
from the original Gram grid. See \filepath{LinePackings/Geometry/Gram/RankThreeCheckpoints.lean}.

A proximity leaf first applies its checked signed permutation.
It encloses three independent reference vectors in the
triangular frame \eqref{eq:seedframe}, with positive third
coordinate, and obtains the rest by their Gram products
with that seed. Compare the whole framed box with the exact
candidate's enclosures in the same gauge. The isolation theorem
consumes the actual coherence bound and these coordinate bounds.
For example, the upper-range frame test for twelve-line row
\(30205\) uses per-coordinate differences at most \(1/1900\).
The squared product distance is at most
\(36/1900^2<1/100000\), which suffices for twelve-line isolation.
The signed relabelling and orthogonal map of the reference
frame transport that distance to the reference construction.
See \filepath{LinePackings/Geometry/Gram/RankThreeFrameReplay.lean} and
\filepath{LinePackings/Certificates/Geometry/TwelveFrameReplay.lean}.

A motion leaf uses the same Gram grid. For integer coefficients
\(a_{ik}\), choose \(u_i=\sum_k a_{ik}x_k\) and project it
tangentially to obtain \(d_i=u_i-\ip{u_i}{x_i}x_i\).
Every derivative
\[
 s_{ij}\bigl(\ip{d_i}{x_j}+\ip{x_i}{d_j}\bigr)
\]
is a polynomial in Gram entries. Strictly negative upper
bounds at all active contacts contradict local minimality.
Noncontacts have strict slack, including pairs with fixed
isolated lines. This lets the certificate verify descent without
constructing interval coordinates. The nine-line ring at row
\(1020\) uses products with a reference triangle as split
variables. The twelve-line motion certificates use the same
principle with rank-three contractions and sector cuts.
See \filepath{LinePackings/DimensionThree/Nine/RingMotion/Exclusion.lean} and
\filepath{LinePackings/Certificates/Direct/TwelveMotion/Sound.lean}.

\subsection{A necessary hole for an isolated line}

If the core spans \(\R^3\), set
\(K=\{z:\abs{\ip{x_i}{z}}\leq c\ \forall i\}\).
It is a bounded polytope. A unit line strictly noncontacting
with the core can be scaled slightly outward while staying in
\(K\), so \(K\) contains a point with squared norm greater than one.
It then has such a vertex: if active normals at a point span
less than \(\R^3\), move along a line perpendicular to them to
the endpoints of its maximal segment in \(K\). Convexity of
squared norm keeps at least one endpoint no smaller, and a
new independent normal becomes active. At most three repetitions
give three independent active normals.

Take these signed normals \(y_1,y_2,y_3\), with Gram matrix \(G\),
determinant \(\Delta>0\), and adjugate row sums \(A_i\).
The corresponding vertex is
\[
 z=\frac c\Delta\sum_iA_iy_i,\qquad
 \norm z^2=\frac{c^2}{\Delta}\sum_iA_i.
\]
Therefore some triple and signs must satisfy
\begin{equation}\label{eq:holeconditions}
 \Delta>0,\quad c^2\sum_iA_i-\Delta>0,\quad
 \abs{\sum_iA_i\ip{y_i}{x_j}}\leq\Delta
       \quad\text{for every other core vertex }j.
\end{equation}
For \(x=G_{12}\), \(y=G_{13}\), and \(z=G_{23}\), the row sums are
\begin{gather*}
 A_1=1-z^2+yz-x+xz-y,\qquad A_2=1-y^2+yz-x+xy-z,\\
 A_3=1-x^2+xz-y+xy-z.
\end{gather*}
Fix the first normal sign positive and try the other four sign
choices. Reject a box only if every triple/sign choice violates
a necessary polynomial condition and the core's spanning is
certified. This tests room for at least one isolated line,
not the mutual placement of several.

\subsection{Complete covers for several missing lines}

Every projective point has a normalized representative in one
of the three charts
\[
 (1,u,v),\quad(u,1,v),\quad(u,v,1),\qquad -1\leq u,v\leq1,
\]
before normalization. Thus closed rational rectangles cover all
possible placements. For unnormalized chart vectors \(z,w\),
the necessary conditions are polynomial:
\[
 (\ip{x_i}{z})^2-c^2\ip zz<0,\qquad
 (\ip zw)^2-c^2\ip zz\,\ip ww\leq0.
\]
The first is strict because the missing line is isolated.
The checker starts with all tuples of the three chart squares,
including repeated squares. It uses interchangeability of the
missing lines when checking the order of cells in a tuple.
Each subdivision bisects one of the chart intervals and retains
both children. A leaf either contradicts a core or pair
inequality or gives normalized coordinate bounds that imply
isolation. All bounds are uniform over the enclosing core
parameter box. The checker and its soundness proof are in
\filepath{LinePackings/Certificates/Map/GramPlaceKernel.lean}
and \filepath{LinePackings/Certificates/Map/GramPlaceSound.lean}.

Four nine-line branches, at indices \(2,6,7,9\), put seven lines in the
same coordinate boxes after a signed relabelling and an orthogonal
change of frame. To place the remaining two
lines, choose for each a largest absolute coordinate and make it
positive. Dividing by that coordinate puts its other two coordinates
in \([-1,1]^2\). Subdivide pairs of these squares and enclose the
normalized inner products. A cell is discarded when one of the two
lines violates the coherence bound against the core or against the other
line. A retained cell must enclose both lines in one of fourteen ordered
pairs of sites. Checking the corresponding nine-line Gram boxes places
each pair inside one of the proved neighborhoods of an optimal
configuration. The four cases share the checked subdivision in
\filepath{LinePackings/DimensionThree/Nine/HoleCover/Coverage.lean}.

\section{Terminal map arguments}
\label{sec:terminal}

\subsection{Ordinary signed contact graphs for five lines}\label{sec:five}

Fejes T\'oth used the contact graph in the elliptic plane to classify
five lines~\cite{FT65}. Musin and Tarasov recovered this classification
from their enumeration of irreducible spherical contact
graphs~\cite[\S~4]{MT15a}.

Apply Proposition~\ref{prop:selection} using the isolation of
Section~\ref{sec:five-gram-isolation}. For five lines, the strict contact
stars give enough constraints to classify the ordinary signed contact
graph.

Write \(g_{ij}=\ip{x_i}{x_j}\) and \(c=\mu(X)\), with
\(1/\sqrt6\leq c\leq1/\sqrt5<1\). A selected nonempty contact star
has at least three neighbors: given one neighbor \(j\), choose a unit
vector \(u\) perpendicular to both \(x_i\) and \(x_j\).
Strict spanning applied to \(u\) and \(-u\) gives two further,
distinct neighbors. Also, for every directed contact \(ij\), test the
star at \(i\) against the nonzero tangent vector
\[
 v=c^2x_i-g_{ij}x_j.
\]
It is tangent since \(g_{ij}^2=c^2\), and nonzero since its inner
product with \(x_j\) is \(g_{ij}(c^2-1)\ne0\).
After normalization, strict spanning supplies a neighbor \(k\) with
\[
 0<g_{ik}\ip{v}{x_k}=c^4-g_{ij}g_{ik}g_{jk}.
\]
Here \(k\ne j\), and \(c^4<c^3\). Consequently, either \(jk\)
is a noncontact, or the contact triangle \(ijk\) has negative sign
product. Call this the \emph{undominated-star test}.

A nonempty graph on five vertices with minimum nonzero degree three
either has a vertex of degree four or is a complete four-vertex core
and one isolated vertex. Indeed, if there is an isolated vertex,
every other nonisolated vertex must be joined to the remaining three;
if there is none and no degree-four vertex, all five degrees would be
three, contradicting evenness of the degree sum.
For a four-vertex core, normalize the three edges at one vertex to be
positive. Among the \(2^3\) remaining sign choices, the undominated-star
test permits only three negative signs. The core therefore has Gram
determinant
\[
 T(c)=-(c+1)^3(3c-1).
\]
Its vanishing would force \(c=1/3\), below the five-line trace bound.

Otherwise label a degree-four vertex zero and switch representatives
so that all its contacts are positive. Encode each of the six pairs
\(12,13,14,23,24,34\) by \(0,+,-\), with zero meaning a strict
noncontact. Enumerate all \(3^6=729\) words, retaining those satisfying
minimum degree three and the undominated-star test at every directed
edge. There are 91 retained words. First test whether some four-vertex
subset has all four triangle products negative; such a subset switches
to the forbidden tetrahedron. This rejects 22 words. For each remaining
word, compare all entries, including noncontacts, under all permutations
of five labels and all sign switches (fixing one switch, since simultaneous
negation changes nothing). The resulting classification is
\[
\begin{array}{c|rrrrrr}
\text{case}&\text{negative tetrahedron}&\mathrm{I}&\mathrm{II}&
 \mathrm{III}&A&B\\ \hline
\text{normalized words}&22&12&36&12&3&6.
\end{array}
\]
In cases I and II, the positive contacts are
\(01,02,03,14,24\) and the negative contacts are \(12,13,34\).
Case II also has the positive contact \(23\).
In both cases \(x=G_{04}\) is a strict noncontact.
Let \(I_r=\{0,1,2,3,4\}\setminus\{r\}\), in increasing order,
and \(M_{rs}=\det G_{I_r,I_s}\).
Direct determinant expansion gives the respective identities
\begin{align}
 4c(c+1)(x-c)&=-M_{43}+M_{42}+M_{31}+M_{30}+M_{21}+M_{20},
 \label{eq:fiveidentity1}\\
 4c(c+1)(x-c)&=-2M_{43}+2M_{42}+M_{33}-M_{22}.
 \label{eq:fiveidentity2}
\end{align}
Every \(4\times4\) minor vanishes, forcing \(x=c\) in both cases.

Case III is complete. All contacts at vertex \(0\) are positive,
and its other positive contacts are \(12,23,34\). Its principal
\(4\times4\) minors are \((c-1)(c+1)(5c^2-1)\), giving
\(c=1/\sqrt5\). The signed permutation
\begin{equation}\label{eq:fivecongruence}
 G^{(\mathrm{III})}_{ij}=\epsilon_i\epsilon_j(G_5)_{\pi_i\pi_j},
 \qquad \pi=(0,2,4,1,3),\quad \epsilon=(1,-1,-1,1,1)
\end{equation}
identifies it with the icosahedral deletion in \eqref{eq:gram5}.

With \(\abs{x},\abs{y}<c\), the two additional patterns have Gram matrices
\[
 A=\begin{pmatrix}
 1&c&c&c&c\\ c&1&x&-c&-c\\ c&x&1&-c&-c\\
 c&-c&-c&1&y\\ c&-c&-c&y&1
 \end{pmatrix},\qquad
 B=\begin{pmatrix}
 1&c&c&c&c\\ c&1&x&-c&c\\ c&x&1&c&-c\\
 c&-c&c&1&y\\ c&c&-c&y&1
 \end{pmatrix}.
\]
The mixed minor \(M_{13}\) of \(A\) is
\(c(c+1)(x-1)(y-1)\ne0\). The principal minor \(M_{33}\) of
\(B\) is \((c-1)(c+1)(4c^2+x^2-1)\ne0\), since
\(x^2<c^2\) and \(5c^2\leq1\). Both contradict rank at most three.
Thus every selected configuration is the five-line reference.

The Lean check examines all 729 words and validates an
explicit signed permutation for each retained word. The elementary unsigned
graph assertion is checked on all \(2^{10}\) graphs, and the
four-vertex sign assertion on all eight normalized sign choices. These checks
and their geometric inputs are in \filepath{LinePackings/Census/FiveGraphs.lean},
\filepath{LinePackings/Census/FiveGraphWitnesses.lean},
\filepath{LinePackings/Geometry/Contact/ContactStars.lean}, and
\filepath{LinePackings/DimensionThree/Five/GraphReduction.lean}; the minor identities and the
case resolution are in \filepath{LinePackings/DimensionThree/Five/GraphGram.lean}. Applying the
selection principle outside the relatively open, compact reference class
now excludes every competitive configuration outside that class. This proves
optimality and uniqueness for five lines.

\subsection{Two reusable rigidity tests for rhombus equations}

The remaining analytic terminal maps use the same decreasing
involution \(h_c\) from \eqref{eq:rhombus}, but different small
linear systems. We state their two elementary rigidity principles.

\begin{lemma}[A uniform Jacobian test]\label{lem:jacobian}
Let \(F\) be continuously differentiable on a convex domain,
and let \(J_0\) be a fixed invertible square matrix with
\(\norm{J_0v}\geq s\norm v\).
If \(\norm{DF-J_0}\leq\eta<s\) everywhere, then
\[
 \norm{F(p)-F(q)}\geq(s-\eta)\norm{p-q}.
\]
In particular \(F\) is injective. If a finite coordinate symmetry
preserves its domain and zero set, every zero is fixed by that
symmetry.
\end{lemma}
\begin{proof}
Integrate the derivative on the segment from \(q\) to \(p\).
Its average is \(J_0+E\) with \(\norm E\leq\eta\).
The norm triangle inequality gives the result.
\end{proof}

\begin{lemma}[A rhombus maximum principle]\label{lem:rhombusmax}
For a convex spherical rhombus of side \(\arccos c\), \(0<c<1\), let
\[
 \beta=2\arctan(1/\sqrt c),\quad
 m=(p+q)/2,\quad n=(p-q)/2,\quad h=\beta-m.
\]
Then \(h=0\) if \(n=0\), and \(0\leq h<\abs n\) otherwise.
Consequently, for any finite collection of such rhombi,
an identity \(n=Ch\) implies all are squares if every row of
\(C\) has positive coefficient sum at most one and negative
coefficient sum in absolute value at most one.
\end{lemma}
\begin{proof}
The cotangent identity is equivalent to
\[
 \cos m=-\frac{1-c}{1+c}\cos n.
\]
Since \(0<m<\pi\), it gives \(m\leq\beta\).
When \(p\ne q\), the strictly decreasing cotangent function
puts \(\beta\) strictly between \(p\) and \(q\), so
\(h<\abs n\). Set \(H=\max h_j\), \(M=\max\abs{n_j}\).
The coefficient assumption gives \(M\leq H\).
If \(M>0\), every \(h_j<M\), so \(H<M\), a contradiction.
\end{proof}

\subsection{Eleven lines: the five-rhombus system}\label{sec:eleven}

The terminal signed map has a pole \(P\), inner vertices \(Y_i\),
and outer vertices \(Z_i\), with indices modulo five. Its faces
have projective boundary lists
\[
 (P,Y_i,Z_i,Y_{i+1}),\qquad
 (Y_i,Z_i,Z_{i+2},Z_{i-1}).
\]
The contact signs are
\[
 \ip P{Y_i}=c,\quad
 \ip{Z_i}{Y_i}=\ip{Z_i}{Y_{i+1}}=c,\quad
 \ip{Z_i}{Z_{i+2}}=-c.
\]
For the second face its consistent spherical lift is
\((Y_i,Z_i,-Z_{i+2},Z_{i-1})\).
All ten faces are strictly convex rhombi.
The coarse bounds give
\[
 69/100<c\leq c_{11}<18/25,\qquad
 7\pi/20<\alpha<3\pi/8.
\]
The angle bounds follow by the cosine rule and rational Taylor
enclosures, as in Section~\ref{sec:angles}.

In the first face let \(\beta_i\) be its angles at \(P,Z_i\),
and \(p_i\) its other angles. Then
\(\beta_i=h_c(p_i)\), \(\sum_i\beta_i=2\pi\).
In the second face let \(q_i\) be its angles at \(Y_i,Z_{i+2}\),
and \(h_c(q_i)\) the other two.
The vertex equations become
\begin{equation}\label{eq:elevenrhombi}
 q_i=2\pi-p_{i-1}-p_i,\qquad
 h_c(p_i)+h_c(q_i)+h_c(q_{i+1})=p_{i+2}+p_{i+3}.
\end{equation}
Every \(p_i,q_i\) lies in \((\pi/2,2\alpha)\).
For \(q_i\), use \(p_i<2\alpha\) and \(\alpha<3\pi/8\).
For \(p_i\), first
\(\beta_i<2\pi-4\alpha<3\pi/5\), and then
\[
 \cot^2(3\pi/10)=5-2\sqrt5>13/25>(18/25)^2>c^2.
\]
Thus \(h_c(3\pi/5)>\pi/2\), proving the assertion.

Fix \(c\). Let \(\mathcal D\) be the convex domain given by
\[
 \pi/2<p_i<2\alpha,\qquad
 \pi/2<2\pi-p_{i-1}-p_i<2\alpha.
\]
Let \(F_i\) be the left minus right side of the second equation
in \eqref{eq:elevenrhombi}. Differentiation gives
\[
 -h_c'(t)=\frac{2c}{(1+c^2)+(1-c^2)\cos t},\qquad
 \frac9{10}<\frac{2c}{1+c^2}
       \leq-h_c'(t)\leq\frac{1+c}{2c}<\frac54
\]
on \([\pi/2,2\alpha]\).
Put \(a_i=-h_c'(p_i)\), \(b_i=-h_c'(q_i)\).
The symmetric Jacobian is
\[
 J_{ii}=-a_i+b_i+b_{i+1},\quad
 J_{i,i-1}=b_i,\quad J_{i,i+1}=b_{i+1},\quad
 J_{i,i+2}=J_{i,i+3}=-1.
\]
Replace every \(a_i,b_i\) by \(k=43/40\), obtaining \(J_0\).
Every replacement error is less than \(7/40\), so
\(\norm{J-J_0}_2\leq\norm{J-J_0}_\infty\leq7/8\);
for symmetric matrices, the first bound follows by the
eigenvector equation at a component of maximum absolute value.

If \(A\) is the five-cycle adjacency matrix and \(U\) the all-ones
matrix, then \(A^2+A-I=U\) and
\(J_0=(k+1)(I+A)-U\).
Its eigenvalues are
\[
 3k-2,\qquad (k+1)(1+\sqrt5)/2\ \text{twice},\qquad
 (k+1)(1-\sqrt5)/2\ \text{twice}.
\]
All have absolute value at least \(49/40\):
the first equals this value and \(\sqrt5>11/5\) bounds the others.
Lemma~\ref{lem:jacobian} gives the injectivity constant
\(49/40-7/8=7/20\).
Cyclic shifts preserve both \(\mathcal D\) and the equations.
All \(p_i\) are therefore equal, hence
\(\beta_i=2\pi/5\).

Rotate \(P\) to the pole. The \(Y_i\)'s lie at height \(c\)
with equal azimuthal gaps, so form a regular pentagon.
Each \(Z_i\) is the second intersection of the two contact
circles about \(Y_i,Y_{i+1}\), the first being \(P\).
Formula~\eqref{eq:reflectionidentity} fixes every \(Z_i\)
and gives a staggered regular pentagon.
Put \(v=\cos(\pi/5)\), \(w=v^2=(3+\sqrt5)/8\).
Its height is
\[
 f(c)=\frac{c^2-(1-c^2)w}{c^2+(1-c^2)w}>0,\qquad
 f'(c)=\frac{4cw}{(w+(1-w)c^2)^2}>0.
\]
Positivity follows already from \(c^2>2/5\) and \(w<2/3\).
The outer diagonal contact is
\[
 H(c)=c-v+(1+v)f(c)^2=0.
\]
This is strictly increasing in the required interval, and the
construction gives \(H(c_{11})=0\). Thus \(c=c_{11}\) and the
entire realization is fixed. This is a global classification of
the terminal map, without subdivision or a local uniqueness assumption.

The Lean proof of injectivity uses the maximum norm. It allows
\(0\leq p_i\leq 2\alpha\) and \(\pi/2\leq q_i\leq 2\alpha\).
On these two intervals the derivative formula gives
\(\lvert h_c'(p_i)+43/40\rvert\leq39/100\) and
\(\lvert h_c'(q_i)+43/40\rvert\leq3/20\), respectively.
For two vectors with equal residuals let \(d\) be their difference.
The corresponding \(q_i\)'s differ by at most \(2\norm d_\infty\).
The scalar mean value theorem in the three terms of each equation gives
\(\norm{J_0d}_\infty\leq(39/100+4\cdot3/20)\norm d_\infty\).
The first row of the circulant inverse \(J_0^{-1}\) is
\((-120,1840,-120,-120,1840)/4067\), whose absolute row sum is
\(4040/4067<1\). It follows that \(d=0\). The ten rhombi and all
eleven vertex sums in this argument come from the signed rotation
of the matched packing in \filepath{LinePackings/DimensionThree/Eleven/RingTerminal.lean}.

\subsection{Twelve lines: a maximum principle forces squares}
\label{sec:twelve}

Label the reference projective vertices by the following unnormalized
representatives, where \(a=1+\sqrt2\):
\[
\begin{array}{c|rrrrrrrrrrrr}
i&1&2&3&4&5&6&7&8&9&10&11&12\\ \hline
x&1&1&1&1&1&1&1&1&a&a&a&a\\
y&-a&-a&-1&-1&1&1&a&a&-1&-1&1&1\\
z&-1&1&-a&a&-a&a&-1&1&-1&1&-1&1
\end{array}
\]
These coordinates specify the signs and combinatorics, not the
coordinates of a hypothetical realization.
The triangular faces are
\((1,3,9),(2,4,10),(5,7,11),(6,8,12)\).
Specify each quadrilateral by its opposite pairs:
\[
\begin{array}{c|cc@{\qquad}c|cc@{\qquad}c|cc}
j&+\text{ pair}&-\text{ pair}&j&+\text{ pair}&-\text{ pair}
 &j&+\text{ pair}&-\text{ pair}\\ \hline
1&(1,7)&(2,8)&4&(2,5)&(4,7)&7&(4,12)&(6,10)\\
2&(1,10)&(2,9)&5&(3,4)&(5,6)&8&(7,12)&(8,11)\\
3&(1,6)&(3,8)&6&(3,11)&(5,9)&9&(9,12)&(10,11)
\end{array}
\]
The marks \(+\) and \(-\) label angles only, not scalar-product signs.
Every vertex lies in one triangle and three quadrilaterals.

Let \(B\) be the \(12\times9\) matrix with entries \(+1\) on a
positive pair, \(-1\) on a negative pair, and zero elsewhere;
put \(A=\abs B\) entrywise. Use \(m_j,n_j,h_j\) from
Lemma~\ref{lem:rhombusmax} for each face. The vertex equations give
\[
 Am+Bn=(2\pi-\alpha)\one,\qquad A\one=3\one,
\]
and hence
\begin{equation}\label{eq:twelvematrix}
 Bn-Ah=(2\pi-\alpha-3\beta)\one.
\end{equation}
The following explicit integer matrix satisfies \(RB=4I\) and
\(R\one=0\):
\[
\setlength{\arraycolsep}{3pt}
R=\begin{pmatrix}
1&-1&1&-1&1&-1&1&-1&1&-1&1&-1\\
1&-1&0&0&0&0&-1&1&-1&1&-1&1\\
1&1&-1&1&-1&1&-1&-1&0&0&0&0\\
1&1&1&-1&1&-1&-1&-1&0&0&0&0\\
1&1&1&1&-1&-1&-1&-1&1&1&-1&-1\\
0&0&1&-1&-1&1&0&0&-1&-1&1&1\\
0&0&-1&1&1&-1&0&0&-1&-1&1&1\\
-1&1&0&0&0&0&1&-1&-1&1&-1&1\\
1&-1&1&-1&-1&1&-1&1&1&-1&-1&1
\end{pmatrix}.
\]
Multiplying \eqref{eq:twelvematrix} by \(R/4\) gives
\begin{align*}
 n_1&=h_6-h_7,&2n_2&=h_3-h_4-h_6+h_7,\\
 2n_3&=h_2-h_6+h_7-h_8,&2n_4&=h_2+h_6-h_7-h_8,\\
 n_5&=h_2-h_8,&2n_6&=-h_2+h_3-h_4+h_8,\\
 2n_7&=-h_2-h_3+h_4+h_8,&2n_8&=-h_3+h_4-h_6+h_7,\\
 n_9&=h_3-h_4.
\end{align*}
Every right side, after division by two when indicated, is a
difference of two convex combinations of the \(h_j\)'s.
Lemma~\ref{lem:rhombusmax} forces \(n=h=0\), so all
quadrilaterals are squares.

The vertex equation becomes \(\alpha(\delta)+3\beta(\delta)=2\pi\).
Both functions strictly increase for \(0<\delta<\pi/2\), so
there is at most one solution. The explicit rhombicuboctahedral
construction supplies it, giving \(c=c_{12}\).
Fix one face by an orthogonal transformation on the spherical
cover. A regular triangle or square of the prescribed side length
is determined by a shared edge and the side on which it lies:
its fixed interior angle determines the next tangent direction,
and its side length then determines the next vertex.
Adjacent faces occupy opposite sides. Propagate across a spanning
tree of the connected dual graph to fix every face and vertex.
This proves congruence without invoking polyhedral rigidity.

The argument covers every convex realization of this signed map,
including realizations far from the reference coordinates.

In Lean, taking the cosine of \(\alpha=2\pi-3\beta\) and using
\(\cos\alpha=c/(1+c)\) and \(\cos\beta=(c-1)/(c+1)\) yields
\(17c^2-14c+1=0\) after clearing denominators.
The bound \(c>1/2\) selects \(c_{12}\).
Each signed lifted square has equal chord midpoints on its two diagonals.
Taking scalar products of these nine vector identities with all twelve
representatives gives \(108\) linear equations in the Gram entries.
Subtract the equations for the explicit construction in the same labels.
The twelve diagonal and twenty-four contact differences vanish. The eighteen
square diagonal differences then vanish, and the remaining twenty-four
differences occur in signed chains that equate each to its own negative.
Lean verifies the integer identities for all \(78\) entries. Equality of
the Gram matrices gives the orthogonal congruence.
The two computations are in \filepath{LinePackings/DimensionThree/Twelve/TerminalSquares.lean} and
\filepath{LinePackings/Certificates/Terminal/TwelveRealization.lean}.

\section{The finite calculations and the assembled classification}
\label{sec:finite}

\subsection{From census coverage to case theorems}

For eight through twelve lines, the census of
Section~\ref{sec:checkedcensus} gives a match for every eligible terminal
disk. The match includes a signed relabelling of its contact core with
a row of the corresponding catalogue. The catalogue sizes are
\[
\begin{array}{c|rrrrr}
N&8&9&10&11&12\\ \hline
\text{rows}&86&1048&13473&37289&30861 .
\end{array}
\]
The matched rotation gives the ordered faces and complete vertex
stars where a certificate needs them. If the core is smaller than the
packing, the case theorem uses the constraints on the remaining lines.
The ordinary signed-graph proof for five lines uses the finite
enumeration in Section~\ref{sec:five}.

The certificate inputs are Lean declarations. The checkers compute
with the signed maps and exact numerical bounds, and the soundness
theorems interpret the resulting finite checks in the geometry of
the selected packing. For example, the Gram interval rules are in
\filepath{LinePackings/Certificates/Map/GramKernel.lean} and their
soundness proof is in
\filepath{LinePackings/Certificates/Map/GramSound.lean}.
The application to an actual matched map uses
\filepath{LinePackings/Certificates/Geometry/GramRealization.lean}.
The size-specific certificate inputs are in
\filepath{LinePackings/Certificates/Cases/} and the modules for further
Gram, frame, motion, and stress checks are organized by certificate
type under \filepath{LinePackings/Certificates/}.

\subsection{Case coverage by size}
\label{sec:casecoverage}

For ten through twelve lines the first collection of rules reduces
any hypothetical noncandidate to a row on the full-stress or
stress-support list. To check the second collection of rules, encode a
set of indices \(A\) by the integer with bit \(i\) set for each \(i\in A\).
Kernel evaluation verifies equality between the mask of the remaining
rows and the mask of the rows covered by the Schur, minor, and
other exclusion certificates. Reading the bit at the matched index gives a rule
whose hypotheses are then supplied by the match to the selected packing.

\begin{itemize}
\item For eight lines, the resolution lists cover all \(86\) indices.
Direct contact patterns, angle tests, grounded stresses, Gram contractions,
and frame isolation give signed Gram equality with \eqref{eq:gram8}
for every competitive packing. See
\filepath{LinePackings/DimensionThree/Eight/CatalogueExclusions.lean}.
\item For nine lines, \filepath{LinePackings/DimensionThree/Nine/AllCases.lean} and
\filepath{LinePackings/DimensionThree/Nine/Completeness.lean} use the checked rules for the \(1048\)
catalogue entries. The near-candidate rules identify a signed
permutation and invoke the isolation theorem for the corresponding
matrix \eqref{eq:gram9a} or \eqref{eq:gram9b}.
\item For ten lines, \filepath{LinePackings/DimensionThree/Ten/Completeness.lean} combines local angle,
perimeter, orientation and missing-line tests, shared subgraphs,
and ordered-face Gram programs with Schur certificates, direct geometric
exclusions, and the Petersen mixed minor of Section~\ref{sec:stressminors}.
The near-core cases use isolation and the exact extension region
\eqref{eq:rattlerregion}.
\item For eleven lines, the catalogue exclusions use checked negative
four-cycles to obtain \(c^2\leq1/2\) for the rows
with shorter Gram, angle, or placement ranges. Row \(37044\) forces
the pole and staggered pentagons by Section~\ref{sec:eleven}. See
\filepath{LinePackings/DimensionThree/Eleven/CatalogueExclusions.lean}.
\filepath{LinePackings/DimensionThree/Eleven/StressRouting.lean} combines Schur certificates with
determinant, isolated-face, local-angle, and ordered-face exclusions.
\item For twelve lines, direct Gram and geometric rules exclude rows or
force congruence by isolation. The square-face theorem of
Section~\ref{sec:twelve} resolves row \(30852\). See
\filepath{LinePackings/DimensionThree/Twelve/CatalogueExclusions.lean}.
Schur, mixed-minor, local geometry, and ordered-face certificates cover
the \(17691\) stress and support rows, together with the specific row
arguments below. See
\filepath{LinePackings/DimensionThree/Twelve/StressExclusions.lean}.
\end{itemize}

At twelve lines, the Gram tree for row \(30362\) proves
congruence via the near-candidate test. For each surviving Gram box
of rows \(30484,30487,30768\), a checked strict contact motion
contradicts local minimality. After those and the other stress
rules, the only possible index is \(30205\). The proof
splits the actual coherence at
\[
 \frac{208841972787478}{2^{48}}.
\]
Below and at the cutoff, a rank-three interval proof excludes the
matched configuration. At and above it, the frame test of
Section~\ref{sec:scalarcertificates} forces congruence to the optimizer.
The checked intervals start at the downward dyadic rounding of
\(181/250\) and end at \(209563985594473/2^{48}\), an upper bound on
\(c_{12}\). The two tests are combined in \filepath{LinePackings/DimensionThree/Twelve/Row30205.lean}.

\subsection{Final assembly}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main3}]
The cases \(N=1,2,3,4,6,7\) were proved in Section~\ref{sec:matrix}.
For each remaining \(N\), let \(F_N\) be the unit configurations with
\(\coh(X)\leq c_N\), and let \(\mathcal C_N\) consist of all
configurations congruent to the proposed optima. The constructions
in Section~\ref{sec:constructions} and \eqref{eq:icosahedron}
give \(\mathcal C_N\subset F_N\) and coherence \(c_N\) throughout
\(\mathcal C_N\). Local isolation makes \(\mathcal C_N\) relatively open
in \(F_N\), with five-line isolation from
Section~\ref{sec:five-gram-isolation} and the remaining bounds from
Section~\ref{sec:isolation}. For ten lines it suffices to isolate the
nine-line core, since all competitive extensions belong to the closed
family.

If \(F_N\setminus\mathcal C_N\) were nonempty, apply
Proposition~\ref{prop:selection}. When \(N=5\), the ordinary signed-graph
proof of Section~\ref{sec:five} puts the selected packing in
\(\mathcal C_5\). For \(N=8,\ldots,12\), the selected packing's
nonisolated vertices form an antipodal contact core with disk faces.
The preliminary bounds and strict contact stars give the census
parameters and pruning inequalities. Peeling one disk bounded by the
doubled shortest antipodal walk yields the reachable terminal state
of Section~\ref{sec:checkedcensus}. The match gives the row, core size,
and signed relabelling. The packing carried through the cut supplies
the positions of any isolated lines.
The case theorem described in Section~\ref{sec:casecoverage}
either rules out the selected packing or identifies it as a member of
\(\mathcal C_N\). The competitive set is therefore exactly
\(\mathcal C_N\).

In particular, a packing with coherence strictly below \(c_N\)
would belong to a class with coherence \(c_N\). Attainment and
congruence invariance now give the least coherence and the equality
characterization. The squared Gram sums distinguish the two nine-line
classes, and Section~\ref{sec:ten} gives the congruence quotient of the
ten-line parameters.
\end{proof}

The three-dimensional theorem statements and proofs are collected in
\filepath{LinePackings/DimensionThree.lean} and the modules it imports.
For example, \filepath{LinePackings/DimensionThree/Ten.lean},
\filepath{LinePackings/DimensionThree/Eleven.lean}, and
\filepath{LinePackings/DimensionThree/Twelve.lean} each combine proof of
attainment with classification of the competitive set. The ten-line
module also proves the parameter congruence criterion, and the
eleven-line module includes uniqueness of the root in
\eqref{eq:p11}. The four-dimensional proof of
Theorem~\ref{thm:main4} is collected in
\filepath{LinePackings/DimensionFour.lean}.

\subsection{Checking the Lean proof}\label{sec:verification}

Kryvonos, Liehr, and Taylor used Lean to verify their computer-assisted
proof for the logarithmic and Coulomb energies of eight points on
\(S^2\)~\cite{KLT26}. The fifteen-point Tammes preprint~\cite{mt0-26}
verifies the geometric reduction in Lean, taking the plane-graph
enumeration and its interval exclusions as hypotheses.

Our formalization uses Lean~4~\cite{dMU21} and Mathlib~\cite{Mathlib20}.
The Lean kernel checks the fourteen classification theorems and
the finite computations used in them. The package uses Lean 4.36.0,
and \filepath{lakefile.lean} pins the corresponding Mathlib release.
With Elan installed, run these commands from the package root.
\begin{lstlisting}
elan toolchain install leanprover/lean4:v4.36.0
printf '%s\n' 'leanprover/lean4:v4.36.0' > lean-toolchain
lake update
lake build +LinePackings:olean
\end{lstlisting}

The build checks the root module \filepath{LinePackings.lean} and its
imports. It includes the attainment, census, exclusion, and terminal
realization proofs used by the classifications. See \filepath{README.md}
for the individual build targets.

In the \code{LinePackings} namespace, the three-dimensional
declarations are \code{main3_one} through \code{main3_twelve}.
The four-dimensional declarations are \code{main4_eleven} and
\code{main4_twelve}. Their axiom dependencies are among
\code{propext}, \code{Classical.choice}, and \code{Quot.sound}.
For example, the declaration and axioms for twelve lines in
\(\R^3\) can be inspected as follows.
\begin{lstlisting}
import LinePackings.DimensionThree.Twelve

#check LinePackings.main3_twelve
#print axioms LinePackings.main3_twelve
\end{lstlisting}

\endgroup

\end{document}